\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{xcolor}
\usepackage[a4paper,top=26mm,bottom=24mm,left=25mm,right=25mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp,mathrsfs}
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\usepackage{setspace}
\makeatletter
\@ifundefined{KOMAClassName}{% if non-KOMA class
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{% else
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{% if KOMA class
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\seriesname}{The Mathematics of Relational Organisation}
\newcommand{\bookpart}{Volume V}
\newcommand{\serieslabel}{The Mathematics of Relational Organisation}
\newcommand{\bookauthor}{Serdar Yaman}
\newcommand{\bookdate}{Review edition   /   December 2026}
\newcommand{\bookorcid}{0009-0005-8060-5126}
\newcommand{\bookdoi}{10.5281/zenodo.25312602}
\newcommand{\bookshort}{Persistence, Formation and Release}
\newcommand{\bookdisplay}{Persistence, Formation and Release}
\newcommand{\booksubtitle}{Retained readings, stable sectors and the cost of separation}
\newcommand{\bookfocus}{5}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,tikz,etoolbox}
\usetikzlibrary{calc}
\definecolor{ink}{HTML}{142F46}
\definecolor{accent}{HTML}{00685D}
\definecolor{brick}{HTML}{A04626}
\definecolor{blueink}{HTML}{245D91}
\definecolor{ruleink}{HTML}{98B6B4}
\definecolor{mid}{HTML}{ACD9CD}
\definecolor{light}{HTML}{E9F4F2}
\usetikzlibrary{arrows.meta,calc}
\tikzset{
  disc/.style={circle,draw=accent,fill=white,text=accent,inner sep=0pt,minimum size=10mm,font=\bfseries},
  wire/.style={color=ink,line width=.55pt,>={Stealth[length=2mm]}},
  gridline/.style={color=ruleink,line width=.37pt},
  curve/.style={color=accent,line width=1.25pt,line cap=round,line join=round},
  lead/.style={text=ink,font=\sffamily\bfseries\small},
  platecap/.style={text=accent,font=\sffamily\bfseries\scriptsize},
  note/.style={text=ink,font=\sffamily\small},
  state/.style={fill=white,line width=.8pt,rounded corners=1mm,font=\sffamily\bfseries\small,minimum width=16mm,minimum height=9mm}
}

\renewcommand{\headrule}{\hbox to\headwidth{\color{ruleink}\leaders\hrule height .4pt\hfill}}
\renewcommand{\arraystretch}{1.15}
\allowdisplaybreaks
\AtBeginEnvironment{longtable}{\small}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-17pt plus -2pt minus -1pt}
  {6pt}{\normalfont\Large\sffamily\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-13pt}
  {4pt}{\normalfont\large\sffamily\bfseries\color{accent}}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{0pt}{-11pt}
  {3pt}{\normalfont\normalsize\sffamily\bfseries\color{ink}}}
\let\bookcontents\tableofcontents
\renewcommand{\tableofcontents}{{\normalsize\setlength{\parskip}{0pt}%
  \ifdefstring{\bookpart}{Volume II}{\setstretch{0.93}}{\setstretch{1.10}}%
  \bookcontents}\clearpage}
\makeatother
\newcommand{\roomfor}[1]{\par\penalty0\vskip0pt\relax
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\relax\newpage\fi}
\newcommand{\bookfigure}[2]{\par\addvspace{6pt}\noindent
  \begin{minipage}{\linewidth}
    \centering
    \begin{tikzpicture}[x=1mm,y=1mm]
      \path[use as bounding box] (0,0) rectangle (160,68);
      #1
    \end{tikzpicture}\par
    \vspace{3pt}\raggedright\small\color{ink}#2
    \vspace{5pt}\par{\color{ruleink}\hrule height .4pt}
  \end{minipage}\par\addvspace{6pt}}
\providecommand{\Needspace}[1]{\roomfor{#1}}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={Persistence, Formation and Release},
  pdfauthor={Serdar Yaman},
  colorlinks=true,
  linkcolor={accent},
  filecolor={Maroon},
  citecolor={accent},
  urlcolor={accent},
  pdfcreator={LaTeX via pandoc}}

\ifXeTeX

\fi
\ifPDFTeX
\pdftrailerid{}
\pdftrailer{/ID [ <bbded8b00b123065d2dc3c15fa8cdb97> <bbded8b00b123065d2dc3c15fa8cdb97> ]}
\fi
\ifLuaTeX
\pdfvariable trailerid {[ <bbded8b00b123065d2dc3c15fa8cdb97> <bbded8b00b123065d2dc3c15fa8cdb97> ]}
\fi

\author{}
\date{}

\begin{document}

\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
\begin{scope}[shift={(current page.south west)},x=1mm,y=1mm]
\fill[ink] (0,0) rectangle (210,297);
\fill[mid] (25,264) rectangle (185,264.4);
\fill[white] (25,25) rectangle (185,25.2);
\clip (0,52) rectangle (210,159);
\foreach \k in {0,...,22} {
  \pgfmathsetmacro{\h}{(\k-11)*3.3}
  \draw[line width=.35pt,color=mid!70!ink]
     (-5,101+\h) .. controls (40,102+\h*1.45) and (46,103-\h) .. (85,101-\h*.46)
     .. controls (126,99+\h*.22) and (145,96+\h*1.55) .. (215,104+\h*.47);
}
\foreach \a in {0,...,8}{
  \pgfmathsetmacro{\b}{62+\a*9.9}
  \draw[color=white!52!ink,line width=.35pt] (85,101) -- (155,\b);
  \draw[fill=ink,draw=mid] (155,\b) circle (.9);
}
\draw[mid,line width=.4pt] (85,56) -- (85,146);
\draw[white,line width=.65pt] (85,101) circle (7);
\fill[white] (85,101) circle (1.85);
\fill[orange!75!white] (155,62+\bookfocus*9.9) circle (2);
\end{scope}
\end{tikzpicture}
\vspace*{2mm}
{\color{mid}\sffamily\bfseries\small\serieslabel\hfill\MakeUppercase{\bookpart}\par}
\vspace*{20mm}
{\raggedright\color{white}\fontsize{34}{39}\selectfont\bfseries\bookdisplay\par}
\vspace*{6mm}
{\raggedright\color{mid}\fontsize{17}{22}\selectfont\itshape\booksubtitle\par}
\vfill
{\color{white}\sffamily\large\bfseries\bookauthor\hfill
\normalsize\mdseries\bookdate\par}
\vspace*{1mm}
{\sffamily\footnotesize
\href{https://orcid.org/\bookorcid}{\textcolor{mid}{ORCID \bookorcid}}%
\ifdefempty{\bookdoi}{}{\hfill\href{https://doi.org/\bookdoi}{\textcolor{mid}{DOI \bookdoi}}}\par}
\vspace*{1mm}
{\color{white}\sffamily\footnotesize © 2026 Serdar Yaman. All rights reserved.\par}
\vspace*{7mm}
\clearpage

{
\setcounter{tocdepth}{2}
\tableofcontents
}
\setstretch{1.10}
\roomfor{146pt}
\section{Abstract}\label{abstract}

What can identify an organisation across a change? We construct the response of a pair and determine the readings it retains. A sector can minimise output cost and still lose population at every positive extent. Two responses can favour different inputs yet give identical laws for all finite population histories when each intervention branch preserves the diagonal algebra in the Heisenberg picture. We calculate the extent and environmental requirements of formation and release, then show how the short-interval loss determines whether repeated checks suppress escape. Finally we follow one local test as the system grows. Two continuations can agree through any prescribed finite stage while only one gives a convergent action on the test.

\roomfor{146pt}
\section{Question and prerequisites}\label{question-and-prerequisites}

What is retained by a specified response? Which sectors stay protected under a whole class of acts? Which preparations minimise the cost left at the output? A sequence of observations can decide one of these questions and leave another open. We will follow the same sector through all three comparisons.

Volume III~\textcolor{accent}{\mbox{\cite{bib-1}}} gives the supported comparison maps \cite[Definition 1.18]{bib-1},~\textcolor{accent}{\mbox{\cite[Theorem 1.19]{bib-1}}} and~\textcolor{accent}{\mbox{\cite[Theorem 1.20]{bib-1}}}, the native acts \cite[Definition 1.24]{bib-1} and the reachability and extent results~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}} and~\textcolor{accent}{\mbox{\cite[Theorem 5.7]{bib-1}}}. Volume IV~\textcolor{accent}{\mbox{\cite{bib-2}}} supplies the accessible test space~\textcolor{accent}{\mbox{\cite[Theorem 1.5]{bib-2}}}, the continuation criterion~\textcolor{accent}{\mbox{\cite[Theorem 1.9]{bib-2}}} and the fixed instrument construction~\textcolor{accent}{\mbox{\cite[Theorem 3.1]{bib-2}}}.

\textbf{Stage and state.} A1 specifies a finite-dimensional unital complex matrix algebra closed under adjoints. A2 supplies a positive normalised complex-linear functional on it. Each family \(S\) has its own trace \(\operatorname{tr}_S\), which gives each minimal projection trace one. Its density \(\rho_S\) represents the restricted state in this trace. We take inverses on the support \(p_S\) and extend the supported logarithm \(\log_+\) by zero on the kernel. We write \(I\) for the identity operator and \(\mathrm{id}\) for the identity map.

\textbf{Supported comparison.} For commuting families \(S,U\) in a state \(\Omega\), take \(B\in p_U\mathcal A_U p_U\). The trace pairing determines a unique \(s_B\in p_S\mathcal A_Sp_S\) by

\[
\operatorname{tr}_S(s_B A)=\Omega(AB)
\qquad(A\in p_S\mathcal A_Sp_S).
\]

The comparison map and the KMS inner product on the supported source are

\[
\Phi_{S\leftarrow U}(B)=\rho_S^{-1/2}s_B\rho_S^{-1/2},\qquad
\langle A,C\rangle_{\rm KMS}=
\operatorname{tr}_S(\rho_S^{1/2}A^*\rho_S^{1/2}C).
\]

Interchanging \(S,U\) gives the reverse map. Unless a transaction is specified, the pair and its defining state remain fixed while the input varies.

\clearpage

\roomfor{146pt}
\section{1. Which readings persist under a response?}\label{which-readings-persist-under-a-response}

A pair determines two comparison maps. Composing them gives a positive prescription for returning a question to the side on which it was asked. We determine its spectrum before introducing any schedule.

\roomfor{100pt}
\subsection{1.1 The round trip and its retained algebra}\label{the-round-trip-and-its-retained-algebra}

The comparison maps in \cite[Definition 1.18]{bib-1} and~\textcolor{accent}{\mbox{\cite[Theorem 1.19]{bib-1}}} describe what one family can read through another in a fixed joint state. A single comparison can reverse the order of multiplication. For a pure pair of matched factors it can act by transposition. The two reversals cancel on a round trip. We recall the result here because its complete positivity allows the response to act on one part of a larger system.

Throughout this section fix commuting families \(S,U\) in one state \(\Omega\). Set

\[
\mathcal C_S=p_S\mathcal A_Sp_S,\qquad
\mathcal C_U=p_U\mathcal A_Up_U,\qquad
M=M_{S|U}=\Phi_{S\leftarrow U}\Phi_{U\leftarrow S}.
\]

The units of these algebras are \(p_S,p_U\). Their own densities \(\rho_S,\rho_U\) are faithful on them. The pair and its state remain fixed while alternative supported states are compared. In particular, the construction below fixes its defining marginal \(\rho_S\); it does not assert that this marginal spontaneously changes.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.1}\textcolor{accent}{\textbf{Proposition 1.1 (Complete positivity of the round trip).}} \(M\) is a completely positive unital map on \(\mathcal C_S\). It preserves \(\rho_S\)-expectations, is self-adjoint and positive for the KMS inner product of \cite[Definition 1.18]{bib-1}, and has spectrum in \([0,1]\). Its fixed set is the faithful-transfer algebra \(\mathcal F_{S|U}\) of~\textcolor{accent}{\mbox{\cite[Theorem 1.19]{bib-1}}}.

\emph{Justification.}~\textcolor{accent}{\mbox{\cite[Theorem 1.19]{bib-1}}} proves the assertion, including complete positivity. In its factorisation a blockwise transpose on the intermediate algebra occurs twice and cancels. The two factors are completely positive even when neither comparison map is. We use the round trip itself to construct a continuous response. \(\square\)

The powers \(M^n\) describe repeated application of the same response. Chapter 3 asks when an encounter realises the average below.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.2}\textcolor{accent}{\textbf{Definition 1.2 (Poisson response).}} The response family associated with the pair is

\[
P_t=e^{t(M-\mathrm{id})}
=e^{-t}\sum_{n=0}^{\infty}\frac{t^n}{n!}M^n,
\qquad t\ge0.
\tag{1.1}\label{eq-1.1}
\]

This is a specified functional calculus of the existing round trip. The parameter \(t\) is dimensionless. Its interpretation as elapsed time, or the identification of \(P_t\) with an actual evolution, would require a further result relating a process to this construction.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.3}\textcolor{accent}{\textbf{Theorem 1.3 (Retained modes and convergence).}} Every \(P_t\) is UCP, preserves \(\rho_S\)-expectations, and is KMS-self-adjoint. For \(t>0\), its fixed algebra is \(\mathcal F=\mathcal F_{S|U}\). Let \(E_{\mathcal F}\) denote the KMS-orthogonal projection onto \(\mathcal F\). Then \(P_t\) converges in norm to \(E_{\mathcal F}\). If \(M\ne\mathrm{id}\), the number

\[
\gamma=1-\max\{\mu:\mu\in\operatorname{spec}(M),\ \mu<1\}>0
\]

is determined by the pair, and

\[
\|P_tA-E_{\mathcal F}A\|_{\mathrm{KMS}}
\le e^{-\gamma t}\|A-E_{\mathcal F}A\|_{\mathrm{KMS}}.
\tag{1.2}\label{eq-1.2}
\]

If \(M=\mathrm{id}\), \(P_t=E_{\mathcal F}=\mathrm{id}\) and there is no decaying complement. These conclusions also hold for any UCP map on a finite-dimensional algebra that preserves a faithful reference density and is self-adjoint in its KMS inner product with spectrum in \([0,1]\).

\emph{Proof.} For the general map, a fixed element \(B\) satisfies \(M(B^*B)\ge B^*B\) by Schwarz. Pairing with the faithful invariant state forces equality, and likewise for \(BB^*\). The multiplicative-domain identities then show that fixed elements form a unital star-algebra. This includes the pair-derived \(\mathcal F\) already identified in Proposition \hyperref[res-1.1]{1.1}.

The series in \hyperref[eq-1.1]{(1.1)} is norm convergent and its nonnegative coefficients sum to one. Powers of a UCP map are UCP; the finite-dimensional CP cone is closed. Expectation preservation and KMS self-adjointness follow term by term. Diagonalise \(M\) in its KMS Hilbert space. An eigenoperator with eigenvalue \(\mu\) evolves by \(e^{-t(1-\mu)}\). For \(t>0\), this factor is one exactly at \(\mu=1\) and tends to zero otherwise as \(t\to\infty\). The finite spectral decomposition proves the limit and \hyperref[eq-1.2]{(1.2)}. \(\square\)

The limit is an actual conditional expectation. Its state reference differs from the blank reference of the trace-orthogonal rendering in \cite[Definition 1.9]{bib-1},~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-1}}} and~\textcolor{accent}{\mbox{\cite[Theorem 1.11]{bib-1}}}, so its entropy decomposition must retain that distinction.

For a faithful reference state, Takesaki's theorem~\textcolor{accent}{\mbox{\cite{bib-9}}} relates existence of a state-preserving conditional expectation to modular invariance. The entropy identity below is the conditional-expectation chain rule~\textcolor{accent}{\mbox{\cite{bib-10}}}. Here we identify the dual map for this response, spell out the support argument for singular inputs and establish strict decay away from the fixed states.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.4}\textcolor{accent}{\textbf{Theorem 1.4 (Retained and transient relative entropy).}} \(E_{\mathcal F}\) is a \(\rho_S\)-preserving conditional expectation onto \(\mathcal F\), and it commutes with the modular automorphisms of \(\rho_S\) on \(\mathcal C_S\). Write \(E_{\mathcal F,*}\) and \(P_{t,*}\) for the own-trace state duals. For every supported density \(\sigma\),

\[
D_S(\sigma\Vert\rho_S)
=D_S(\sigma\Vert E_{\mathcal F,*}\sigma)
+D_S(E_{\mathcal F,*}\sigma\Vert\rho_S).
\tag{1.3}\label{eq-1.3}
\]

The second term is constant along \(P_{t,*}\sigma\). The first is nonincreasing, and the total relative entropy decreases strictly at every positive extent unless \(M_*\sigma=\sigma\). The limiting state is \(E_{\mathcal F,*}\sigma\), which need not be \(\rho_S\). The statement holds under the general map hypotheses of Theorem \hyperref[res-1.3]{1.3} as well as for the pair-derived response.

\emph{Proof.} \(E_{\mathcal F}\) is UCP, idempotent and state-preserving by Theorem \hyperref[res-1.3]{1.3}. For \(B\in\mathcal F\), both \(B^*B\) and \(BB^*\) belong to \(\mathcal F\) and are fixed. Equality in the UCP Schwarz inequalities puts \(B\) in the multiplicative domain, giving

\[
E_{\mathcal F}(BAC)=B E_{\mathcal F}(A)C\qquad(B,C\in\mathcal F).
\]

Thus \(E_{\mathcal F}\) is a conditional expectation.

\textbf{Multiplicity spaces.} The finite block form makes both the modular and entropy statements explicit. Write \(\mathcal C_S=\bigoplus_cM_{n_c}\) and \(\mathcal F=\bigoplus_aM_{k_a}\). In block \(c\) the inclusion has multiplicity spaces of dimensions \(m_{ac}\). Bimodularity kills off-diagonal \(a\)-blocks and makes the expectation a sum of slices

\[
[E_{\mathcal F}(X)]_a=\sum_c(\mathrm{id}_{k_a}\otimes
\operatorname{Tr}(\tau_{ac}\,\cdot))(X_{ac}),
\qquad \sum_c\operatorname{Tr}\tau_{ac}=1.
\]

For each nonzero incidence, apply the expectation to a positive matrix on the multiplicity space tensored with the identity on the simple factor, zero elsewhere. Positivity makes the corresponding slice functional positive, so \(\tau_{ac}\ge0\). Applying the expectation to the unit gives the displayed normalisation.

State preservation forces the reference blocks to be

\[
(\rho_S)_{ac}=\rho_a^L\otimes\tau_{ac}.
\]

All factors are faithful on nonzero incidence blocks. Modular conjugation of \(B_a\otimes I\) acts through \((\rho_a^L)^{it}\) on its first factor; the slicing functional is invariant under conjugation by \(\tau_{ac}^{it}\). Hence \(\mathcal F\) is modular invariant and \(E_{\mathcal F}\) commutes with the modular group.

\textbf{Entropy decomposition.} If \(\sigma_a^L\) is the restriction of \(\sigma\) to the \(a\)-th block of \(\mathcal F\), the dual expectation has blocks

\[
(E_{\mathcal F,*}\sigma)_{ac}=\sigma_a^L\otimes\tau_{ac}.
\]

Put \(\eta=E_{\mathcal F,*}\sigma\), \(q_a=\operatorname{supp}\sigma_a^L\) and \(Q=\operatorname{supp}\eta=\bigoplus_{a,c}(q_a\otimes I_{m_{ac}})\in\mathcal F\). The positive-support criterion~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-1}}} gives \(\operatorname{supp}\sigma\le Q\): every zero restricted projection annihilates \(\sigma\). The exact compressed logarithmic identity is

\[
Q(\log_+\eta-\log\rho_S)Q
=\bigoplus_{a,c}\left[
q_a(\log_+\sigma_a^L-\log\rho_a^L)q_a\otimes I_{m_{ac}}
\right]\in\mathcal F.
\]

Both \(\sigma\) and \(\eta\) are supported on \(Q\) and agree on \(\mathcal F\), so their difference has zero pairing with \(\log_+\eta-\log\rho_S\). This uses the displayed compression, without requiring \(q_a\) to commute with \(\rho_a^L\). The supported three-state identity~\textcolor{accent}{\mbox{\cite[Lemma 1.5]{bib-1}}} proves \hyperref[eq-1.3]{(1.3)}, including singular \(\sigma\). The block argument retains the reference \(\rho_S\); it does not replace this expectation by the tracial one.

\textbf{Strict decrease.} The dual \(P_{t,*}\) is CPTP and fixes \(\rho_S\), so data processing gives monotonicity of \(D_S(P_{t,*}\sigma\Vert\rho_S)\). By Theorem \hyperref[res-1.3]{1.3}, \(P_t E_{\mathcal F}=E_{\mathcal F}P_t=E_{\mathcal F}\). Dualising \(P_t E_{\mathcal F}=E_{\mathcal F}\) gives \(E_{\mathcal F,*}P_{t,*}\sigma=E_{\mathcal F,*}\sigma\). This proves constancy of the retained term and monotonicity of the transient term. For strictness, the Poisson mixture contains \(\sigma\) and \(M_*\sigma\) with positive weights at every \(t>0\). Group the remaining Poisson terms into one normalised tail. Its relative entropy is at most \(D_S(\sigma\Vert\rho_S)\) by data processing for each iterate, convexity for finite truncations and continuity at the faithful reference. If the first two states differ, strict convexity on their mixture gives strict decrease even after including the tail. If they agree, the entire trajectory is stationary. \(\square\)

\roomfor{100pt}
\subsection{1.2 Which contrasts decay?}\label{which-contrasts-decay}

The canonical response supplies a quantitative form of loss of accessible contrast without a spatial metric or a sampling-price law. Fix the pair configuration of §\hyperref[the-round-trip-and-its-retained-algebra]{1.1} on the supported algebra \(\mathcal C_S=p_S\mathcal A_Sp_S\), where its reference density \(\rho_S\) is faithful. Let

\[
P_t=\exp[t(M_{S|U}-\mathrm{id})],\qquad \mathcal F=\mathcal F_{S|U}.
\]

The map \(E_{\mathcal F}\) is the reference-preserving conditional expectation obtained as the limit of this response. It is not generally the own-trace expectation used in~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-1}}}. The parameter \(t\) remains the dimensionless response parameter.

For two state functionals \(\nu_0,\nu_1\) on \(\mathcal C_S\), put \(\ell=\nu_0-\nu_1\). In the reference KMS Hilbert space write \(\ell(A)=\langle y,A\rangle_{\mathrm{KMS}}\). Finite dimension and faithfulness make the Riesz representative \(y\) unique. For a unital test \(^*\)-algebra \(\mathcal I\subseteq\mathcal C_S\), define the accessible contrast

\[
d_{\mathcal I}(t)=
\sup_{0\le A\le p_S,\ A\in\mathcal I}|\ell(P_tA)|.
\]

It is the largest change in an accessible two-outcome probability.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.5}\textcolor{accent}{\textbf{Theorem 1.5 (Retained and transient contrast).}} If \(M_{S|U}\ne\mathrm{id}\), let \(\gamma=\min_{\lambda<1}(1-\lambda)>0\), where \(\lambda\) ranges over its eigenvalues. Then

\[
\left|d_{\mathcal I}(t)-d_{\mathcal I}(\infty)\right|
\le e^{-\gamma t}\|(\mathrm{id}-E_{\mathcal F})y\|_{\mathrm{KMS}},
\quad
d_{\mathcal I}(\infty)=
\sup_{0\le A\le p_S,\ A\in\mathcal I}|\ell(E_{\mathcal F}A)|.
\tag{1.4}\label{eq-1.4}
\]

Exact indistinguishability at parameter \(t\) is equivalent to \(\ell\) vanishing on \(P_t(\mathcal I)\). Asymptotic indistinguishability is equivalent to its vanishing on \(E_{\mathcal F}(\mathcal I)\). If the latter holds, every accessible probability difference is at most \(\epsilon>0\) once

\[
t\ge\max\left\{0,\frac1\gamma
\log\frac{\|(\mathrm{id}-E_{\mathcal F})y\|_{\mathrm{KMS}}}{\epsilon}\right\},
\tag{1.5}\label{eq-1.5}
\]

with the zero-norm case already indistinguishable. For full supported access, distinct initial states remain distinct at every finite \(t\).

\emph{Proof.} The spectral estimate Theorem \hyperref[res-1.3]{1.3} gives \(P_tE_{\mathcal F}=E_{\mathcal F}\) and \(\|(P_t-E_{\mathcal F})z\|_{\mathrm{KMS}}\le e^{-\gamma t}\|(\mathrm{id}-E_{\mathcal F})z\|_{\mathrm{KMS}}\). Both maps are self-adjoint in this pairing. Thus

\[
|\ell((P_t-E_{\mathcal F})A)|
\le e^{-\gamma t}\|(\mathrm{id}-E_{\mathcal F})y\|_{\mathrm{KMS}}\|A\|_{\mathrm{KMS}}.
\]

For an effect, \(\|A\|_{\mathrm{KMS}}\le\|A\|_{\mathrm{op}}\le1\). To see the first inequality, diagonalise \(\rho_S\) and use \(\sqrt{\lambda_i\lambda_j}\le(\lambda_i+\lambda_j)/2\) in the KMS norm square; the resulting terms are bounded by \(\|A\|_{\mathrm{op}}^2\operatorname{tr}_S\rho_S\). Taking suprema and using \(|\sup f-\sup g|\le\sup|f-g|\) proves \hyperref[eq-1.4]{(1.4)}. Effects linearly span \(\mathcal I\), giving both zero criteria. Solving the bound gives \hyperref[eq-1.5]{(1.5)}. Finally, the matrix exponential \(P_t\) is invertible as a linear map at finite \(t\). If full-access \(\ell\circ P_t=0\), then \(\ell=0\). Its inverse need not be a positive map. \(\square\)

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.6}\textcolor{accent}{\textbf{Example 1.6 (Two reference distinctions).}} For an uncorrelated pair,~\textcolor{accent}{\mbox{\cite[Theorem 1.19]{bib-1}}} gives

\[
M(A)=\operatorname{tr}_S(\rho_S A)p_S,
\qquad
P_{t,*}\sigma=e^{-t}\sigma+(1-e^{-t})\rho_S.
\]

When \(\rho_S\) is faithful and nonuniform, starting at the supported blank produces positive own cost at every \(t>0\). Thus the contracting quantity in Theorem \hyperref[res-1.4]{1.4} is displacement from \(\rho_S\), not automatically cost relative to \(\beta_S\). A proper support corner also retains the original capacity offset: \(D_S(\sigma\Vert\beta_S)=\log(n_S/r_S)+D_S(\sigma\Vert p_S/r_S)\).

The response need not commute with modular conjugation. On two cells take

\[
\Omega=\tfrac14(I\otimes I+\tfrac12Z\otimes I
+\tfrac12X\otimes Z).
\]

It is faithful, since the two nonscalar terms anticommute and their squared coefficient sum is 1/2. Its first marginal is \(\rho_S=(I+Z/2)/2\), and its second is blank. Direct slicing gives \(M(X)=X/(2\sqrt3)\) and \(M(Y)=0\). Modular conjugation by the nonuniform \(\rho_S\) rotates the \(X,Y\) plane, so \(M\) and \(P_t\) fail modular covariance. Their limiting scalar expectation is nevertheless modular covariant, as Theorem \hyperref[res-1.4]{1.4} requires. The KMS pairing used here must therefore remain distinct from the GNS pairing \(\operatorname{tr}(\rho_S A^*B)\).

\roomfor{100pt}
\subsection{1.3 One relation, several response schedules}\label{one-relation-several-response-schedules}

Two response schedules may agree on the retained observables yet suppress transient readings at different rates. We ask which predictions survive this freedom and which need an additional measurement of the rate.

Keep the supported pair configuration of §\hyperref[the-round-trip-and-its-retained-algebra]{1.1}, with \(\mathcal C_S=p_S\mathcal A_Sp_S\), faithful reference \(\rho=\rho_S\), round trip \(M=M_{S|U}\), and retained algebra \(\mathcal F=\operatorname{Fix}M\). All traces and units retain that supported meaning. We now compare several response schedules constructed from the same fixed relation.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.7}\textcolor{accent}{\textbf{Theorem 1.7 (Response schedules and their retained information).}} For a finite list \(a_1,\ldots,a_m\ge0\), not all zero, put

\[
L_a=\sum_{n=1}^m a_n(M^n-\mathrm{id}),
\qquad T_t^a=e^{tL_a}.
\tag{1.6}\label{eq-1.6}
\]

Every \(T_t^a\), \(t\ge0\), is UCP, reference preserving and KMS self-adjoint. At positive extent its fixed algebra is \(\mathcal F\), and its norm limit is the same expectation \(E_{\mathcal F}\) for every list. On a \(\mu\)-eigenspace of \(M\), its decay rate is

\[
\gamma_a(\mu)=\sum_{n=1}^m a_n(1-\mu^n).
\tag{1.7}\label{eq-1.7}
\]

This function is strictly decreasing on \([0,1]\) and vanishes exactly at one. The state duals therefore share the stationary states and the retained/transient relative-entropy decomposition of Theorem \hyperref[res-1.4]{1.4}, with strict contraction away from stationarity.

If \(M\ne\mathrm{id}\), the generators \(M-\mathrm{id}\) and \(M^2-\mathrm{id}\) differ only by a positive scale exactly when \(M\) has one distinct eigenvalue below one. If that eigenvalue is \(\mu_0\), then \(M^2-\mathrm{id}=(1+\mu_0)(M-\mathrm{id})\).

\emph{Proof.} Set \(A=\sum_n a_n>0\) and \(Q=A^{-1}\sum_n a_nM^n\). The map \(Q\) satisfies the general hypotheses of Theorem \hyperref[res-1.3]{1.3}. Its eigenvalue on a \(\mu\)-mode is \(q(\mu)=A^{-1}\sum_na_n\mu^n\). This is strictly increasing on \([0,1]\) and equals one exactly at \(\mu=1\). Thus \(Q\) has the same fixed space and KMS spectral projection as \(M\). Applying Theorem \hyperref[res-1.3]{1.3} and Theorem \hyperref[res-1.4]{1.4} to \(Q\) at extent \(At\) proves complete positivity, the common expectation, and the retained/transient entropy account with strict contraction. The decay rate \(A(1-q(\mu))\) is \hyperref[eq-1.7]{(1.7)}.

On every \(\mu<1\) eigenspace, proportionality of the two displayed generators requires

\[
\frac{1-\mu^2}{1-\mu}=1+\mu
\]

to equal one common scalar. This occurs exactly when the complementary spectrum has one value; spectral decomposition also proves sufficiency. If \(M=\mathrm{id}\), both generators vanish. \(\square\)

The coefficients in \hyperref[eq-1.6]{(1.6)} quantify a comparison class. The positive series is a mathematical construction and does not assert a random firing mechanism. Different coefficient lists can even produce the same map on a finite spectrum. Conversely, fixing their sum does not remove the freedom in rate shape: when \(\sum_n a_n=1\),

\[
1-\mu\le\gamma_a(\mu)\le1,
\qquad
\gamma_a(\mu)\le\Big(\sum_nna_n\Big)(1-\mu),
\]

yet the ratios between different modes can vary.

An actual pair exhibits this freedom. On two cells take

\[
\Omega=\tfrac14(I\otimes I+\tfrac12Z\otimes Z+
\tfrac14X\otimes X).
\]

Its eigenvalues are \(7/16,5/16,3/16,1/16\), and both marginals are blank. Direct slicing gives

\[
M(X)=X/16,\qquad M(Y)=0,\qquad M(Z)=Z/4.
\]

The two generators in Theorem \hyperref[res-1.7]{1.7} have respective rates \((15/16,1,3/4)\) and \((255/256,1,15/16)\) on \((X,Y,Z)\). Their \(X\)-to-\(Z\) rate ratios are \(5/4\) and \(17/16\). They have the same reference, retained algebra, limiting reconstruction, symmetries and strictly decreasing cost, but no common clock rescaling identifies them. Those properties alone therefore do not select an actual law.

This freedom should not be confused with the state-only Hamiltonian obstruction.~\textcolor{accent}{\mbox{\cite[Theorem 4.1]{bib-1}}} concerns an equivariantly assigned self-adjoint matrix and its commutator action. It does not prohibit every CP map constructed from a state. For example, the reference-reset generator from Example \hyperref[res-1.6]{1.6},

\[
R_\rho(B)=\operatorname{tr}_{\mathcal C_S}(\rho B)p_S-B,
\]

is nonzero on a nontrivial supported algebra and covariant under simultaneous transport of the state and observable. Its exponential is exactly the uncorrelated-pair response already calculated there. It fixes its defining state while changing alternative inputs, so the Hamiltonian obstruction does not prohibit this response construction.

There is nevertheless a sharp distinction between the two kinds of map. A reference-preserving unitary group has a Hamiltonian commuting with \(\rho\), and its observable generator is KMS skew-adjoint. Each \(L_a\) is KMS self-adjoint and nonpositive. If these generators were equal, they would be both self-adjoint and skew-adjoint and hence zero. An actual local reduction can still realise a response channel, as the finite construction below demonstrates; that requires its represented parent and preparation.

\roomfor{100pt}
\subsection{1.4 Future predictions and least-cost reconstruction}\label{future-predictions-and-least-cost-reconstruction}

The rate ambiguity leaves a positive structure unchanged. Let \(\Pi_\mu\) denote the KMS spectral projection of \(M\), and let \(\mathcal I\subseteq\mathcal C_S\) be a supplied unital test \(^*\)-algebra. Define

\[
\Sigma_{\mathcal I}(M)=\{\mu:\Pi_\mu(\mathcal I)\ne0\},
\qquad
\mathcal V_M(\mathcal I)=
\operatorname{span}_{\mathbb C}\{M^kB:B\in\mathcal I,\ 0\le k<r\},
\]

where \(r\) is the number of distinct eigenvalues of \(M\). The first identifies visible modes. The second is the finite linear space of readings needed for every future prediction through that interface.

The span of future readings is the observable space used in exact model reduction~\textcolor{accent}{\mbox{\cite{bib-11}}}. Here spectral interpolation gives the same space for every nonzero schedule in the stated class. We distinguish the linear space needed for prediction from the algebra it generates.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.8}\textcolor{accent}{\textbf{Theorem 1.8 (Prediction envelope and visible rates).}} For every nonzero coefficient list in Theorem \hyperref[res-1.7]{1.7},

\[
\operatorname{span}_{t\ge0}T_t^a(\mathcal I)
=\mathcal V_M(\mathcal I)
=\bigoplus_{\mu\in\Sigma_{\mathcal I}(M)}\Pi_\mu(\mathcal I).
\]

This is the smallest \(M\)-invariant operator system containing \(\mathcal I\), and also the smallest \(L_a\)-invariant one.

Two such families give identical probabilities for every initial supported state, every effect in \(\mathcal I\), and every extent if and only if their rates agree on \(\Sigma_{\mathcal I}(M)\). They agree after a common time rescaling \(t\mapsto ct\), \(c>0\), if and only if \(\gamma_a(\mu)=c\gamma_b(\mu)\) on that visible spectrum.

\emph{Proof.} Each spectral projection is a polynomial in \(M\) of degree below \(r\), by Lagrange interpolation. This proves equality of the two finite spans. Real spectral polynomials preserve adjoints; the span contains the unit and is therefore an operator system. Its invariance and minimality follow from its construction.

The numbers \(-\gamma_a(\mu)\) are distinct for distinct \(\mu\). Interpolation therefore also expresses \(M\) as a polynomial in \(L_a\). Their invariant spans from \(\mathcal I\) coincide. The span of \(e^{tL_a}\mathcal I\) contains every derivative at zero because it is a closed finite-dimensional subspace. It consequently contains every \(L_a^k\mathcal I\); spectral calculus gives the reverse inclusion.

For operational equivalence, equality of expectations for every state means equality of evolved effects as operators. Effects span \(\mathcal I\). Applying \(\Pi_\mu\) to the difference gives

\[
(e^{-t\gamma_a(\mu)}-e^{-t\gamma_b(\mu)})\Pi_\mu(B)=0.
\]

Every visible mode forces equality of its rates. This is also sufficient, and the same argument proves the rescaled statement. \(\square\)

In the preceding two-cell example, the \(Z\)-interface sees only \(\{1,1/4\}\). One time calibration matches its predictions under both schedules. Adding \(X\) access exposes the incompatible second rate ratio. The response envelope is determined by the relation and interface even when the observed rates require further discrimination. If the interface contains only scalars, all schedules are indistinguishable through it. With a single nonconstant visible eigenvalue they can be matched by one scale; two visible modes can distinguish their relative rates. These are statements about all possible initial states. A particular preparation can fail to excite a visible mode, so a single observed trajectory can carry less information than the complete interface comparison.

\textbf{When does least cost give the right prediction?} Here \(E_{\mathcal I}\) denotes the trace-orthogonal expectation, generally different from the reference-preserving \(E_{\mathcal F}\). Applied within \(\mathcal C_S\), the room and rendering theorem gives

\[
\sigma_0=E_{\mathcal I}(\sigma)
=\mu_{\mathcal C_S|\mathcal I}^{-1}\sigma_{\mathcal I}.
\]

This is the unique least-cost lift of the interface density in the supported algebra. Its excess cost is \(D_{\mathcal C_S}(\sigma\Vert\sigma_0)\). If the original family has a proper support corner, cost to its original blank retains the offset \(\log(n_S/r_S)\); changing support does not erase the original capacity. In full form, with \(\beta_{\mathcal C_S}=p_S/r_S\),

\[
D_S(\sigma\Vert\beta_S)
=\log(n_S/r_S)+D_{\mathcal C_S}(\sigma\Vert\beta_{\mathcal C_S}),
\]

while the latter divergence splits into the rendered cost and \(D_{\mathcal C_S}(\sigma\Vert\sigma_0)\). This exact variational identity is already available. The additional question is whether the data retained by the optimiser suffice for the process one intends to predict.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.9}\textcolor{accent}{\textbf{Theorem 1.9 (Exact reconstruction for a later test).}} Let \(\mathcal T:\mathcal O\to\mathcal C_S\) be the UCP observable map of a specified later process. Replacing every initial density \(\sigma\) by \(E_{\mathcal I}\sigma\) leaves every output probability unchanged if and only if

\[
E_{\mathcal I}\mathcal T=\mathcal T,
\qquad\text{equivalently}\qquad
\mathcal T(\mathcal O)\subseteq\mathcal I.
\tag{1.8}\label{eq-1.8}
\]

Equivalently, \(\mathcal T\) factors through the inclusion of \(\mathcal I\) by a UCP map into that algebra.

For a finite observable semigroup \(T_t=e^{tL}\), reconstruction at \(\mathcal I\) predicts all future \(\mathcal I\)-effects for every input exactly when

\[
T_t(\mathcal I)\subseteq\mathcal I\quad(t\ge0),
\qquad\text{equivalently}\qquad L(\mathcal I)\subseteq\mathcal I.
\]

For Theorem \hyperref[res-1.7]{1.7} this is equivalent to \(M(\mathcal I)\subseteq\mathcal I\), independently of the coefficients. Without this invariance, the exact linear prediction data are the restrictions to \(\mathcal V_M(\mathcal I)\). The smallest unital star-subalgebra supplying every such prediction is

\[
\mathcal J=\operatorname{alg}^*(\mathcal V_M(\mathcal I)).
\]

Least-cost reconstruction from \(\mathcal J\) is therefore sufficient for all these forecasts.

\emph{Proof.} Trace self-adjointness of the expectation makes the difference of output expectations

\[
\operatorname{tr}_{\mathcal C_S}
[\sigma(\mathcal T(B)-E_{\mathcal I}\mathcal T(B))].
\]

States separate self-adjoint operators, proving \hyperref[eq-1.8]{(1.8)}. Range inclusion is exactly factorisation through the subalgebra; complete positivity into that subalgebra follows from inherited positivity at every matrix level.

Apply this criterion to \(T_t\) restricted to the output interface. Differentiation at zero gives necessity of generator invariance, and the exponential series gives sufficiency. The polynomial interpolation in Theorem \hyperref[res-1.8]{1.8} makes \(M\)- and \(L_a\)-invariance equivalent. Finally, Theorem \hyperref[res-1.8]{1.8} supplies the exact prediction span. Every subalgebra supplying its expectations must contain that span, hence its generated algebra; the converse follows because every evolved effect belongs to it. \(\square\)

The operator system can be smaller than its algebraic closure. Taking the latter does not show that all its products are executed tests. Nor must this generated algebra itself be invariant under an arbitrary dissipative generator. The result identifies sufficient initial data for the specified forecasts. Equality for one particular state and selected tests can also occur without the universal factorisation; actual equality with the least-cost state requires vanishing retention divergence.

A native example shows the distinction. Set

\[
N=(X+Z)/\sqrt2,\qquad
\Omega_a=(I\otimes I+aN\otimes Z)/4,
\qquad0<a<1.
\]

This faithful pair has blank marginals and satisfies \(M(N)=a^2N\), while \(M((X-Z)/\sqrt2)=M(Y)=0\). The states \(\sigma_\pm=(I\pm X)/2\) agree on \(\mathcal I=\operatorname{span}\{I,Z\}\), with least-cost lift \(I/2\). Nevertheless,

\[
P_t(Z)=\tfrac12[(e^{-(1-a^2)t}-e^{-t})X+
(e^{-(1-a^2)t}+e^{-t})Z].
\]

Their probabilities for \((I+Z)/2\) differ by \(\tfrac12(e^{-(1-a^2)t}-e^{-t})>0\) at every positive extent. The missing prediction data are exactly the \(X\) reading: \(\mathcal V_M(\mathcal I)=\operatorname{span}\{I,X,Z\}\), whose algebraic closure is \(M_2\). Least cost supplies a canonical attribution; it does not remove an observable dependence on the actual input.

\roomfor{100pt}
\subsection{1.5 Binary records, response horizons and mixing}\label{binary-records-response-horizons-and-mixing}

Recall the two binary sites in~\textcolor{accent}{\mbox{\cite[§2.5]{bib-2}}}. Write \(\Omega_c=(I+cZ\otimes Z)/4\) for \(-1\le c\le1\). Both sides are blank, so in the Pauli basis the two comparison maps have entries given by the joint expectations. The only nonzero entries are \(1\) for the identities and \(c\) for the two \(Z\) tests. Each map therefore sends \(Z\) to \(cZ\) and kills \(X,Y\). The round trip sends \(Z\) to \(c^2 Z\). Exponentiating \(M_c-\mathrm{id}\) multiplies the \(Z\) contrast by \(e^{-(1-c^2)t}\) and the other two contrasts by \(e^{-t}\). At \(|c|=1\) the diagonal algebra is fixed. For \(|c|<1\) only scalars remain. The faithful examples \(c=0,1/2\) already give distinct rates under identical one-site records.

\textbf{How long does the record remain informative?} Theorem \hyperref[res-1.5]{1.5} converts the pair-derived response spectrum into an accessible contrast bound. It separates a retained contrast from its exponentially bounded transient, using the reference KMS norm and the actual test algebra. Its conditional expectation preserves the pair's reference state; it need not be the own-trace rendering used for least-cost attribution.

This defines a horizon for a specified contrast and tolerance. It is obtained from the pair's response spectrum; no length, speed, universal error tolerance or acquisition price has been added. A physical horizon requires a further identification of the parameter and the accessible algebra with an actual observation process. If the limit contrast is positive, the pair retains a readable remnant, irrespective of the decay of its other components.

Apply this test to the pair \(\Omega_c\) just calculated. For \(|c|<1\) and \(0\le b\le1\), initial cell states \((I\pm bZ)/2\) have accessible probability difference exactly \(be^{-(1-c^2)t}\). For \(0<\epsilon<b\) it first reaches tolerance \(\epsilon\) at \(t=\log(b/\epsilon)/(1-c^2)\). For \(\epsilon\ge b\) the tolerance is met initially. A positive initial contrast vanishes only in the limit. At \(|c|=1\), the same \(Z\)-contrast persists while \(X,Y\)-contrasts decay. The one pair calculation thus distinguishes a finite tolerance horizon from an exactly retained record.

For the pair-derived Poisson response of §\hyperref[the-round-trip-and-its-retained-algebra]{1.1}, a scalar fixed algebra gives convergence of every supported input state to the defining reference density: the limiting observable map is \(A\mapsto\operatorname{tr}_S(\rho_S A)p_S\). This limit is the supported own blank precisely when \(\rho_S=p_S/\operatorname{tr}_S(p_S)\). With a larger fixed algebra, the limiting state is \(E_{\mathcal F,*}\sigma\), and retained readings survive. These conclusions use the specified response semigroup; self-adjointness and unitality alone would not ensure convergence of arbitrary discrete channel iterates. Calling the scalar-retention case a liquid and the larger-retention case a glass requires their spatial, mechanical and time-scale properties. A gap that is positive at every finite size can still vanish along a growing family, and finite convergence cannot settle a thermodynamic phase transition.

\textbf{Conditional forecasts.} Independence is sufficient for frequency concentration, but it is not necessary. Any finite record law supplies conditional forecasts. For \(N\ge1\), let \(X_k\in\{0,1\}\) indicate a designated outcome at use \(k=1,\ldots,N\), and put

\[
p_k=\mathbb E[X_k\mid X_1,\ldots,X_{k-1}],\qquad
\widehat f_N=\frac1N\sum_{k=1}^NX_k,\qquad
\bar p_N=\frac1N\sum_{k=1}^Np_k.
\]

These expectations are evaluations in the finite commutative record algebra. Zero-weight histories may be assigned arbitrary conditional values. The predictable average \(\bar p_N\) can differ between histories.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-1.10}\textcolor{accent}{\textbf{Theorem 1.10 (Forecast tracking and response-controlled weights).}} Every finite record law satisfies

\[
\mathbb E[(\widehat f_N-\bar p_N)^2]
=\frac1{N^2}\sum_{k=1}^N\mathbb E[p_k(1-p_k)]
\le\frac1{4N}.
\]

For \(\epsilon>0\), \(b\ge0\), \(w\in\mathbb R\) and \(0\le\delta\le1\), if \(\Pr(|\bar p_N-w|>b)\le\delta\), then

\[
\Pr(|\widehat f_N-w|>b+\epsilon)
\le\delta+\frac1{4N\epsilon^2}.
\]

For the native response, fix an effect \(Q\in\mathcal C_S\) with

\[
E_{\mathcal F}(Q)=wp_S,\qquad w=\operatorname{tr}_S(\rho_SQ).
\]

Suppose each reading follows a local response \(P_{t_k,*}\), with \(t_k\ge0\), applied to a conditional source density \(\eta_h\in\mathcal C_S\). These states may depend on arbitrary preceding records but remain supported on \(p_S\). For \(M\ne\mathrm{id}\), let \(\gamma>0\) be the KMS gap derived in Theorem \hyperref[res-1.3]{1.3}, let \(\rho_{\min}>0\) be the smallest supported reference eigenvalue, and set

\[
\kappa_Q=\sqrt{\rho_{\min}^{-1}-1}\,
\|Q-wp_S\|_{\mathrm{KMS}}.
\]

Then every positive-weight preceding history obeys

\[
|p_k(h)-w|\le\kappa_Qe^{-\gamma t_k}.
\]

If \(t_k\ge a_k\ge0\), with deterministic lower bounds, then for every \(\epsilon>0\),

\[
\Pr(|\widehat f_N-w|>b_N+\epsilon)
\le\frac1{4N\epsilon^2},\qquad
b_N=\frac{\kappa_Q}{N}\sum_{k=1}^Ne^{-\gamma a_k}.
\]

If \(M=\mathrm{id}\), the scalar-retention condition instead gives \(Q=wp_S\). Every conditional forecast is then \(p_k(h)=w\), and the last probability bound holds with \(b_N=0\), without a positive gap.

\emph{Proof.} The differences \(D_k=X_k-p_k\) have conditional mean zero. For \(j<k\), \(D_j\) is determined by the earlier history, so \(\mathbb E[D_jD_k]=0\). Their conditional variances are \(p_k(1-p_k)\). Expanding the squared sum proves the first identity and bound. Chebyshev's inequality gives \(\Pr(|\widehat f_N-\bar p_N|\ge\epsilon)\le1/(4N\epsilon^2)\). The triangle inequality and a union bound prove the forecast-bias statement.

For the native estimate, the KMS representative of the functional \(\eta-\rho_S\) is

\[
G_\eta=\rho_S^{-1/2}\eta\rho_S^{-1/2}-p_S.
\]

Its squared norm satisfies

\[
\|G_\eta\|_{\mathrm{KMS}}^2
=\operatorname{tr}(\eta\rho_S^{-1/2}\eta\rho_S^{-1/2})-1
\le\rho_{\min}^{-1}\operatorname{tr}(\eta^2)-1
\le\rho_{\min}^{-1}-1.
\]

The first inequality bounds the Hilbert--Schmidt norm of \(\rho_S^{-1/4}\eta\rho_S^{-1/4}\); the second uses positivity and unit trace. Since \(E_{\mathcal F}(Q-wp_S)=0\), Theorem \hyperref[res-1.3]{1.3} and Cauchy--Schwarz give

\[
|\operatorname{tr}[\eta P_{t_k}(Q-wp_S)]|
=|\langle G_\eta,P_{t_k}(Q-wp_S)\rangle_{\rm KMS}|
\le\kappa_Qe^{-\gamma t_k}.
\]

The reference contribution vanishes by invariance. This bound is uniform over the conditional preparations. If their history \(h\) includes finer records than the binary sequence, conditional averaging preserves the bound for the coarser history. Averaging over uses yields \(|\bar p_N-w|\le b_N\). Apply the first part with \(\delta=0\). If \(M=\mathrm{id}\), then \(E_{\mathcal F}=\mathrm{id}\); the scalar-retention condition makes every supported density's expectation of \(Q\) equal to \(w\), proving the separate identity-response clause. \(\square\)

The first conclusion tracks the actual conditional forecast for every finite joint law. In a perfectly correlated all-zero/all-one record, the first value fixes later forecasts; their average remains near that value. The theorem does not assign independent-trial frequencies to that example.

The second conclusion gives a computable alternative to independence. It requires a specified response step and a test whose retained component is scalar. This holds for every effect when \(\mathcal F\) is scalar, and for some effects in larger retained algebras. When the average of \(e^{-\gamma a_k}\) tends to zero, the finite estimates concentrate at the native weight \(w\); a fixed minimum extent gives a controlled nonzero bias band. If \(M=\mathrm{id}\), there is no decaying complement or positive gap: the scalar-retention condition then says \(Q=wp_S\), an already state-independent test.

These are finite bounds for the named process. They neither select the response as the actual evolution nor identify its extent with elapsed time. They establish how arbitrary memory in preceding records can be tolerated once the stated conditional mixing property is present.

\clearpage

\roomfor{146pt}
\setlength{\parskip}{5.8pt plus 1pt minus 1pt}
\section{2. Admissible rates and visible modes}\label{admissible-rates-and-visible-modes}

Different response schedules can retain exactly the same readings. To distinguish them, fix the symmetry required of the generator and examine the rates it permits. We use the finite semigroup results of \mbox{\cite{bib-3,bib-4}} with the reference pairing specified below.

\roomfor{100pt}
\subsection{2.1 Tracial generators and their order}\label{tracial-generators-and-their-order}

Call a generator \textbf{tracial symmetric} when it generates a CPTP semigroup on a full matrix algebra and is Hilbert--Schmidt self-adjoint. The generator annihilates \(I\). The semigroup is unital and fixes the blank. This is a class of finite constructions. When the supported source is a full matrix algebra and the reference is tracial, the generator \(M-\mathrm{id}\) of Definition \hyperref[res-1.2]{1.2} belongs to this class. Theorem \hyperref[res-1.3]{1.3} also covers direct sums. Example \hyperref[res-1.6]{1.6} illustrates how the pairing matters for a nontracial reference.

The compression test below is the conditional complete positivity criterion for generators \mbox{\cite{bib-3,bib-4,bib-12}}. We spell it out for our ordering of the two factors and our choice of observable maps.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.1}\textcolor{accent}{\textbf{Lemma 2.1 (Conditional Choi criterion).}} Use the unnormalised input-first Choi matrix \(\mathsf J(L)=(\mathrm{id}\otimes L)(|\omega\rangle\langle\omega|)\), where \(\omega=\sum_i|ii\rangle\) and \(Q=I-|\omega\rangle\langle\omega|/d\). For a complex-linear adjoint-preserving \(L:M_d\to M_d\) with \(L(I)=0\),

\[
e^{tL}\text{ is CP for all }t\ge0
\quad\Longleftrightarrow\quad Q\mathsf J(L)Q\ge0.
\]

\emph{Proof.} Choi's matrix criterion identifies complete positivity with positivity of the Choi matrix~\textcolor{accent}{\mbox{\cite{bib-5}}}. Necessity follows by differentiating the compressed Choi matrix of \(e^{tL}\) at zero. For sufficiency, the positive block \(Q\mathsf J(L)Q\) is therefore the Choi matrix of a CP map \(\Psi\). The remaining row and column yield \(L(X)=\Psi(X)+BX+XB^*\), and \(L(I)=0\) fixes \(B+B^*=-\Psi(I)\). The CP maps \((I+sB)X(I+sB^*)+s\Psi(X)\) approximate \(\mathrm{id}+sL\); their iterated products converge to \(e^{tL}\), proving CP. \(\square\)

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.2}\textcolor{accent}{\textbf{Theorem 2.2 (Tracial generator cone).}} Choose a Hilbert--Schmidt orthonormal traceless Hermitian frame \(F_1,\ldots,F_m,\ m=d^2-1\). The tracial symmetric generators are exactly

\[
L_c(X)=\sum_{ij}c_{ij}\left(F_iXF_j-\tfrac12\{F_jF_i,X\}\right),
\qquad c\in\operatorname{Sym}^+(\mathbb R^m).
\]

The correspondence is a linear order-isomorphism. Its extreme rays are \(-\tfrac12\operatorname{ad}_A^2\) for nonzero traceless Hermitian \(A\). Its dimension is \(m(m+1)/2\). Conjugation acts by \(c\mapsto R(u)cR(u)^{\mathsf T}\). For \(d\ge2\), its unique full-unitary invariant ray is the depolariser \(\Delta-\mathrm{id}\), where \(\Delta(X)=\operatorname{Tr}(X)I/d\). For \(d=1\), the cone is \(\{0\}\) and has no nonzero rays.

For an orthogonal-jump form \(L=-\tfrac12\sum_j\gamma_j\operatorname{ad}_{A_j}^2\), \(\gamma_j>0\), the fixed algebra is \(\{A_j\}'\). A positive sum of such generators, or a finite interleaving using each compared generator at positive extent, has fixed algebra equal to the intersection of their fixed algebras.

\emph{Proof.} The finite GKLS representation gives a unique traceless Hamiltonian \(H\) and Hermitian PSD GKS matrix \(c\) in the fixed frame. Real symmetric \(c\) yields Hermitian jumps by spectral decomposition, so \(L\) is self-adjoint, \(L(I)=0\) and the maps \(e^{tL}\) are unital and CPTP for \(t\ge0\). Conversely, \(L(I)=0\) makes the two anticommutator sums agree under \(c\mapsto\overline c\). The equality \(L=L^\dagger\) therefore identifies the difference of the CP terms with \(2i[H,\cdot]\). In Choi coordinates the former is supported on the span of \(\operatorname{vec}F_i\), orthogonal to \(\operatorname{vec}I\), while the commutator has only the \(\operatorname{vec}I\) row and column. Compressing to these orthogonal pieces gives \(H=0\) and \(c=\overline c\). GKS uniqueness gives injectivity and order reflection.

Rank-one PSD forms give double commutators; spectral decomposition gives at most \(m\) orthogonal jump directions. Conjugating the frame produces the displayed real orthogonal action. The full conjugation representation decomposes matrix space into scalars and an irreducible traceless sector, so an equivariant trace-annihilating self-adjoint generator is a multiple of \(\Delta-\mathrm{id}\). Complete positivity fixes its nonnegative rate. Direct summation gives \(L_{\alpha I}=\alpha d(\Delta-\mathrm{id})\).

Finally,

\[
\langle X,-LX\rangle_{\rm HS}
=\tfrac12\sum_j\gamma_j\|[A_j,X]\|_2^2.
\tag{2.1}\label{eq-2.1}
\]

This proves the fixed algebra and positive-sum claim. Every finite exponential is a positive self-adjoint contraction with spectrum in \((0,1]\). If an interleaving fixes \(X\), the successive norm inequalities are all equalities. Each factor therefore fixes \(X\). The intersection is over the generators actually appearing; including every compared member gives the stated family intersection. \(\square\)

For a qubit, the adjoint action is \(SO(3)\), so the ordered spectrum of \(c\) classifies its orbit. With \(F_i=\sigma_i/\sqrt2\), diagonal entries \(\gamma_i\) yield decay rate \(\gamma_j+\gamma_k\) on the remaining Pauli direction. In dimension at least three the adjoint unitary group is a proper subgroup of \(SO(d^2-1)\), and the spectrum of \(c\) alone does not classify its orbit.

\roomfor{100pt}
\subsection{2.2 Faithful references and modular frequencies}\label{faithful-references-and-modular-frequencies}

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.3}\textcolor{accent}{\textbf{Theorem 2.3 (Faithful GNS fibre).}} Fix a faithful density \(\rho\) on \(M_d\) and consider complex-linear, adjoint-preserving observable maps \(L\) with \(L(I)=0\), self-adjoint for \(\operatorname{Tr}(\rho A^*B)\). Put \(E_\omega=\{V:\rho V\rho^{-1}=e^{-\omega}V\}\). Their CP-semigroup generator cone \(\mathcal G_\rho\) is linearly order-isomorphic to

\[
\bigoplus_{\omega>0}\operatorname{PSD}_{\mathbb C}(E_\omega)
\;\oplus\;
\operatorname{Sym}_{\mathbb R}^+
\bigl(\{A\in E_0:A=A^*,\operatorname{Tr}A=0\}\bigr).
\tag{2.2}\label{eq-2.2}
\]

The order is the generator-cone order: \(L_1\preceq L_2\) means \(L_2-L_1\in\mathcal G_\rho\). Its extreme rays are single modular-eigenvector adjoint pairs and zero-sector double commutators. If the spectrum of \(\rho\) is simple and its positive logarithmic gaps are pairwise distinct, its real dimension is \(d(d-1)\). At the trace it reduces to Theorem \hyperref[res-2.2]{2.2}. Its real linear span is the entire real vector space of complex-linear, adjoint-preserving GNS-self-adjoint maps satisfying \(L(I)=0\).

\emph{Proof.} Choose Hilbert--Schmidt orthonormal bases \(V_{\omega,a}\) of \(E_\omega\) for \(\omega>0\), their adjoints as bases of \(E_{-\omega}\), and a Hermitian orthonormal basis \(A_a\) of the traceless zero sector. These vectors, together with \(I/\sqrt d\), form an orthonormal basis of \(M_d\). Nonzero-frequency vectors are traceless because trace is invariant under conjugation by \(\rho\). Write

\[
D^V_{ab}(X)=V_a^*XV_b-\tfrac12\{V_a^*V_b,X\}.
\]

The coefficient map in \hyperref[eq-2.2]{(2.2)} is explicitly

\[
L=\sum_{\omega>0}\left(
e^{-\omega/2}\sum_{ab}C^{(\omega)}_{ab}D^{V_\omega}_{ab}
+e^{\omega/2}\sum_{ab}\overline{C^{(\omega)}_{ab}}D^{V_\omega^*}_{ab}
\right)+\sum_{ab}C^{(0)}_{ab}D^A_{ab},
\tag{2.3}\label{eq-2.3}
\]

where each \(C^{(\omega)}\) is complex Hermitian PSD and \(C^{(0)}\) is real symmetric PSD. In particular, the negative-frequency block uses the conjugate coefficient matrix.

To prove exhaustion and uniqueness, enumerate the traceless part of this adapted frame as \(F_a\). The conditional Choi criterion Lemma \hyperref[res-2.1]{2.1} gives

\[
L(X)=i[H,X]+\sum_{ab}c_{ab}
\left(F_a^*XF_b-\tfrac12\{F_a^*F_b,X\}\right),
\qquad H=H^*,\quad\operatorname{Tr}H=0.
\]

The coefficient matrix \(c\) is the compressed Choi matrix in the orthonormal vectors \(\operatorname{vec}(F_a^*)\). It is therefore unique and PSD. The Hamiltonian is unique in the stated gauge: compression of a vanishing generator gives \(c=0\), after which \([H,X]=0\) for every \(X\) makes \(H\) scalar, hence zero.

Modular covariance already follows without CP. If \(\rho=\operatorname{diag}(r_i)\) and \(L(E_{kl})=\sum_{ij}t_{ij,kl}E_{ij}\), GNS symmetry and adjoint preservation give

\[
r_jt_{ij,kl}=r_l\overline{t_{kl,ij}},\qquad
t_{ji,lk}=\overline{t_{ij,kl}}.
\]

Combining the reversed-index identities forces \(r_i/r_j=r_k/r_l\) whenever \(t_{ij,kl}\ne0\). Thus \(L\) commutes with the modular group. Conjugating its fixed-frame representation by \(\rho^{it}\) and using uniqueness shows that \([H,\rho]=0\) and that \(c\) has no coefficients between unequal frequencies.

Let \(\sharp\) denote the GNS adjoint. For \(V_a,V_b\in E_\omega\), direct trace pairing gives

\[
\bigl(X\mapsto V_a^*XV_b\bigr)^\sharp
=\bigl(X\mapsto e^\omega V_aXV_b^*\bigr).
\]

Scalar coefficients are conjugated by adjunction. The summed anticommutator matrix is Hermitian and commutes with \(\rho\), so its anticommutator map is GNS-self-adjoint. The Hamiltonian derivation is GNS-skew-adjoint. Compressing \(L=L^\sharp\) in Choi coordinates therefore gives

\[
c^{(-\omega)}
=e^\omega\,\overline{c^{(\omega)}}
=e^\omega\bigl(c^{(\omega)}\bigr)^{\mathsf T}.
\]

The last equality uses Hermiticity. A nonreal off-diagonal coefficient thus changes the sign of its imaginary part before rescaling. On the Hermitian zero-sector frame it gives \(c^{(0)}=\overline{c^{(0)}}\), hence real symmetric coefficients. These identities already make the CP parts equal to their GNS adjoints. The remaining equality forces \(H=0\). Taking \(C^{(\omega)}=e^{\omega/2}c^{(\omega)}\) yields \hyperref[eq-2.3]{(2.3)}.

Conversely, \hyperref[eq-2.3]{(2.3)} has PSD reduced Choi coefficients, kills the identity and is GNS-self-adjoint by the same pairing calculation. Lemma \hyperref[res-2.1]{2.1} makes it a CP-semigroup generator. Compression recovers each coefficient block, proving injectivity and order reflection. Hermitian scalar jumps have no effect because \(D_{A+sI}=D_A=-\tfrac12\operatorname{ad}_A^2\) for real \(s\); the trace-free representatives remove exactly this global scalar gauge. Nonscalar elements of the centraliser, including its centre, remain genuine jump directions.

Rank-one PSD forms give precisely the stated extreme rays. If \(n_\omega=\dim_{\mathbb C}E_\omega\) and \(z\) is the real dimension of the traceless Hermitian zero sector, the general dimension is \(\sum_{\omega>0}n_\omega^2+z(z+1)/2\). Under the stated spectrum-and-gap hypothesis there are \(d(d-1)/2\) one-dimensional positive sectors and \(z=d-1\), giving \(d(d-1)\). At the trace only the zero sector remains, giving Theorem \hyperref[res-2.2]{2.2}.

Finally, the reset generator \(R_\rho(X)=\operatorname{Tr}(\rho X)I-X\) belongs to the ambient space. With \(\Phi_d=\sum_i|ii\rangle\) the unnormalised vector in the input-first convention of Lemma \hyperref[res-2.1]{2.1},

\[
\mathsf J(R_\rho)=\rho^{\mathsf T}\otimes I-|\Phi_d\rangle\langle\Phi_d|,
\qquad Q\mathsf J(R_\rho)Q\ge\lambda_{\min}(\rho)Q.
\]

For any ambient \(T\), choosing \(a\ge\|Q\mathsf J(T)Q\|/\lambda_{\min}(\rho)\) makes \(T+aR_\rho\) and \(aR_\rho\) CP generators by Lemma \hyperref[res-2.1]{2.1}. Their difference is \(T\), proving the span claim. \(\square\)

Carlen and Maas give the GNS representation~\textcolor{accent}{\mbox{\cite[Theorem 3.1]{bib-6}}} and the coefficient identities \cite[Theorems A.9--A.10]{bib-6}. Its extension hypothesis is automatic for the full \(M_d\) used here; the proof above supplies the finite cone and span claims directly. Theorem \hyperref[res-2.3]{2.3} concerns strict GNS self-adjointness, rather than detailed balance modulo a commuting Hamiltonian. Its observable semigroups are unital, and their preduals preserve trace and fix \(\rho\): \(\operatorname{Tr}(\rho LX)=\langle I,LX\rangle_\rho=\langle LI,X\rangle_\rho=0\). The theorem neither places the native KMS response in this stronger class by assumption nor selects a nontrivial physical relaxation law.

The GNS generator representation goes back to Alicki~\textcolor{accent}{\mbox{\cite{bib-13}}}. Amorim and Carlen~\textcolor{accent}{\mbox{\cite{bib-14}}} identify the paired modular directions for GNS self-adjoint completely positive maps. Passing to generators here also requires removing scalar directions and including the anticommutator terms.

\roomfor{100pt}
\subsection{2.3 Fixed readings and the widths of modes}\label{fixed-readings-and-the-widths-of-modes}

A useful comparison class of finite open responses is

\[
\mathcal L(X)=-i[H,X]-\frac12\sum_a\gamma_a[A_a,[A_a,X]],
\quad H=H^*,\quad A_a=A_a^*,\quad\gamma_a>0.
\tag{2.4}\label{eq-2.4}
\]

Here the operators and coefficients are explicit data of the comparison problem. This formula is not an additional autonomous law of distinctions. When a constructed reduced encounter gives such a generator, the following statements apply to it.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.4}\textcolor{accent}{\textbf{Theorem 2.4 (Fixed readings and mode widths).}} For \hyperref[eq-2.4]{(2.4)},

\[
\ker\mathcal L=\ker\mathcal L^\dagger=\{H,A_a:a\}' .
\]

If \(\mathcal L(X)=(-\Gamma+i\nu)X\) and \(X\ne0\), then

\[
\Gamma=\frac{\sum_a\gamma_a\|[A_a,X]\|_2^2}{2\|X\|_2^2}\ge0.
\tag{2.5}\label{eq-2.5}
\]

\emph{Proof.} Apply the dissipative quadratic identity of Theorem \hyperref[res-2.2]{2.2} to \(\mathcal D=-\tfrac12\sum_a\gamma_a\operatorname{ad}_{A_a}^2\). The real part of \(\langle X,\mathcal L X\rangle_2\) is minus the numerator in \hyperref[eq-2.5]{(2.5)} divided by two. The coherent commutator contributes only an imaginary part. A kernel element therefore commutes with every active \(A_a\), after which its equation reduces to \([H,X]=0\). The adjoint reverses the coherent sign and has the same argument. Evaluating the eigenoperator equation gives \hyperref[eq-2.5]{(2.5)}. \(\square\)

These fixed observables are linear readings. The nonlinear reference cost is not another element of their commutant.

\textbf{Motion of the retained part.} Write

\[
\mathcal L=\mathcal K+\mathcal D,\qquad \mathcal K(X)=-i[H,X].
\]

Here \(H\) is an operator and \(\mathcal K\) is the coherent part of the generator. Let \(\mathfrak B=\ker\mathcal D\), and let \(E_{\mathfrak B}\) be the trace-orthogonal conditional expectation. For \(\rho_t=e^{t\mathcal L}\rho_0\), \(t\ge0\), if \([H,\mathfrak B]\subseteq\mathfrak B\), then

\[
E_{\mathfrak B}\rho_t=e^{-itH}E_{\mathfrak B}\rho_0e^{itH},\qquad
\|\rho_t-e^{-itH}E_{\mathfrak B}\rho_0e^{itH}\|_2
\le e^{-\Delta t}\|\rho_0-E_{\mathfrak B}\rho_0\|_2,
\]

where \(\Delta\) is the positive gap of \(-\mathcal D\) on \(\mathfrak B^\perp\). If that complement is zero, the remainder is identically zero. The normalising condition is necessary for the first identity to hold for all initial states: differentiation at zero gives \(E_{\mathfrak B}\mathcal K=\mathcal K E_{\mathfrak B}\). For sufficiency, skew-adjointness of \(\mathcal K\) makes both subspaces invariant, and the squared norm of the remainder has derivative at most \(-2\Delta\) times itself. A Lipschitz reading inherits this error bound multiplied by its Lipschitz constant.

\textbf{From scores to decisions.} Suppose the decision chooses the largest score. If each score is known within \(\varepsilon\), a gap greater than \(2\varepsilon\) between the largest and the runner-up suffices to identify the winner. A bound on the error of the difference itself can be used directly. Neither test is necessary for an individual perturbation, since a common shift preserves every comparison.

As the error decays to zero, a gap uniformly bounded away from zero gives eventual agreement with the decision computed from the retained motion. Positive gaps that shrink with the error give no such guarantee. Agreement with the retained decision implies an eventually constant answer only if that decision itself settles. Unitary motion can change the winner even with zero transient error. No surviving interior structure may be discarded without its own test.

Without that invariance, projected ``carried'' and ``interior'' components can mix. A gap bound is not the exact decay constant of every observable. The three often compared quantities---held amount \(c_S\), displacement stiffness from the Hessian, and a response time or kinetic coefficient---therefore remain distinct. They are jointly computable in a specified configuration, but their equality after conversion to a measured mass is another claim.

Hermiticity preservation also pairs a mode \((X,\lambda)\) with \((X^*,\overline\lambda)\). This is an algebraic pairing of readings, not a particle--antiparticle identification. Conjugating the whole model transports its state, factors, encounters and boundaries. In particular, entrywise conjugation sends the coherent term \(-i[H,\cdot]\) to \(-i[-\overline H,\cdot]\). Keeping \(H\) unchanged would generally fail to conjugate the dynamics. If a conjugation-covariant response has a unique stationary state, that state is invariant, and every odd stationary reading vanishes. A pair of symmetry-broken stationary branches consequently requires nonuniqueness or additional nonlinear or conditional structure.

Thus a conserved sum can coexist with a varying individual reading. The individual changes test redistribution, which cannot be recovered from the sum alone.

\roomfor{100pt}
\subsection{2.4 Comparing generators at a common scale}\label{comparing-generators-at-a-common-scale}

Multiplying a generator by a positive number preserves the fixed algebra in Theorem \hyperref[res-2.2]{2.2} and changes the rate of every transient mode. A comparison at one fixed value of the parameter would reward a generator simply for running faster. We can instead compare the rays of the cone by fixing the mean decay rate on the directions where decay is allowed.

For dimension \(D\), let \(J(T)=\mathsf J(T)/D\) be the normalised input-first Choi state of a channel \(T\), using the convention of Lemma \hyperref[res-2.1]{2.1}. Compare the information in the channel with that in a particular output by keeping the following two costs separate.

\[
\mathcal C(T)=2\log D-H(J(T)),\qquad
c_D(T\sigma)=\log D-H(T\sigma).
\]

The first uses the entire \(D^2\)-dimensional reference even when the Choi support is proper. The second depends on the input \(\sigma\). In the first comparison, arbitrarily fast depolarisation drives the cost to zero. A finite exponential is invertible as a linear map, so it cannot equal the reset \(\Delta(X)=\operatorname{Tr}(X)I/D\) when \(D\ge2\). The infimum at unrestricted speed is therefore unattained.

For an orthonormal basis \(B\) let \(E_B\) delete the off-diagonal entries in that basis. Fixing the frame means fixing each of the corresponding rank-one projections.

The entropy estimate in the full matrix space is Schumacher's quantum Fano inequality~\textcolor{accent}{\mbox{\cite{bib-15}}} at the maximally mixed input. In the fixed frame the same argument uses a smaller support. In both cases the trace normalisation lets us determine which generators attain equality.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-2.5}\textcolor{accent}{\textbf{Theorem 2.5 (A scale-free ray comparison).}} For a nonzero tracial symmetric generator \(L\) on \(M_D\) with \(D\ge2\) put \(\kappa(L)=-\operatorname{Tr}_{\rm sup}L>0\). Here \(\operatorname{Tr}_{\rm sup}\) is the trace of an operator on the \(D^2\)-dimensional matrix space. Compare \(T_L(u)=\exp[muL/\kappa(L)]\), \(u>0\). On the full cone take \(m=D^2-1\). The unique minimising ray for \(\mathcal C(T_L(u))\) is \(\Delta-\mathrm{id}\). Among generators fixing a specified complete rank-one frame take \(m=D^2-D\). The unique minimising ray is \(E_B-\mathrm{id}\).

\emph{Proof.} By Theorem \hyperref[res-2.2]{2.2}, \(-L\) is positive semidefinite and nonzero, so its trace \(\kappa(L)\) is positive. Scaling \(L\) by a positive number scales \(\kappa\) by the same number. The \(m\) rates on the complement of the required fixed algebra sum to \(\kappa\), counting any extra zero rates. For \(\widehat\omega_D=D^{-1/2}\sum_i|ii\rangle\), expansion in matrix units and strict convexity of the exponential give, on the full cone,

\[
\langle\widehat\omega_D,J(T_L)\widehat\omega_D\rangle
=D^{-2}\operatorname{Tr}_{\rm sup}T_L
\ge\frac{1+(D^2-1)e^{-u}}{D^2}
\]

Equality requires all complementary rates to coincide. Put \(p=\langle\widehat\omega_D,J(T_L)\widehat\omega_D\rangle\). On a space of dimension \(n=D^2\), comparison by relative entropy with

\[
\sigma_p=p|\widehat\omega_D\rangle\langle\widehat\omega_D|
+\frac{1-p}{n-1}(I-|\widehat\omega_D\rangle\langle\widehat\omega_D|)
\]

bounds the entropy by \(-p\log p-(1-p)\log[(1-p)/(n-1)]\). This bound decreases strictly for \(p>1/n\). The depolarising ray attains both bounds, since its normalised channel is \(\Delta+e^{-u}(\mathrm{id}-\Delta)\).

For a fixed frame \(B=(b_i)\), \hyperref[eq-2.1]{(2.1)} forces every Hermitian jump to be diagonal in \(B\). The channel therefore scales each \(|b_i\rangle\langle b_j|\). In the input-first convention,

\[
\widehat\omega_D=D^{-1/2}\sum_i\overline{b_i}\otimes b_i,\qquad
\operatorname{ran}J(T_L)\subseteq
\operatorname{span}\{\overline{b_i}\otimes b_i:1\le i\le D\},
\]

where conjugation uses the basis defining the Choi matrix. The \(D\) prescribed zero rates give

\[
p\ge\frac{D+(D^2-D)e^{-u}}{D^2}>\frac1D .
\]

Use the entropy bound on this support with \(n=D\). Equality holds on the ray of \(E_B-\mathrm{id}\), and equal complementary rates force this ray. \(\square\)

The normalisation determines how to compare two responses. A physical duration would require a clock. Section \hyperref[selecting-a-sector-by-output-cost]{5.5} returns to the second cost, with the response held fixed and the input varied.

\clearpage

\roomfor{146pt}
\setlength{\parskip}{5.5pt plus 1pt minus 1pt}
\section{3. Implementing and maintaining a response}\label{implementing-and-maintaining-a-response}

To implement a channel we need an interaction and a prepared partner. To use it repeatedly we need an account of what happens to both. We follow the information into the joint output before taking any restriction.

\roomfor{100pt}
\subsection{3.1 Transactions and retained observables}\label{transactions-and-retained-observables}

A response construction compares alternatives in fixed relational data. A transaction instead acts on a larger finite state and changes its restrictions. The unitary account is exact before any carrier is discarded. This distinction makes it possible to discuss registration, transfer and protection without charging an unexplained loss to an omitted subsystem.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.1}\textcolor{accent}{\textbf{Definition 3.1 (Finite transaction).}} On a specified cut \(M_d\otimes M_m\), a unitary \(W\) acts on a parent density \(\xi\) by \(\xi'=W\xi W^*\). For product preparation \(\xi=\sigma\otimes\eta\), its local state channel is

\[
\Phi_W(\sigma)=\operatorname{Tr}_E[W(\sigma\otimes\eta)W^*].
\]

\(W\) and \(\eta\) are arguments of this finite construction. The definition neither selects their physical values nor identifies every such \(W\) with an intrinsic action of one family.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.2}\textcolor{accent}{\textbf{Proposition 3.2 (Parent and marginal accounts).}} The channel \(\Phi_W\) is CPTP. For every parent state,

\[
c_{SE}(\xi')=c_{SE}(\xi),\qquad
c_{SE}(\xi')=c_S(\xi')+c_E(\xi')+I(S:E)_{\xi'}.
\tag{3.1}\label{eq-3.1}
\]

For product preparation the right side equals \(c_S(\sigma)+c_E(\eta)\). If \(\eta=I_m/m\), \(\Phi_W\) is unital and \(c_S(\Phi_W\sigma)\le c_S(\sigma)\). An arbitrary prepared \(\eta\) need not give this inequality.

\emph{Proof.} Diagonalise \(\eta=\sum_bq_b|b\rangle\langle b|\). The operators \(K_{ab}=\sqrt{q_b}\langle a|W|b\rangle\) give \(\Phi_W(\sigma)=\sum_{ab}K_{ab}\sigma K_{ab}^*\) and \(\sum_{ab}K_{ab}^*K_{ab}=I\). Unitary conjugation preserves the parent entropy, while~\textcolor{accent}{\mbox{\cite[Theorem 1.23]{bib-1}}} supplies the cut identity. For blank \(\eta\), \(\Phi_W(I_d)=I_d\) by \(W(I_d\otimes I_m)W^*=I_{dm}\). Data processing against the fixed blank proves the inequality. A pure prepared supply can instead transfer its cost to a blank carrier through SWAP; its preparation cost remains in \hyperref[eq-3.1]{(3.1)}. \(\square\)

The recovery criterion is the full-input case of operator algebra quantum error correction~\textcolor{accent}{\mbox{\cite{bib-16}}}. We keep track of the output support on which the recovered algebra is represented.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.3}\textcolor{accent}{\textbf{Theorem 3.3 (Conservation, protection and recovery).}} Let \(T\) be a UCP observable map with a faithful invariant state. Its fixed observables form a unital star-algebra \(\mathfrak B\). For a transaction, \([W,A\otimes I]=0\) implies \(\Phi_W^*(A)=A\). If \(\eta\) and an invariant source state are both faithful, the converse holds: the fixed algebra is exactly

\[
\{A:[W,A\otimes I]=0\}.
\tag{3.2}\label{eq-3.2}
\]

For a sharp ready carrier \(\eta=|\phi\rangle\langle\phi|\), choose an orthonormal environment basis \(\{z_a\}\) and write \(Vx=W(x\otimes\phi)=\sum_aE_ax\otimes z_a\). Let \(\mathcal R=\operatorname{span}_a\operatorname{ran}E_a\) be the occupied source-output support. A unital source star-algebra is \textbf{recoverable} here when it admits a unital star-representation \(\pi\) on \(\mathcal R\) satisfying \((\pi(A)\otimes I)V=VA\) for each of its elements. The largest such algebra is \(\operatorname{span}\{E_b^*E_a\}'\), and its representation is unique on \(\mathcal R\). Extending \(\pi(A)\) by zero on \(\mathcal R^\perp\) preserves the intertwining but maps the identity to \(P_{\mathcal R}\); it is unital on \(\mathcal R\), not generally on the whole output space. Recovery need not mean that \(A\) itself is fixed.

For this sharp ready carrier, the receiver output is independent of every pure source input exactly when the source output is one common unitary conjugation of that input; in this case the receiver is pure and uncorrelated with it.

\emph{Proof.} The faithful-state Schwarz argument in Theorem \hyperref[res-1.3]{1.3} gives the fixed algebra and places every fixed element in the multiplicative domain.

The forward implication in \hyperref[eq-3.2]{(3.2)} follows from the channel formula. Conversely, multiplicative-domain equality gives \(AK_{ab}=K_{ab}A\) for the Kraus operators in Proposition \hyperref[res-3.2]{3.2}. Since \(q_b>0\) for every \(b\), this is precisely commutation of \(A\) with every environment matrix block of \(W\), yielding \hyperref[eq-3.2]{(3.2)}.

For recovery, the noise-product span is adjoint-closed, so its commutant is a unital star-algebra. Let \(A\) belong to this commutant and propose

\[
\pi(A)\Big(\sum_aE_ax_a\Big)=\sum_aE_aAx_a.
\]

Define \(S:\bigoplus_a\mathbb C^d\to\mathcal R\) by \(S(x_a)=\sum_aE_ax_a\), set \(M=S^*S\), whose \((b,a)\) block is \(E_b^*E_a\), and put \(D_A=\bigoplus_aA\). The commutation hypothesis gives \(MD_A=D_AM\), also with \(A^*\). Hence

\[
\|SD_Ax\|^2
=\langle x,D_A^*MD_Ax\rangle
=\langle x,M^{1/2}D_A^*D_AM^{1/2}x\rangle
\le\|A\|^2\|Sx\|^2.
\]

Thus \(\pi(A)\) is well defined and bounded. It intertwines each \(E_a\), hence \(V\). The spanning vectors also give linearity, \(\pi(AB)=\pi(A)\pi(B)\) and \(\pi(I)=I_{\mathcal R}\). For the adjoint identity, commutation gives

\[
\langle E_by,\pi(A)E_ax\rangle
=\langle y,E_b^*E_aAx\rangle
=\langle A^*y,E_b^*E_ax\rangle
=\langle\pi(A^*)E_by,E_ax\rangle.
\]

Therefore \(\pi(A^*)=\pi(A)^*\). Conversely, a star-representation intertwining \(A\) and \(A^*\) gives \(AE_b^*E_a=E_b^*\pi(A)E_a=E_b^*E_aA\). Its values on the spanning vectors \(E_ax\) determine it uniquely. This proves maximality and uniqueness of the recovered algebra and representation. For a single self-adjoint observable, the same converse requires a self-adjoint representative; an arbitrary linear intertwiner would not suffice.

For the last assertion, diagonalise the common receiver output. Independence of pure input and polarisation give \(E_j^*E_i=\delta_{ij}s_iI\). The nonzero \(E_i/\sqrt{s_i}\) are isometries from the source space into a source output of the same dimension, with orthogonal ranges. There can be only one; it is a unitary. Conversely, a unitary source output forces \(Vx=ux\otimes z(x)\), and linearity makes \(z(x)\) independent of \(x\) up to phase. Merely preserving source purity is weaker: SWAP can replace every source input by the same pure ready state. \(\square\)

\roomfor{100pt}
\subsection{3.2 Finite implementations and intrinsic actions}\label{finite-implementations-and-intrinsic-actions}

A response channel can be implemented at a specified extent without being the autonomous evolution of one finite parent. This distinction also limits how a preparation or reset can enter an actual-process explanation.

For the entire channel, vom Ende~\textcolor{accent}{\mbox{\cite{bib-17}}} shows that a quantum dynamical semigroup with a bounded time-independent Hamiltonian dilation must be unitary. The question here asks for agreement only on a specified test algebra over an open interval.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.4}\textcolor{accent}{\textbf{Theorem 3.4 (Fixed finite parent obstruction).}} Fix the response \(T_t^a\) of Theorem \hyperref[res-1.7]{1.7} on the supported source \(\mathcal C_S\) and a unital test algebra \(\mathcal I\subseteq\mathcal C_S\). Represent the source with its own trace. Consider a finite ancilla in a fixed density \(\eta\) independent of the input, a time-independent Hermitian \(H\) and the reduction

\[
\Lambda_{t,*}(\sigma)=\operatorname{Tr}_E
[e^{-itH}(\sigma\otimes\eta)e^{itH}].
\]

Such a parent exists with

\[
\operatorname{Tr}[\Lambda_{t,*}(\sigma)A]
=\operatorname{tr}_S[\sigma T_t^a(A)]
\]

for every supported density \(\sigma\), every \(A\in\mathcal I\) and every \(t\) in a common nonempty open interval of positive times if and only if

\[
\mathcal I\subseteq\mathcal F=\operatorname{Fix}M.
\]

In particular, no such parent can reproduce a nontrivial response on the full supported algebra.

\emph{Proof.} Fix \(\sigma\) and \(A\). The parent expectation is a finite sum of exponentials and the response expectation is a coefficient of \(e^{tL_a}\). Both extend to entire functions of \(t\), so agreement on the interval implies agreement at all positive times.

By compactness, a subsequence of the unitaries \(e^{-inH}\) converges. Choose its indices with successive gaps \(t_j\to\infty\). Products of successive terms with the adjoints of their predecessors give \(e^{-it_jH}\to I\). At these times the reduced state tends to \(\sigma\), while Theorem \hyperref[res-1.7]{1.7} gives \(T_{t_j}^a(A)\to E_{\mathcal F}(A)\). Thus

\[
\operatorname{tr}_S[\sigma(A-E_{\mathcal F}(A))]=0
\]

for every supported density. States separate observables, so \(A=E_{\mathcal F}(A)\in\mathcal F\). Conversely, \(H=0\) reproduces every reading in \(\mathcal F\) for all inputs and times. For full access the criterion forces \(M=\mathrm{id}\). \(\square\)

In the language of Theorem \hyperref[res-1.8]{1.8}, the only visible mode can then be \(\mu=1\). For the pair in §\hyperref[binary-records-response-horizons-and-mixing]{1.5} with \(c=1\), the identity parent agrees on \(\operatorname{span}\{I,Z\}\) even while the Poisson response damps \(X,Y\) by \(e^{-t}\). One test with a nonzero transient component rules out agreement for all inputs. The theorem uses the same additive parameter throughout. Refreshed ancillas, nonlinear changes of parameter and finite approximations remain possible.

Finite channel dilation is standard~\textcolor{accent}{\mbox{\cite{bib-30}}}. Repeated interactions give a general route to continuous dynamics~\textcolor{accent}{\mbox{\cite{bib-18}}}. Here the contact is a convex mixture, so the approximation error can be estimated mode by mode.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.5}\textcolor{accent}{\textbf{Theorem 3.5 (Finite weak contacts and their limit).}} For \(0\le h\le1\), let \(Q_h=(1-h)\mathrm{id}+hM\). These maps are UCP. For fixed \(t\ge0\) and integers \(N>t\),

\[
(Q_{t/N})^N\longrightarrow P_t,
\qquad
\left\|(Q_{t/N})^N-P_t\right\|_{\mathrm{KMS}\to\mathrm{KMS}}
\le\frac{t^2}{2N(1-t/N)}.
\tag{3.3}\label{eq-3.3}
\]

Each finite composition has a finite unitary-transaction implementation with explicitly prepared ancillas.

\emph{Proof.} Convexity gives complete positivity. On a \(\mu\)-mode put \(d=1-\mu\in[0,1]\). The comparison is between \((1-td/N)^N\) and \(e^{-td}\). The logarithmic series gives

\[
0\le-\log(1-x)-x\le\frac{x^2}{2(1-x)}\quad(0\le x<1).
\]

Apply this with \(x=td/N\), and then use \(1-e^{-y}\le y\). The resulting uniform spectral bound proves \hyperref[eq-3.3]{(3.3)}.

Write \(M_*(\sigma)=\sum_{j=1}^qK_j\sigma K_j^*\), with \(\sum_jK_j^*K_j=I\). Using distinct flags \(|0\rangle,|1\rangle,\ldots,|q\rangle\), define

\[
V_h\psi=\sqrt{1-h}\,\psi\otimes|0\rangle+
\sqrt h\sum_{j=1}^qK_j\psi\otimes|j\rangle.
\]

This is an isometry. Extend its action from one ready-ancilla subspace to a unitary by orthonormal completion. Tracing the flags gives \(Q_{h,*}\). Repeating with separate ready factors implements the composition. For a direct-sum source algebra, use its own-trace representation and extend \(M_*\) to the full matrix algebra by first applying the trace-preserving block expectation; this preserves the channel on every source density. \(\square\)

The displayed implementation uses pure preparation cost \(N\log(q+1)\). Proposition \hyperref[res-3.2]{3.2} accounts for that preparation in the full parent. The contacts and their spacing are protocol arguments; convergence does not establish their occurrence or a free supply of ready factors. Kraus decompositions and the completion of an isometry to a unitary need not be unique. That implementation freedom does not affect the channel on its stated ready-input subspace. It does affect what has been specified physically: an available unitary realisation is weaker than a derivation that the actual parent prepares and repeats it. The error bound separates this occurrence question from the mathematical accuracy of a finite implementation.

There is a stronger realisation for the tracial reset response: its implementing unitary can itself be an intrinsic act.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.6}\textcolor{accent}{\textbf{Construction 3.6 (Native realisation at a specified extent).}} Let two named constituents have equal capacity \(d\ge2\), actual normalised exchange \(G\), and product preparation \(\sigma\otimes\beta\), where \(\beta=I_d/d\). The exchange family \(\mathcal G=\operatorname{alg}(I,G)\) has own weights

\[
p_\pm=\frac{d\pm1}{2d},\qquad
K_{\mathcal G}=c_dI+\frac{\Delta_d}{2}G,
\qquad \Delta_d=\log\frac{d+1}{d-1}.
\]

The construction of \cite[Definition 1.24]{bib-1} therefore implements \(e^{i\theta G}\), up to scalar phase, at intrinsic extent \(s=2\theta/\Delta_d\). Its source channel is

\[
\sigma\longmapsto\cos^2\theta\,\sigma+\sin^2\theta\,\beta.
\]

It equals the reference-reset response Example \hyperref[res-1.6]{1.6} for the fixed blank product pair when

\[
s(t)=\frac{2}{\Delta_d}\arccos(e^{-t/2}).
\]

\emph{Verification.} The exchange identity gives \(\operatorname{Tr}[(\sigma\otimes I_d/d)G]=1/d\), independently of \(\sigma\). Thus \((I\pm G)/2\) have the displayed probabilities.~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} with \(m=1/d\) gives the slope and the exponential \(\cos\theta I+i\sin\theta G\) up to phase. The family is binary even though the constituents have capacity \(d\). Partial trace gives the two displayed mixture terms and a cross term proportional to \([\sigma,\beta]=0\). Substitution of \(\cos^2\theta=e^{-t}\) proves the claim. \(\square\)

The implementing family is actual data of this finite configuration. The reference distinction remains essential: the round trip recomputed from the actual product \(\sigma\otimes\beta\) fixes its defining \(\sigma\). The channel just realised is the one attached to the fixed blank reference, tested on alternative inputs.

Moreover, \(s(t)\) is nonlinear and tends to \(\pi/\Delta_d\), while the intrinsic group continues periodically. Near zero, \(t=\Delta_d^2s^2/4+O(s^4)\). The reduced intrinsic motion has quadratic onset, and its response parameters do not add under uninterrupted reuse of the same environment. Composition requires an explicit refreshed or restored preparation. Thus the construction supplies an intrinsic finite act without contradicting Theorem \hyperref[res-3.4]{3.4} or selecting a universal clock.

The blank environment has zero initial own cost. Unitary preservation gives the complete account

\[
c_S(\sigma)=c_S(\sigma_s)+c_E(\eta_s)+I(S:E)_s.
\]

Lost source cost remains in the environment and correlations. At \(\theta=\pi/2\) the exchange transfers the entire input to the other constituent, leaving a blank source and no mutual information. The nonlinear parameter relation lets the source reach the response limit at finite intrinsic extent. Applying this account to an actual process requires identifying the acts and their order or showing that all admissible alternatives agree on the intended readings, as in Theorem \hyperref[res-1.8]{1.8}.

\roomfor{100pt}
\subsection{3.3 Repeated contacts and a terminal record}\label{repeated-contacts-and-a-terminal-record}

Repeated fresh contacts give an exact finite receiving law. The reduced partial-SWAP recurrence is established for qubits~\textcolor{accent}{\mbox{\cite{bib-7}}}. The following construction supplies its recomputed native slopes, retained resources and final native recorder.

The reduced partial swap in arbitrary finite dimension is given in~\textcolor{accent}{\mbox{\cite{bib-19}}}. Its commutator term vanishes for a maximally mixed partner. This simplification concerns the marginal and leaves open the correlations with earlier contacts.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.7}\textcolor{accent}{\textbf{Proposition 3.7 (Repeated fresh native contacts and a terminal record).}} On a fixed coherently matched pair \(\mathcal H\otimes\mathcal H\), \(\dim\mathcal H=d\ge2\), let \(g\) be independent of the input and satisfy

\[
g=g^*,\quad g^2=I,\quad g\ne\pm I,\qquad
[g,U\otimes U]=0\quad\text{for every }U\in U(d).
\]

Then \(g=\pm G\) for the normalised exchange \(G\). Its binary family is uniquely \(\operatorname{alg}(I,G)\).

Let \(S\) be the source, \(A\) the retained reference including all earlier memories, and \(B_1,\ldots,B_N\) the partners for a finite horizon \(N\). Each of \(S,B_1,\ldots,B_N\) has capacity \(d\). For an arbitrary density \(\Gamma_{AS}^{(0)}\), require the joint preparation

\[
\Gamma_{ASB_1\cdots B_N}^{(0)}
=\Gamma_{AS}^{(0)}\otimes\beta_{B_1}\otimes\cdots\otimes\beta_{B_N},
\qquad\beta=I_d/d.
\]

Retain all partners and memories. Round \(j\) acts only on \(S,B_j\) through their normalised exchange family at a common extent \(s\ge0\). Put

\[
\Delta_d=\log\frac{d+1}{d-1},\qquad
\lambda=\cos^2(s\Delta_d/2).
\]

\Needspace{5\baselineskip}

Recomputing each slope from the full unread state gives, before terminal recording,

\[
\rho_S^{(n)}=\beta+\lambda^n(\rho_S^{(0)}-\beta),
\qquad0\le n\le N.
\]

The joint density of \(A,S\) before recording is

\[
\Gamma_{AS}^{(n)}
=\lambda^n\Gamma_{AS}^{(0)}+(1-\lambda^n)\Gamma_A\otimes\beta.
\]

For a nonzero proper rank-\(r\) projection \(P\), a terminal recorder with its ready memory and flag as in \cite[Proposition 4.3]{bib-2} has record-one probability

\[
p_n=\frac rd+\lambda^n\left(p_0-\frac rd\right),
\qquad p_0=\operatorname{Tr}(P\rho_S^{(0)}).
\]

Its two native extents are \(\tau_R=\pi/\log(3+2\sqrt2)\), independently of the input and horizon. No intermediate source record is installed.

For paired preparations and the same terminal detector, let \(D_n=p_{n,+}-p_{n,-}\). Then

\[
D_n=\lambda^nD_0,\qquad
D_0D_{n+m}=D_nD_m\quad(n+m\le N).
\]

In particular, \(D_0D_2=D_1^2\) when \(N\ge2\). These are identities between independent terminal-read experiments, without a separately calibrated blank baseline. If \(D_0\ne0\), their normalised contrast is \(D_n/D_0=\lambda^n\).

\emph{Proof.} In matched coordinates, commutation with every common diagonal phase unitary makes \(g\) preserve each line \(|ii\rangle\) and each pair space \(\operatorname{span}\{|ij\rangle,|ji\rangle\}\), \(i<j\). Common basis permutations make its coefficients uniform: a real scalar \(a\) on every diagonal line, and the real matrix \(\begin{pmatrix}b&c\\c&b\end{pmatrix}\) on every pair space. A common rotation sending \(|i\rangle\) to \((|i\rangle+|j\rangle)/\sqrt2\) forces \(a=b+c\), by comparing its action on the transformed \(|ii\rangle\). Hence \(g=bI+cG\). Both exchange sectors are nonzero, so \(g^2=I\) gives \((b+c)^2=(b-c)^2=1\). Excluding \(g=\pm I\) leaves \(g=\pm G\), with the same binary family.

Before round \(j\) the earlier unitaries have acted only on \(S,B_1,\ldots,B_{j-1}\). The joint preparation therefore leaves \(B_j\) in product with the entire previous system. Its source/partner marginal is \(\rho_S\otimes\beta\) even when the source is correlated with earlier memories. The exchange identity gives

\[
\langle G_j\rangle=\operatorname{Tr}[(\rho_S\otimes\beta)G_j]=1/d.
\]

Thus its own weights remain \((d\pm1)/(2d)\), and Construction \hyperref[res-3.6]{3.6} gives the same native half-gap angle \(s\Delta_d/2\) at each round. Tracing the fresh partner after the actual unitary gives

\[
\Lambda(X)=\lambda X+(1-\lambda)\operatorname{Tr}(X)\beta.
\]

The partial-SWAP cross terms vanish because \(\beta\) is scalar. By linearity on the source entries of any previous-memory matrix, the same calculation gives

\[
(\mathrm{id}_M\otimes\Lambda)(\Gamma_{MS})
=\lambda\Gamma_{MS}+(1-\lambda)\Gamma_M\otimes\beta.
\]

Iteration proves both state formulas. \cite[Proposition 4.3]{bib-2} applies to every input correlated with the retained partners and memories. Its first native mean and its recomputed second mean are both \(1/\sqrt2\), so its two extents are the stated constants. The resulting record has probability \(\operatorname{Tr}(P\rho_S^{(n)})\), and the flag ends pure and independent. Taking the difference between two preparations cancels the blank term and proves the contrast identities.

A pure finite implementation replaces each blank partner by one half of an independent maximally entangled pair, retaining its inert purifier. The required source/partner marginal remains \(\rho_S\otimes\beta\). Include a purification of the initial source and earlier memories if needed. With a pure initial \(AS\) state and \(\dim A=d_A\), the complete capacity and cost, including the two ready detector bits, are

\[
D_{\rm full}=4d_A d^{1+2N},\qquad
c_{\rm full}=\log d_A+(1+2N)\log d+2\log2.
\]

Every act is unitary on this represented stage, so the cost is preserved. Each partner/purifier pair has blank one-body marginals and correlation cost \(2\log d\); the ready record and flag each supply \(\log2\). For the pure contact system \(W\) of capacity \(D_W=d_A d^{1+2N}\), the terminal recording gives

\[
c_W=\log D_W-H_{\mathrm{bin}}(p_n),\quad
c_R=\log2-H_{\mathrm{bin}}(p_n),\quad
c_F=\log2,\quad
I(W:R)=2H_{\mathrm{bin}}(p_n).
\]

The final flag is independent, and these terms sum to the original complete cost. No old partner, purifier or intermediate flag correlation has been omitted. \(\square\)

For an initial state supported in \(P\), the terminal probability is \(r/d+(1-r/d)\lambda^n\). It approaches a positive floor, so this is exponential relaxation of contrast, not complete survival to zero. At \(\lambda=0\), one contact makes the source blank. At \(\lambda=1\), the contacts leave the source unchanged; a subsequent terminal recording can still pinch noncommuting source coherences. These endpoints include full-swap and identity-period extents. If a preparation has \(p_0=r/d\), this particular detector is blind to its relaxation. For example, a qubit \(|+\rangle\) has constant \(|0\rangle\)-occupation, while the nonorthogonal \(|0\rangle\) preparation has occupation \((1+\lambda^n)/2\); their difference is \(\lambda^n/2\). The same channel formula applies to noncommuting terminal tests, which can reveal contrast absent from the first interface.

\textbf{Why joint independence matters.} On three qubits in order \(A,S,B\), take

\[
\Gamma_{ASB}=(I+Z_A\otimes X_S\otimes Y_B)/8 .
\]

The Pauli product is a traceless Hermitian involution, so this is a density. Every pair is blank. The exchange \(G\) on \(S,B\) has mean \(1/2\) and the extent \(\pi/(2\log3)\) gives \((I+iG)/\sqrt2\) up to phase. For the Pauli term,

\[
\operatorname{Tr}_B(G(X\otimes Y))=YX,\qquad
\operatorname{Tr}_B((X\otimes Y)G)=XY .
\]

The cross term contributes \(i(YX-XY)/2=Z\) on \(S\). Thus the new \(AS\) marginal is \((I+Z_A\otimes Z_S/2)/4\), with \(\langle Z_A\otimes Z_S\rangle=1/2\). The product preparation in Proposition \hyperref[res-3.7]{3.7} would keep \(AS\) blank. Pairwise independence alone leaves this correlation undetermined.

The recurrence also has an explicit stability bound that includes changes in the native slope. Write \(T(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1\). Suppose the actual source/partner marginal before contact \(j\) obeys

\[
T(\widetilde\rho_{SB_j},\widetilde\rho_S\otimes\beta)
\le\varepsilon_j\le\varepsilon_*<\frac{1-1/d}{2},
\qquad a=1/d+2\varepsilon_*<1.
\]

Keep the exchange family and extent exact, and let \(e_0\) be the initial source error relative to the displayed ideal sequence. Then

\[
e_n:=T(\widetilde\rho_S^{(n)},\rho_S^{(n)})
\le\lambda^ne_0+
\left(1+\frac{2s}{1-a^2}\right)
\sum_{j=1}^n\lambda^{n-j}\varepsilon_j.
\]

To prove it, \(\|G_j\|=1\) gives \(|\widetilde m_j-1/d|\le2\varepsilon_j\), so each actual own weight is at least \((1-a)/2\). On \([-a,a]\), the derivative of \(\Delta(m)=\log[(1+m)/(1-m)]\) is at most \(2/(1-a^2)\). Therefore

\[
|\Delta(\widetilde m_j)-\Delta_d|
\le\frac{4\varepsilon_j}{1-a^2},\qquad
|\widetilde\theta_j-s\Delta_d/2|
\le\frac{2s\varepsilon_j}{1-a^2}.
\]

After removing common scalar phases, the two unitaries differ in operator norm by at most this angle difference. For any density, the trace distance between their conjugated outputs is at most that norm, by expanding the difference into two products. Adding the input-pair error and tracing the partner bounds the one-step source error by \((1+2s/(1-a^2))\varepsilon_j\). Finally, \(T(\Lambda\rho,\Lambda\sigma)=\lambda T(\rho,\sigma)\); induction proves the displayed accumulated bound. With exactly ready terminal bits, \cite[Proposition 4.3]{bib-2} remains valid for the actual correlated input, and its record probability lies in \([p_n-e_n,p_n+e_n]\cap[0,1]\). This bound does not cover errors in the contact extent, exchange family or final receiving resources.

The interaction-symmetry condition concerns a fixed matched cut and a fixed input-independent distinction. It is stronger than covariance under transport of the whole configuration, and it classifies no state-dependent or nonbinary choices. The fixed encounter template, fresh preparation and common extent define the comparison class. Recomputing its native slope leaves no further rate choice within that class, but does not select the class as the actual process. For \(0<\lambda<1\), the contrast is exponential in the contact-extent ledger \(ns\), and the final recorder adds \(2\tau_R\). Identifying that ledger with measured time remains a separate task. Each horizon has its finite preparation inventory; no infinite reservoir or autonomous succession follows from these formulas.

\roomfor{100pt}
\subsection{3.4 What a node retains and what restoration costs}\label{what-a-node-retains-and-what-restoration-costs}

A bounded observer is described within the relational calculus already constructed. Begin with a specified commuting pair of families \(S,U\) in one finite state \(\omega\). The pair determines the slices, least mutually sufficient interfaces of~\textcolor{accent}{\mbox{\cite[Theorem 1.17]{bib-1}}}, comparison maps, round trip \(M_{S|U}\), faithful-transfer algebra \(\mathcal F_{S|U}\), and Poisson response \(P_t=\exp[t(M_{S|U}-\mathrm{id})]\) of Definition \hyperref[res-1.2]{1.2}. These constructions share the same joint data, with the stated trace and support conventions. They do not by themselves determine which pair is operative, which tests are performed, or which encounter occurs. Definition \hyperref[res-3.8]{3.8} therefore keeps the actually accessible algebra explicit; it may be smaller than the correlation-preserving description.

The response acts on the supported algebra \(\mathcal C_S=p_S\mathcal A_Sp_S\). Its defining marginal \(\rho_S\) is faithful there. Write \(\mathcal F=\mathcal F_{S|U}\), and let \(E_{\mathcal F}=\lim_{t\to\infty}P_t\) be its state-preserving conditional expectation. A subscript star on these maps denotes their Schrödinger dual with respect to the supported own trace. Thus \(P_{t,*}\rho_S=\rho_S\), while another density \(\sigma\) can change. A perturbation, conditional preparation or comparison state must be named when it is used; the reference state does not dissipate merely because its response has a contracting complement.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.8}\textcolor{accent}{\textbf{Definition 3.8 (A node at an interface).}} A \emph{node description} is the supported family \(\mathcal C_S\), its pair-derived response \(P_t\), and a structured accessible algebra \(\mathcal I\subseteq\mathcal C_S\). Its \emph{retained response algebra} is \(\mathcal F\). Its \emph{balance} for a preparation \(\sigma\) is \(E_{\mathcal F,*}\sigma\). A finite partition of the supported unit by orthogonal projections in \(\mathcal I\) specifies a boundary reading. Interface registration uses \cite[Proposition 1.14]{bib-1} on this supported stage. When \(\mathcal I\) is the density boundary of the supported family from \cite[Definition 1.13]{bib-1}, that boundary is fixed at the reference state for the entire discrimination task.

This definition identifies a node relative to what can be read. A composite inspected through one coarse algebra can present one response, while an enlarged interface resolves its constituents. The mathematical question is whether the two interfaces distinguish the same alternatives.

This is a conditional node description, not a theorem that every mathematical family is sustained by reciprocal acts. Shared correlation, registration of alternatives and an ongoing encounter are distinct properties. In particular, a recording can preserve the source marginal while changing the receiving marginal and their correlations. Nor is the unretained complement automatically a reflected output: the difference between the identity and a positive retaining map need not be positive. For the blank-qubit averaging map \(M(A)=\operatorname{Tr}(A)I_2/2\), the positive projection \(E=\operatorname{diag}(1,0)\) gives \((\mathrm{id}-M)(E)=\operatorname{diag}(1/2,-1/2)\). An absorption/reflection interpretation requires actual positive outcome branches or an included native transaction with specified outgoing readings.

\textbf{What the node retains.} By Theorem \hyperref[res-1.3]{1.3} and Theorem \hyperref[res-1.4]{1.4} the response leaves every reading in \(\mathcal F\) unchanged. It also fixes the balance \(\eta=E_{\mathcal F,*}\sigma\). The divergence \(D_S(\eta\Vert\rho_S)\) is therefore constant, while \(D_S(P_{t,*}\sigma\Vert\eta)\) tends to zero. Only the latter term needs restoring after a disturbance by this response. The mode estimate in Theorem \hyperref[res-1.3]{1.3} controls observables in the KMS norm. Converting it to a bound on an entropy requires a separate argument.

Three algebras remain distinct. The density record \(\mathcal R_S=\{\rho_S\}'\cap\mathcal A_S\) and its commutative centre \(\mathcal B_S\) are the objects of \cite[Definition 1.13]{bib-1}. The boundary is fixed by every inside unitary preserving the density; the fixed algebra of one logarithmic flow can be larger than the density record. The transfer algebra \(\mathcal F\) instead comes from the pair's supported comparison maps, uniquely determined by the joint readings and chosen KMS pairing in~\textcolor{accent}{\mbox{\cite[Theorem 1.19]{bib-1}}}. For a one-block family and its complementary factor in a pure full matrix stage, the round trip is identity on support and \(\mathcal F=\mathcal C_S\): all supported information is faithfully transferred and there is no contracting complement. For an independent pair, \(\mathcal F=\mathbb C p_S\), and only normalisation survives its round-trip response. Registration still compares alternative conditions on one fixed interface, as in \cite[Proposition 1.14]{bib-1}.

\textbf{Restoring a disturbed response.} Maintenance concerns a pattern that a specified process would otherwise change. Define its transient information by

\[
L(\sigma)=D_S(\sigma\Vert E_{\mathcal F,*}\sigma).
\]

Consider a finite alternating sequence with response extents \(t_j\ge0\). During response step \(j\), \(\sigma_j\) becomes \(\bar\sigma_j=P_{t_j,*}\sigma_j\). A subsequent explicitly represented transaction produces a density \(\sigma_{j+1}\) supported in \(\mathcal C_S\). Define response loss \(\ell_j=L(\sigma_j)-L(\bar\sigma_j)\ge0\), and restoration \(a_j=L(\sigma_{j+1})-L(\bar\sigma_j)\). Restoration may have either sign: a transaction can further disturb the target rather than maintain it.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.9}\textcolor{accent}{\textbf{Proposition 3.9 (Maintenance balance).}} Every such sequence satisfies

\[
L(\sigma_N)-L(\sigma_0)=\sum_{j=0}^{N-1}(a_j-\ell_j).
\]

If the same transient stock is restored after each response, \(a_j=\ell_j\) at each cycle. If the state is balanced, response losses vanish. The costs of restoring transactions obey the universal preservation ledger, including partner and correlation terms.

\emph{Proof.} The definitions give \(L(\sigma_{j+1})-L(\sigma_j)=a_j-\ell_j\). Sum and cancel. The balanced case follows from \(P_{t,*}E_{\mathcal F,*}=E_{\mathcal F,*}\). \(\square\)

The identity describes the informational task that repeated restoration performs. It does not equate \(L\) to a separate store of energy. The slope-work pairing of \cite[Definition 1.24]{bib-1} and the own-cost ledger give the corresponding changes for each concrete transaction.

The complete native cycle below computes the restoring reserve and includes the response environment.

\textbf{The reserve needed for restoration.} A finite restoration process supplies a computable reserve and cumulative loss. Fix the supported response of Definition \hyperref[res-1.2]{1.2} and a target density \(\sigma\in\mathcal C_S=p_S\mathcal A_Sp_S\). For \(t\ge0\), its response loss is

\[
\ell_\sigma(t)=D_S(\sigma\Vert\rho_S)
-D_S(P_{t,*}\sigma\Vert\rho_S).
\]

It is nonnegative, increases with \(t\), and is strictly positive for \(t>0\) unless \(\sigma\) is balanced, by Theorem \hyperref[res-1.4]{1.4}. Every source state below remains in this supported corner. By Theorem \hyperref[res-1.3]{1.3} and Theorem \hyperref[res-1.4]{1.4}, the retained divergence is invariant, so this is the same loss used in Proposition \hyperref[res-3.9]{3.9}:

\[
\ell_\sigma(t)=L(\sigma)-L(P_{t,*}\sigma).
\]

The earlier balance permits changing targets and signed restoration. Here the target and response reference are fixed, and each cycle restores the source exactly.

Include a finite reservoir algebra \(\mathcal A_R\) with a faithful reference density \(\tau_R\), and work on the fixed product algebra \(\mathcal C_S\otimes\mathcal A_R\) with its product own trace. Joint densities and their marginals use this trace; \(I(S:R)\) is the mutual information of \cite[Definition 1.15]{bib-1}. The source algebra may have several simple blocks. For the actual joint density define

\[
\mathscr R_\tau(\xi)
=D_R(\xi_R\Vert\tau_R)+I(S:R)_\xi.
\]

This reserve includes both the reservoir's departure from its reference and its correlations with the source. Consider cycles beginning at a density \(\xi_j\) on this product algebra with source marginal \(\sigma\). For \(t_j\ge0\), a local response produces \(\bar\xi_j=(P_{t_j,*}\otimes\mathrm{id})(\xi_j)\); a unitary \(W_j\in\mathcal U(\mathcal C_S\otimes\mathcal A_R)\) then gives \(\xi_{j+1}=W_j\bar\xi_jW_j^*\) with source marginal again \(\sigma\).

For comparison, the finite-reservoir Landauer identity~\textcolor{accent}{\mbox{\cite{bib-20}}} accounts for correlations and reservoir change starting from a product with a thermal reservoir. Here a restoration step can start with correlated systems. The reserve is measured relative to a specified invariant state, without a heat interpretation.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.10}\textcolor{accent}{\textbf{Theorem 3.10 (Restoration reserve).}} If each \(W_j\) preserves \(\rho_S\otimes\tau_R\), then

\[
\mathscr R_\tau(\xi_{j+1})
=\mathscr R_\tau(\xi_j)-\ell_\sigma(t_j)-\delta I_j,
\qquad
\delta I_j=I(S:R)_{\xi_j}-I(S:R)_{\bar\xi_j}\ge0.
\]

Consequently

\[
\sum_{j=0}^{N-1}\ell_\sigma(t_j)\le\mathscr R_\tau(\xi_0).
\]

For an unbalanced target and \(t_j\ge t_{\min}>0\), the number of complete exact restorations satisfies

\[
N\le\frac{\mathscr R_\tau(\xi_0)}{\ell_\sigma(t_{\min})}.
\]

For arbitrary restoration unitaries, the same identity has the additional term

\[
\mathcal W_j=
-\operatorname{tr}\!\left[
(\xi_{j+1}-\bar\xi_j)\log(\rho_S\otimes\tau_R)\right]
\]

on its right, and the summed upper bound becomes \(\mathscr R_\tau(\xi_0)+\sum_j\mathcal W_j\).

\emph{Proof.} For every joint state,

\[
D(\xi\Vert\rho_S\otimes\tau_R)
=D_S(\xi_S\Vert\rho_S)+\mathscr R_\tau(\xi).
\]

The response leaves the reservoir marginal unchanged, lowers source divergence by \(\ell_\sigma(t_j)\), and lowers mutual information by \(\delta I_j\), by data processing. A unitary preserving the product reference preserves the full relative entropy. Restoring the source marginal restores its first term, giving the reserve identity. Sum and use nonnegativity; monotonicity and strictness of \(\ell_\sigma\) give the count bound. For an arbitrary unitary, entropy is still invariant, so the change of full relative entropy is exactly \(\mathcal W_j\). \(\square\)

The signed term \(\mathcal W_j\) is a slope pairing against the fixed product reference. It identifies what an arbitrary internal restoration unitary supplies to this account. At a blank product reference it vanishes for every such unitary. An ambient transaction followed by restriction to these algebras is a different map: the restriction can change own entropy and requires the interface terms of~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-1}}} and \cite[Proposition 3.10]{bib-1}.

On matrix factors of dimensions \(d_S,d_R\), put \(\tau_{\min}=\lambda_{\min}(\tau_R)>0\). The reserve has the sharper finite bound

\[
\mathscr R_\tau(\xi_0)
\le-\log\tau_{\min}+\min\{H(\sigma),\log d_R\}
\le-\log\tau_{\min}+\log\min(d_S,d_R).
\]

Indeed, expanding the reserve cancels the reservoir entropy:

\[
\mathscr R_\tau(\xi_0)
=H(\sigma)-H(\xi_0)-\operatorname{Tr}(\xi_{0,R}\log\tau_R).
\]

The entropy difference is at most \(H(\sigma)\) and at most \(H(\xi_{0,R})\), by nonnegativity and Araki--Lieb, while the last term is at most \(-\log\tau_{\min}\). A maximally entangled state of Schmidt rank \(\min(d_S,d_R)\), with blank reservoir reference, attains the dimension-only bound. The actual reserve remains the sharpest input to Theorem \hyperref[res-3.10]{3.10}'s cycle estimate.

A complete three-cell example attains the per-cycle loss. Choose the independent blank-pair response of Example \hyperref[res-1.6]{1.6}, so \(\rho_S=I_2/2\) and \(P_{t,*}(\sigma)=e^{-t}\sigma+(1-e^{-t})I_2/2\). Take target \(\sigma=|0\rangle\langle0|\) and an independent blank environment cell \(E\). Construction \hyperref[res-3.6]{3.6} realises this fixed response by the exchange family's intrinsic act

\[
U_\theta=e^{i\theta G_{SE}},\qquad
\cos^2\theta=e^{-t}.
\]

The exchange family has own weights \(3/4,1/4\); its intrinsic parameter is \(2\theta/\log3\). The reduced source becomes \(\bar\sigma=\operatorname{diag}(q,1-q)\), \(q=(1+e^{-t})/2\), and \(\ell_\sigma(t)=H_{\mathrm{bin}}(q)\). The full \(SE\) entropy remains \(\log2\), giving

\[
c_E+I(S:E)=H_{\mathrm{bin}}(q).
\]

Thus the environment holds the cost and correlations omitted by the reduced response.

Prepare a reservoir cell \(R\) in the accounted pure state \(\sigma\), with reference \(\tau_R=I_2/2\), and exchange \(S,R\). The source returns to \(\sigma\), the former \(SE\) joint state moves to \(RE\), and the source factorises. Reservoir cost falls by exactly \(H_{\mathrm{bin}}(q)\). For \(t>0\),~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} identifies this reset as an intrinsic exchange-family act: its swap expectation is \(q\), its logarithmic gap is \(\log((1+q)/(1-q))\), and intrinsic parameter

\[
s_{\rm reset}=\frac{\pi}{\log((1+q)/(1-q))}
\]

implements SWAP up to scalar phase. The whole account is

\[
2\log2=c_S+c_R+c_E+I(R:E).
\]

At \(t=0\) no restoration is needed.

For any fixed \(N\), include \(N\) blank environment cells and \(N\) pure reservoir cells initially. A response encounter and a reset encounter with fresh cells at each cycle preserve the complete stage's cost \((N+1)\log2\). After \(j\) equal cycles, \(0\le j\le N\), its reservoir reserve is \(N\log2-jH_{\mathrm{bin}}(q)\). All used environment cells remain in the complete-stage account.

This produces a finite maintenance bound and an intrinsic realisation for a specified process. Selecting the target, reference, encounters and schedule is still required. Balanced targets have no response loss; shrinking response extents need not have a positive loss per cycle. Recomputing the response from each current actual marginal makes that defining marginal stationary. The fixed reference in the restoration problem therefore performs essential work.

\roomfor{100pt}
\subsection{3.5 Persistence, sharpness and the limits of counting}\label{persistence-sharpness-and-the-limits-of-counting}

\textcolor{accent}{\mbox{\cite[Theorem 1.3]{bib-1}}} gives \(0\le c_S\le\log n_S\). A family at its blank or sharp end is intrinsically flow-inactive, and a flow-active family in a pure full matrix stage lies strictly between the ends (\textcolor{accent}{\mbox{\cite[Theorem 1.27]{bib-1}}}). These concern changes in stage readings under the act. Boundary registration instead compares alternative conditions: \cite[Proposition 1.14]{bib-1} permits perfect registration of orthogonal sharp alternatives by a commutative algebra whose intrinsic flow is trivial.

Sharpness has another exact meaning. For binary weights \(1-\varepsilon,\varepsilon\), the difference between occupied logarithmic levels is

\[
\log\frac{1-\varepsilon}{\varepsilon}\longrightarrow+\infty
\quad(\varepsilon\downarrow0).
\]

The slope becomes singular near the boundary even though cost tends to the finite value \(\log2\). A production-rate divergence additionally requires a process that continues coupling the vanishing-weight sector to an occupied sector. It is not implied by the capacity bound.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.11}\textcolor{accent}{\textbf{Proposition 3.11 (Finite capacity and lifetime).}} A supported algebra of own capacity \(r_S\) contains at most \(r_S\) nonzero pairwise orthogonal record projections. This bounds a simultaneously readable perfect alphabet. It does not bound repeated readings of a record, imply positive loss per reading, or determine a finite lifetime.

\emph{Proof.} Each nonzero projection has own trace at least one. The sum of \(N\) orthogonal record projections therefore has trace at least \(N\) and at most \(r_S\). For the remaining assertions, take a diagonal record and an act fixing its algebra. Arbitrarily many repetitions preserve that record in the same finite stage. A periodic intrinsic counter likewise repeats while retaining a finite cyclic alphabet. \(\square\)

A useful lifetime statement can be formulated without treating its conditions as universal. Suppose a nonnegative reserve obeys \(B_{j+1}=B_j+i_j-d_j\), and there is a stage \(j_0\) from which \(i_j\le i_{\max}\) and \(d_j\ge i_{\max}+\epsilon\) hold for fixed \(\epsilon>0\). Then \(B_{j_0+m}\le B_{j_0}-m\epsilon\) for every subsequent feasible \(m\)-step update. Thus the reserve reaches zero within \(\lceil B_{j_0}/\epsilon\rceil\) further steps, or the stipulated update ceases to be feasible before that many steps can be completed. To apply this summation bound, reserve, input, drain and positive margin must be computed for the same process. Declaring drain proportional to resolution would supply the missing law.

Similarly, assigning \(n\) constituents to \(d_c\) roles forces a repeated role at \(n=d_c+1\), by pigeonhole. A repeated role is not a regeneration transaction. The missing bridge is a theorem making the actual repeated-role configuration restore the maintained response with a positive net credit. The count remains available without becoming an observer-existence or material-census law by itself.

\textbf{What changes when the record grows?} Proposition \hyperref[res-3.11]{3.11} allows the same record to be read repeatedly. Now let each step add a new binary factor. A recurring clock can revisit its old labels in one finite algebra, whereas the growing record can accumulate unbounded cost. For this calculation \(\varepsilon_n\) denotes the signed displacement from a blank pair of weights. The minority weight, denoted by \(\varepsilon\) in the sharpness calculation above, will be \(b_n\).

Consider the compatible finite family

\[
\rho_N=\bigotimes_{n=1}^{N}
\operatorname{diag}(\tfrac12+\varepsilon_n,\tfrac12-\varepsilon_n),
\qquad |\varepsilon_n|\le\tfrac12.
\]

It is a class of configurations within the finite domain. Independence, the binary factorisation and the choice of sequence are visible in its definition. No rule selects this family as the actual record of an observer.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.12}\textcolor{accent}{\textbf{Theorem 3.12 (Finite product cost).}} With \(a_n=\varepsilon_n^2\), \(b_n=\tfrac12-|\varepsilon_n|\), and \(f(\varepsilon)=\log2-H_{\mathrm{bin}}(\tfrac12+\varepsilon)\),

\[
c(\rho_N)=\sum_{n\le N}f(\varepsilon_n),
\qquad
2\sum_{n\le N}a_n\le c(\rho_N)
\le4\log2\sum_{n\le N}a_n.
\]

Furthermore \(H(\rho_N)=\sum_{n\le N}H_{\mathrm{bin}}(b_n)\). Summability of \(b_n\) need not imply bounded total entropy.

\emph{Proof.} Tensor-product eigenvalues give entropy additivity. For \(|2\varepsilon|<1\), integration of the binary entropy derivative gives

\[
f(\varepsilon)=\sum_{j\ge1}
\frac{(2\varepsilon)^{2j}}{(2j-1)2j}.
\]

The first term is \(2\varepsilon^2\). The ratio \(f(\varepsilon)/\varepsilon^2\) increases with \(|\varepsilon|\), and its continuous endpoint value is \(4\log2\). This proves the bounds, including the endpoints. Entropy is symmetric under interchanging the two probabilities. Finally, take \(b_1=b_2=0\) and, for \(n\ge3\), \(b_n=1/(n(\log n)^2)\). Then \(\sum b_n<\infty\), but \(H_{\mathrm{bin}}(b_n)\ge b_n\log(1/b_n)\ge1/(n\log n)\), whose sum diverges. \(\square\)

The last example distinguishes approaching a pure boundary from entropic freezing. Bounded entropy requires the stronger series \(\sum H_{\mathrm{bin}}(b_n)<\infty\). For small positive \(b_n\), this is equivalent to summability of \(b_n\log(1/b_n)\), since

\[
b\log(1/b)\le H_{\mathrm{bin}}(b)\le b\log(e/b).
\]

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.13}\textcolor{accent}{\textbf{Proposition 3.13 (Four extension regimes).}} For an infinite numerical sequence of the above finite-stage data, exactly one row of the table applies.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.3750}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.6250}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Regime
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Series condition
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Blank-directed & \(\sum a_n<\infty\) \\
Pure-boundary-directed & \(\sum b_n<\infty\) \\
Mixed boundary & Both preceding sums diverge, but \(\sum\min(a_n,b_n)<\infty\) \\
Divergent minimum sum & \(\sum\min(a_n,b_n)=\infty\) \\
\end{longtable}
}

Every finite prefix admits an extension in each regime. No statistic of that prefix identifies the regime.

\emph{Proof.} Writing \(x=|\varepsilon|\in[0,1/2]\), one has \(a+b=x^2+1/2-x\ge1/4\). Thus the first two sums cannot both converge. Convergence of either implies convergence of the minimum sum. If neither converges, the minimum sum either converges or diverges, giving the remaining alternatives.

For explicit extensions indexed by \(j\ge1\), use \(\varepsilon_j=1/[4(j+1)]\) for the first regime. Use \(b_j=(j+2)^{-2}\) for the second. Alternate those two schedules for the third. Use the constant \(\varepsilon_j=1/4\) for the fourth. Their claimed convergence properties follow from the square-summable sequences and the positive limits on the complementary subsequences. Appending any finite prefix changes none of the convergence tests. Identical prefixes have identical prefix statistics. \(\square\)

The last row can hold even when all sites approach the blank limit. For \(\varepsilon_n=1/(4\sqrt n)\) the minimum is \(a_n=1/(16n)\), whose sum diverges although \(\varepsilon_n\to0\). Divergence alone therefore gives no interior accumulation point. At any finite stopping point the tail is still open.

\textbf{Which sites contribute appreciably?} A useful scalar of a nonblank, nonsharp binary spectrum is

\[
g(\varepsilon)=
(\tfrac12-\varepsilon)
\log\frac{1+2\varepsilon}{1-2\varepsilon},
\qquad0<\varepsilon<\tfrac12.
\]

It multiplies the minority probability by the logarithmic spectral ratio. Both factors are already determined by the density. Interpreting their product as a resource would require a protocol that uses it.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.14}\textcolor{accent}{\textbf{Proposition 3.14 (Positive-statistic window).}} The function \(g\) is positive in the open interval, extends continuously by zero to its endpoints, and has a unique maximum. For any \(u>0\), its superlevel set \(\{\varepsilon:g(\varepsilon)\ge u\}\) is either empty or a compact subset of \((0,1/2)\). If infinitely many sites satisfy \(g(|\varepsilon_n|)\ge u\), their contributions make both \(\sum\varepsilon_n^2\) and \(\sum\min(\varepsilon_n^2,b_n)\) diverge.

\emph{Proof.} Positivity and the zero limit at \(\varepsilon=0\) are immediate. At the other endpoint set \(x=1/2-\varepsilon\). Then \(g=x\log[(1-x)/x]\to0\). As a function of \(x\in(0,1/2)\), its second derivative is

\[
-\frac1{x(1-x)}-\frac1{(1-x)^2}<0.
\]

Its derivative tends to \(+\infty\) at zero and is negative at \(1/2\), giving one maximum. A positive superlevel set is closed in the compact closed interval and avoids both endpoints. Applied to \(|\varepsilon_n|\), the two nonnegative quantities in the final assertion therefore have positive minima on that set. Infinitely many such terms force divergence. \(\square\)

A condition on the expected value per trial does not follow from a condition on the value of the events that happened. Rare events may carry large logarithmic ratios while occurring with vanishing probability. The proposition locates exactly the scalar property needed for a window, without asserting that persistence enforces it.

The finite-prefix result similarly does not prove that readable constants are independent of the conditions for persistence. A parameter may control every term of an extension, rather than one freely modifiable prefix. For instance a constant bias \(\varepsilon\) yields bounded total cost only at \(\varepsilon=0\) and a divergent minimum sum for \(0<|\varepsilon|<1/2\). A parameter-to-record map must therefore be retained when asking what a persistence condition constrains.

\roomfor{100pt}
\subsection{3.6 When two responses identify the same species}\label{when-two-responses-identify-the-same-species}

A node's identity for another reader is a property of its observable response. Two tokens may implement the same channel while carrying different states; identical marginals can also participate in different joint relations.

On one supported factor \(M_n\), compare complete instruments \(\Phi=(\Phi_x)_{x\in\mathcal X}\) and \(\Psi=(\Psi_x)_{x\in\mathcal X}\), with a shared finite outcome set \(\mathcal X\) and component maps \(M_n\to M_n\). A channel is the case of one outcome. The outcome labels stay fixed under the simultaneous input/output unitary relabellings below. Define

\[
J(\Phi_x)=(\mathrm{id}\otimes\Phi_x)(|\Gamma_n\rangle\langle\Gamma_n|),
\qquad |\Gamma_n\rangle=n^{-1/2}\sum_j|j,j\rangle,
\]

and retain the labelled direct sum \(J_{\mathrm{out}}(\Phi)=\bigoplus_xJ(\Phi_x)\). The input vector is normalised once; the outcome blocks are not separately normalised, so their traces retain the outcome weights. The Choi operator of the summed channel loses its outcome resolution.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-3.15}\textcolor{accent}{\textbf{Theorem 3.15 (Metric on response classes).}} On a fixed labelled architecture,

\[
d_{\mathrm{ID}}([\Phi],[\Psi])
=\min_{V\in U(n)}
\left\|J_{\mathrm{out}}(\Phi)
-J_{\mathrm{out}}(\operatorname{Ad}_V\circ\Psi\circ\operatorname{Ad}_{V^*})\right\|_1
\]

is a metric on unitary-equivalence classes. Zero distance gives equality of all response statistics after relabelling. Different maps have a separating input/output test when the complete architecture is accessible.

\emph{Proof.} Compactness of \(U(n)\) and continuity give attainment. Distance zero means that for some \(V\), the labelled Choi operators agree, hence \(\Phi_x=\operatorname{Ad}_V\circ\Psi_x\circ\operatorname{Ad}_{V^*}\) for every \(x\). Simultaneous conjugation induces unitary conjugation on Choi operators and preserves trace norm. Inverting and composing relabellings gives symmetry and triangle inequality. For separation, density matrices span the Hermitian inputs, and any nonzero Hermitian output difference is detected by an effect. \(\square\)

For memoryless use, equality propagates through each finite composition by induction. A memoryful device must include its memory and transitions in the response object; equal one-step averages do not determine every multi-time experiment. Species equivalence therefore need not identify current token states.

The measured event rate also needs the conversion from active sites to registered outcomes. A detector may saturate while the underlying transition continues, or lose retained distinctions under overload. Neither saturation nor a finite capacity bound implies collapse of the underlying unitary state. A history-level account must say which algebra is retained, which outcome probabilities change, and how fresh record capacity is supplied.

\clearpage

\roomfor{146pt}
\section{4. Independent parts and retained identity}\label{independent-parts-and-retained-identity}

A state can split into independent factors while its response joins them. We construct both partitions at a specified resolution. A record that identifies the present component must also pass a successor test if it is to be used again.

\roomfor{100pt}
\subsection{4.1 The finest correlation components}\label{the-finest-correlation-components}

A node can contain several constituents without presenting several independently readable responses. Two related decompositions describe this situation: the correlation components of a specified state and the independent components of a fixed response map. Both use an explicitly given constituent cut. They provide the objects on which the later protection, formation and release tests act; neither establishes persistent binding by itself.

Identifying this mathematical partition from records remains a separate question. The density boundary and registration tests are defined in \cite[Definition 1.13]{bib-1} and \cite[Proposition 1.14]{bib-1}. Compare the correlation account in \cite[Definition 1.15]{bib-1} and~\textcolor{accent}{\mbox{\cite[Theorem 1.16]{bib-1}}} with the prediction criterion in~\textcolor{accent}{\mbox{\cite[Theorem 1.5]{bib-2}}}.

Fix a tensor cut \(\mathcal A=\bigotimes_{i\in I}M_{d_i}\), with a finite nonempty set \(I\) of cells of capacities \(d_i\ge2\), and let \(\rho\) be its own density. It may be singular or be the restriction of a larger state. For a partition \(\pi\) of the cell labels, put

\[
\chi_\pi(\rho)=\bigotimes_{B\in\pi}\rho_B,
\]

where \(\rho_B\) is the reduction to block \(B\). Call \(\pi\) a product partition when \(\rho=\chi_\pi(\rho)\), equivalently \(C_\pi=0\) by~\textcolor{accent}{\mbox{\cite[Theorem 1.23]{bib-1}}}. The product comparison is generally nonlinear in \(\rho\); it is not an asserted channel. Write \(\pi\preceq\sigma\) when \(\pi\) refines \(\sigma\).

Szalay~\textcolor{accent}{\mbox{\cite{bib-21}}} proves that the partitions over which a mixed state is a product are closed under common refinement. The finest partition follows by taking the meet of this finite family. We include the argument to set up the perturbation test below. Product structure is stronger than separability.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.1}\textcolor{accent}{\textbf{Theorem 4.1 (Finest correlation partition).}} Every density has a unique finest product partition \(\pi_\rho\). Its product partitions are exactly the coarsenings of \(\pi_\rho\). Each block density factors across no nontrivial bipartition of its cells; this irreducibility characterises the blocks.

\emph{Proof.} Suppose \(\rho\) factors over both \(\pi\) and \(\sigma\). Reducing the latter factorisation to \(B\in\pi\) gives

\[
\rho_B=\bigotimes_{C\in\sigma:\,B\cap C\ne\varnothing}\rho_{B\cap C}.
\]

Substituting into the former factorisation proves that \(\rho\) factors over the common refinement \(\pi\wedge\sigma\), whose blocks are the nonempty intersections. There are finitely many partitions, and the one-block partition always qualifies. Repeated common refinement therefore gives a product partition refining every other one. Grouping its factors proves the converse and uniqueness.

A reducible block could be split to give a finer product partition. Conversely, intersecting any product partition with irreducible blocks with \(\pi_\rho\) cannot split those blocks, so they coincide. Testing bipartitions suffices: a factorisation into more pieces also factors across a grouping into two. \(\square\)

An exact procedure therefore splits any current block with zero mutual information across a bipartition until no split remains. It terminates after at most \(|I|-1\) splits, independently of their order. This is a uniqueness statement, not an efficient tomography claim.

No faithfulness assumption was used: the reductions and product equalities hold at every rank. The partition is unchanged by local basis choices and covariant under transporting the state and cut together. Tensoring an independent additional cell onto a density adds that cell as a separate component, because its independence is explicit and none of the existing irreducible reductions changes.

The cut remains essential. A Bell vector is irreducible on its usual two-cell cut and product on a suitably conjugated cut.~\textcolor{accent}{\mbox{\cite[Theorem 4.7]{bib-1}}} can determine a cut from appropriate primitive tests; Theorem \hyperref[res-4.1]{4.1} then groups its cells from the state. Primitive noncommutation and state correlation answer different questions.

Pairwise correlations also do not suffice. The even-parity state

\[
\rho_{ABC}=\tfrac14\bigl(
|000\rangle\langle000|+|011\rangle\langle011|
+|101\rangle\langle101|+|110\rangle\langle110|\bigr)
\]

has every one-cell marginal blank and every two-cell marginal \(I_4/4\). Nevertheless

\[
C_{(A,B,C)}=\log2,
\qquad I(A:BC)=I(B:AC)=I(C:AB)=\log2.
\]

Thus its finest partition is \(\{ABC\}\), although the graph of nonzero pairwise mutual informations is empty. This classical mixture also shows that correlation components are not an entanglement criterion. Separate one- and two-cell tests cannot distinguish it from \(I_8/8\); the joint parity effect \((I+Z_AZ_BZ_C)/2\) gives weights one and one half.

For a pure density, every block of a product partition is pure: its zero total entropy is the sum of nonnegative block entropies. Each non-singleton irreducible block is then entangled across every nontrivial bipartition of its cells. Mixed densities admit the classical correlations of the parity example. Purity changes this interpretation, while the same partition theorem covers both cases without a support or rank restriction.

\textbf{Changing the resolution.} \cite[Proposition 3.8]{bib-1} gives the exact refinement account and its closest-product comparison. We now apply it to the components selected by Theorem \hyperref[res-4.1]{4.1}.

At \(\pi_\rho\), all fine-cut correlation lies inside its components. An included exterior \(E\) still contributes

\[
c_{SE}=c_E+\sum_{B\in\pi}c_B+C_\pi(\rho_S)+I(S:E).
\]

Internal factorisation does not imply isolation from that exterior. Overlapping clusters instead require the correction for the common part and the conditional mutual information in~\textcolor{accent}{\mbox{\cite[Theorem 3.11]{bib-1}}}. Neither summing overlapping costs nor changing the descriptive grouping is a transaction.

\roomfor{100pt}
\subsection{4.2 Visible correlations and perturbations}\label{visible-correlations-and-perturbations}

Put \(T(\rho,\sigma)=\tfrac12\|\rho-\sigma\|_1\) and \(d_\pi(\rho)=T(\rho,\chi_\pi(\rho))\). This defect need not equal the trace distance to the closest product state.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.2}\textcolor{accent}{\textbf{Theorem 4.2 (Visibility and robustness of components).}} For a partition with \(m\) blocks,

\[
d_\pi(\rho)\le\sqrt{C_\pi(\rho)/2},
\qquad
|d_\pi(\rho)-d_\pi(\sigma)|\le(m+1)T(\rho,\sigma).
\]

One common input-independent recording instrument, with the same pulled-back effect for each event on \(\rho\) and \(\chi_\pi(\rho)\), gives output laws at total-variation distance at most \(d_\pi(\rho)\). A visible event difference \(e\) therefore certifies \(C_\pi\ge2e^2\).

For each non-singleton component \(B\in\pi_\rho\), let

\[
\eta_B=\min_{\varnothing\ne A\subsetneq B}
T(\rho_B,\rho_A\otimes\rho_{B\setminus A})>0.
\]

When such blocks exist, put \(\eta=\min_B\eta_B\). Then \(T(\rho,\sigma)<\eta/3\) prevents any original component from splitting: \(\pi_\sigma\) coarsens \(\pi_\rho\). Nevertheless every state with at least two components has arbitrarily close states with just one component.

\emph{Proof.} Apply~\textcolor{accent}{\mbox{\cite[Lemma 1.8]{bib-1}}} to \(\rho\) and \(\chi_\pi(\rho)\), whose divergence is \(C_\pi\) by~\textcolor{accent}{\mbox{\cite[Theorem 1.23]{bib-1}}}. It gives \(C_\pi\ge2d_\pi^2\).

Tensor telescoping and partial-trace contraction give

\[
T(\chi_\pi(\rho),\chi_\pi(\sigma))
\le\sum_{B\in\pi}T(\rho_B,\sigma_B)
\le mT(\rho,\sigma).
\]

The triangle inequality proves the defect bound. The same input effect represents each grouped event in both trials. Its expectation difference is at most trace distance. Maximising over outcome subsets gives total variation.

Irreducibility and finiteness make every \(\eta_B\) positive. The defect bound with two blocks keeps every bipartition of \(\sigma_B\) nonproduct when \(T(\rho,\sigma)<\eta/3\). A product partition of \(\sigma\) splitting an original block would, on reduction, contradict this fact. Singletons need no margin; if all blocks are singletons, every partition already coarsens them.

For the last assertion choose \(\tau_B\ne\rho_B\) on every original block, possible because all cells are nontrivial, and put

\[
\tau=\bigotimes_B\tau_B,
\qquad \sigma_\epsilon=(1-\epsilon)\rho+\epsilon\tau.
\]

Its distance from \(\rho\) is at most \(\epsilon\). For sufficiently small positive \(\epsilon\), no original block splits. Across any nontrivial grouping \(L\mid R\) of whole original blocks,

\[
(\sigma_\epsilon)_{LR}-(\sigma_\epsilon)_L\otimes(\sigma_\epsilon)_R
=\epsilon(1-\epsilon)(\rho_L-\tau_L)\otimes(\rho_R-\tau_R)\ne0.
\]

Both factors are nonzero, as reduction to an original block shows. No grouping factorises, proving the claim. \(\square\)

Thus exact components have a computed margin against splitting but no general margin against merging. Approximate independence has a quantitative reading error without an arbitrary binding threshold. By~\textcolor{accent}{\mbox{\cite[Theorem 1.5]{bib-2}}}, the product comparison is exactly invisible to a protocol precisely when \(\rho-\chi_\pi(\rho)\) annihilates its actual effect span \(\mathcal V_\Pi\). Algebraic products are additional tests only when performed. The fixed-protocol bound does not compare different state-dependent acts as though their effects were identical.

\textbf{Why the instrument qualification matters.} On two qubits put \(A=X\otimes I\), \(G=Z\otimes Z\) and \(\rho_z=(I+3A/5+zG)/4\). For \(z=1/5\) its product of marginals is \(\rho_0\). The states are positive by anticommutation, and their trace distance is \(1/10\). Use the family generated by \(G\), extent \(t=\pi/\log(3/2)\) and final event \((I+A)/2\) on each. By~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} the event probability is

\[
 f(z)=\tfrac12\big(1+\tfrac35\cos(2t\operatorname{atanh}z)\big).
\]

The two probabilities are \(1/5\) and \(4/5\). The evaluated unitaries differ. Applying the fixed-instrument certificate to this comparison would incorrectly infer \(C_\pi\ge0.72\), although the eigenvalues give \(C_\pi=H_{\mathrm{bin}}(4/5)-H_{\mathrm{bin}}((1+\sqrt{2/5})/2)<0.024\).

More generally, a fixed instrument on \(k\) independent copies has unconditional event probabilities polynomial in \(z\) of degree at most \(k\). The displayed function is real analytic on \((-1,1)\) and has no limit at \(1\). Equality on any open physical interval would imply equality throughout that analytic domain, which is impossible. This excludes exact unconditional realisation on that interval for every fixed finite \(k\). The argument leaves restricted preparations, approximation and selective records separate.

An approximate component attribution from observations therefore requires specified tests and justified error bounds. Theorem \hyperref[res-4.2]{4.2} controls their receiving-law discrepancy; it neither selects a universal correlation threshold nor identifies an exact product component with a persistent physical object.

For the parity example, the trace defect from the product of its cell marginals is exactly \(1/2\), attained by the parity effect. Yet its defect is invisible to every protocol restricted to the separate proper-subsystem expectations just described. The specified joint state and its restricted readings therefore answer different questions: a distinction present in the former need not be identifiable from the latter. The correlation component belongs to the complete mathematical account, while its attribution by a reader requires an adequate record.

\roomfor{100pt}
\subsection{4.3 Independent responses and a shared parameter}\label{independent-responses-and-a-shared-parameter}

Fix a finite cell index set \(I\) and a CPTP map

\[
\Phi:\bigotimes_{i\in I}M_{d_i^{\mathrm{in}}}
\longrightarrow\bigotimes_{i\in I}M_{d_i^{\mathrm{out}}}.
\]

The input and output cells share these labels; their dimensions may differ. Its normalised Choi state is

\[
J(\Phi)=(\mathrm{id}\otimes\Phi)(|\Gamma_D\rangle\langle\Gamma_D|),
\qquad D=\dim\mathcal H_{\rm in}.
\]

Group each cell's input reference and output into one constituent. The gates, preparations and map are held fixed across compared inputs.

Rivas and Müller~\textcolor{accent}{\mbox{\cite{bib-22}}} give the two-party product criterion for channels through their Choi states. Grouping each input with its own output lets us use the same criterion on any finite partition and then apply the refinement result~\textcolor{accent}{\mbox{\cite{bib-21}}}.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.3}\textcolor{accent}{\textbf{Theorem 4.3 (Finest independent-response partition).}} A partition \(\pi\) factors \(J(\Phi)\) exactly when \(\Phi=\bigotimes_{B\in\pi}\Phi_B\) for CPTP block maps. There is consequently a unique finest such partition \(\pi_\Phi\); all independent-response partitions are its coarsenings.

\emph{Proof.} The normalised reference vector factors over input cells, so product maps have product Choi states. Conversely, each block reduction \(J_B\) of a product Choi state is positive and normalised. Trace preservation gives

\[
\operatorname{Tr}_{\rm out}J(\Phi)=I_{\rm in}/D,
\qquad
\operatorname{Tr}_{B,\rm out}J_B=I_{B,\rm in}/d_{B,\rm in}.
\]

The normalised Choi correspondence therefore assigns a CPTP map to each \(J_B\). Injectivity identifies their product with \(\Phi\). Apply Theorem \hyperref[res-4.1]{4.1} to the paired input/output cells; any one-dimensional paired cell is already an independent singleton and can be restored after applying that result to the nontrivial cells. \(\square\)

For an instrument, retain its classical outcome register in the output and specify its allocation to the architecture. A shared label is not automatically a collection of independent labels. For a memoryful device, include memory and transitions, as in Theorem \hyperref[res-3.15]{3.15}. Transport the cut with a unitary relabelling; forgetting the cut also forgets these constituent labels. A limited interface need not distinguish every component of the full map, consistent with Definition \hyperref[res-3.8]{3.8}.

The factorisation criterion compares all inputs and outputs of the stated map. A particular product input producing a product output is insufficient. Conversely, a product channel may act on an initially correlated state without removing its correlations. This is why complete response data and current-state data enter different classifications, even when both refer to exactly the same cells.

The comparison is quantitative. Let \(J_\pi=\bigotimes_BJ_B\), with product channel \(\Phi_\pi\). Theorem \hyperref[res-4.2]{4.2} bounds \(T(J,J_\pi)\) by \(\sqrt{C_\pi(J)/2}\). For any input density \(\sigma\) and output effect \(Q\), Choi inversion gives

\[
|\operatorname{Tr}Q(\Phi-\Phi_\pi)(\sigma)|
=D|\operatorname{Tr}[(\sigma^{\mathsf T}\otimes Q)(J-J_\pi)]|
\le D\,T(J,J_\pi),
\]

since \(\sigma^{\mathsf T}\otimes Q\) is an effect. This unassisted-input bound retains the dimension factor; the normalised Choi state does not assert a physical preparation of its reference.

A recomputed native map (\cite[Definition 1.24]{bib-1}) \(\rho\mapsto e^{itK_S(\rho)}\rho e^{-itK_S(\rho)}\) can be nonlinear and has no single CPTP Choi state. Theorem \hyperref[res-4.3]{4.3} applies to fixed operational maps, including a fixed pair-derived response or a native unitary evaluated at a specified reference. It cannot silently freeze a changing unknown slope.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.4}\textcolor{accent}{\textbf{Proposition 4.4 (Joint state-and-response organisation).}} For a current state and fixed response on the same constituent architecture, the finest grouping that factors both is

\[
\pi_{\rho,\Phi}=\pi_\rho\vee\pi_\Phi.
\]

Its blocks are the equivalence classes generated by membership in a common block of either partition.

\emph{Proof.} Theorem \hyperref[res-4.1]{4.1} and Theorem \hyperref[res-4.3]{4.3} make simultaneous factorisation equivalent to coarsening both partitions. The equivalence relation generated by their two relations is exactly their finest common coarsening. \(\square\)

Neither argument determines the other. A Bell state has one correlation component, while the identity channel factors. Conversely CNOT fixes the product \(|00\rangle\), but its normalised Choi vector in paired-cell order is

\[
\tfrac1{\sqrt2}\bigl(
|00\rangle_{A_{\rm in}A_{\rm out}}|\Phi^+\rangle_{B_{\rm in}B_{\rm out}}
+|11\rangle_{A_{\rm in}A_{\rm out}}|\Psi^+\rangle_{B_{\rm in}B_{\rm out}}\bigr).
\]

The displayed vectors are orthonormal on both sides, giving Schmidt rank two and correlation \(2\log2\). Its channel has one component although this input and output are products. The canonical join classifies the supplied pair; it does not select that channel as the next act.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.5}\textcolor{accent}{\textbf{Proposition 4.5 (Product round trips and composite response).}} For commuting disjoint tensor factors \(S_i,U_i\), if the defining joint density factors as \(\bigotimes_i\rho_{S_iU_i}\), then the supported reading maps and round trip factor:

\[
\Phi_{S\leftarrow U}=\bigotimes_i\Phi_{S_i\leftarrow U_i},
\qquad M_{S|U}=\bigotimes_iM_{S_i|U_i}.
\]

Its globally defined Poisson response need not be a product of the individual Poisson responses.

\emph{Proof.} Partial slicing and the marginal inverse-square-root sandwiches factor on elementary tensors, which span the supported algebra. Supports themselves are products, so no inverse on a kernel is required. Composition gives the round trip. But

\[
e^{t(\bigotimes_iM_i-\mathrm{id})}
=e^{-t}\sum_{n\ge0}\frac{t^n}{n!}\bigotimes_iM_i^n
\]

has one common iteration index, whereas the product of individual responses sums independent indices.

For a counterexample take two independent blank source/reader pairs. Each dual round trip resets to \(I_2/2\); their product resets to \(I_4/4\). The global response on \(|00\rangle\langle00|\) is

\[
\sigma_t=q|00\rangle\langle00|+(1-q)I_4/4,
\qquad q=e^{-t}.
\]

It has \(\langle Z_1\rangle=\langle Z_2\rangle=q\) and \(\langle Z_1Z_2\rangle=q\), hence covariance \(q(1-q)>0\) for finite \(t>0\). A product channel sends products to products, so this response does not factor. \(\square\)

Its defining blank remains stationary; the changing state is the named comparison input. Each output marginal still depends only on its corresponding input marginal, so the response permits no signalling between cells. Nonproduct response therefore does not itself establish causal interaction. The calculation follows the existing functional calculus without asserting an actual shared Poisson clock.

The product of the local responses has a different exact generator. If \(\widetilde M_i\) acts as \(M_i\) on cell \(i\) and as identity elsewhere, then these maps commute and

\[
\bigotimes_i e^{t(M_i-\mathrm{id})}
=\exp\!\left[t\sum_i(\widetilde M_i-\mathrm{id})\right].
\]

Commuting exponentials prove the identity. It provides the corresponding independent-response construction, while the original global response uses \(\bigotimes_iM_i-\mathrm{id}\). Neither formula alone selects which response or contact organisation actually occurs. The distinction must remain visible when several node descriptions are combined.

These results distinguish correlation components, independent response components and interface-relative nodes. They do not make a component persistent under every allowed act.~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}},~\textcolor{accent}{\mbox{\cite[Theorem 5.3]{bib-1}}} and~\textcolor{accent}{\mbox{\cite[Theorem 5.4]{bib-1}}} permit changes from product to correlated pure endpoints across the same cut, while preserving full-stage cost. Formation, preservation and release require statements about the actual continuation and its complete account, including the exterior. Organisation supplies precise objects for those questions; it does not supply their occurrence rule.

\roomfor{100pt}
\subsection{4.4 Maintenance, retained blocks and future motion}\label{maintenance-retained-blocks-and-future-motion}

Correlation components describe a state; a preservation contract specifies what a continuation must retain. On a complete finite \(B(H)\), let \(C_1,\ldots,C_r\) be supplied Hermitian protected observables, including all historical pointers whose labels must remain fixed. Put

\[
\mathcal C=C^*(I,C_1,\ldots,C_r),\qquad
\mathcal A=\mathcal C'.
\]

Pointwise preservation means \(U^*C_jU=C_j\), rather than preservation of one state's expectations. It does not require a current source observable to equal its historical recorded value.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.6}\textcolor{accent}{\textbf{Proposition 4.6 (Maximal maintenance algebra and native menu).}} A unitary preserves every \(C_j\) pointwise exactly when it belongs to \(\mathcal A\). A Hermitian generator preserves them throughout an interval around zero exactly when it belongs to \(\mathcal A\). For a fixed family algebra \(\mathcal B\), all its native acts preserve them pointwise for every input density if and only if \(\mathcal B\subseteq\mathcal A\). Faithful inputs and extents near zero already suffice for the last converse.

\emph{Proof.} The unitary condition is equivalent to \(UC_j=C_jU\). A generator in \(\mathcal A\) has exponentials in \(\mathcal A\). Differentiating at zero proves the converse. If \(\mathcal B\subseteq\mathcal A\), its own density, supported logarithm and native unitary belong to \(\mathcal A\). The restriction of the state to \(\mathcal C\) therefore stays unchanged even when each input selects a different such family and extent.

Conversely, choose any Hermitian \(H_0\in\mathcal B\) and the faithful own density \(h=e^{H_0}/\operatorname{tr}_{\mathcal B}(e^{H_0})\). In the representation \(\mathcal B=\bigoplus_b(M_{n_b}\otimes I_{m_b})\), the ambient density with blocks \(h_b\otimes I_{m_b}/m_b\) is faithful and restricts to \(h\) under the own trace. Its actual native logarithm is \(H_0-\log Z\,I\), where \(Z=\operatorname{tr}_{\mathcal B}(e^{H_0})\). Preservation forces \([H_0,C_j]=0\). Hermitian elements span \(\mathcal B\), proving the inclusion. \(\square\)

Proposition \hyperref[res-4.6]{4.6} gives the largest algebra compatible with the preservation demand. An apparatus may restrict the menu further. A scalar slope at one input or a return at one extent can preserve the archive even for a family outside \(\mathcal A\). Neither suffices for the universal criterion.

\textbf{Can the record predict the successor?} Suppose the protected observables commute, with joint projections \(P_z\). Then

\[
H=\bigoplus_z H_z,\qquad
\mathcal A=\bigoplus_z B(H_z),\qquad
r_z=P_z\rho P_z|_{H_z},\qquad \sum_z\operatorname{Tr}r_z=1.
\]

The restriction to \(\mathcal A\) is the whole list of unnormalised quantum blocks \((r_z)_z\), not merely their masses. Intersector coherences are omitted only relative to this retained operation and query class.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.7}\textcolor{accent}{\textbf{Proposition 4.7 (Adaptive maintenance and growing records).}} Suppose two complete states agree on \(\mathcal A\), and a common policy selects its family \(\mathcal B\subseteq\mathcal A\), extent, stopping decision and finite resource update using only that restriction and equal retained context. Their native successor restrictions agree. This iterates through a funded finite horizon. If a new actual record has mutually orthogonal pointer projections \(R_x\in\mathcal A\) summing to the unit, protecting it replaces \(\mathcal A\) by \(\mathcal A\cap\{R_x:x\}'\); equal contexts then also have equal extended record laws and successor restrictions on the new algebra.

\emph{Proof.} Equal restrictions give equal trace pairings on \(\mathcal B\), hence the same own density, support, supported logarithm and native unitary \(U\). For \(X\in\mathcal A\), \(U^*XU\in\mathcal A\), so the two updated expectations agree. Equal retained inputs select the same next fragment and context update. Induction gives the first claim, including stopping. The new protected algebra is a common subalgebra, so equality restricts to it. Every new joint event \(P_zR_x\) belongs to that algebra; its probability agrees. Iteration yields equality of the terminal archive law and all positive-prefix conditionals. No conditional value is assigned to a zero-weight prefix. \(\square\)

Both alternatives use the same policy. Its memories and controllers belong to the complete state from the outset, with unused slots identified in the resource account. If a later interface exposes observables outside the retained algebra, equality on that algebra alone may cease to suffice.

The block recursion is \(r_z^+=U_z(r)r_zU_z(r)^*\). Its coefficients can depend on the entire block list. In particular, a binary \(P=\bigoplus_z P_z^{\rm work}\) has actual unread weight

\[
p=\sum_z\operatorname{Tr}(r_zP_z^{\rm work}),
\]

and the same coefficients \(\log p,\log(1-p)\) determine every block of its slope. Separately normalising the \(r_z\) and substituting different branch slopes changes the process.

For an explicit new record, let a fresh qubit be independently in \(|+\rangle_R\), and let a Hermitian involution \(O\) on the other factors commute with every old pointer. The native family

\[
W_{O,R}=\frac{X_R+OZ_R}{\sqrt2}
\]

has actual ready mean \(1/\sqrt2\), independently of the unread source state. Its native reflection coherently maps

\[
|\psi\rangle|+\rangle_R\longmapsto
\sum_{o=\pm1}\Pi_o^O|\psi\rangle|o\rangle_R
\]

up to a scalar phase, by the two eigenvalue identities used in \cite[Construction 6.9]{bib-1}. It preserves all old pointers. Protect \(Z_R\) after writing; requiring its preservation during the write would forbid the required change. The new blocks, omitting the fixed pointer ket from the coordinates, are \(\Pi_{o,z}^O r_z\Pi_{o,z}^O\). They represent a restriction of the unread state, rather than physical collapse. Each write uses a funded ready register; Proposition \hyperref[res-4.7]{4.7} supplies no free renewal.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.8}\textcolor{accent}{\textbf{Example 4.8 (Equal current record laws and unequal successors).}} Let an existing protected label have sign \(q=\pm1\), and consider the complete block-diagonal states

\[
\rho_\epsilon=\frac12\sum_{q=\pm1}|q\rangle\langle q|\otimes
\frac{I+X/2+\epsilon qY/2}{2},\qquad \epsilon=\pm1.
\]

Both have identical protected-label probabilities, identical data marginal \((I+X/2)/2\), identical current joint label/data-\(Z\) probabilities, and the same global spectrum. Their internal quantum blocks differ. Under the same data-\(X\) native family at extent \(\pi/(2\log3)\), followed by the same native data-\(Z\) writer into an included fresh register,

\[
p_\epsilon(q,z)=\frac14(1-\epsilon qz/2).
\]

In the retained \(q=+1\) sector, the next positive-record probabilities are \(1/4\) and \(3/4\).

\emph{Verification.} Each conditional Bloch vector has squared length \(1/2\), so the inputs are positive and have matching block spectra. Their unread data-\(X\) mean is \(1/2\), giving actual own weights \(3/4,1/4\) in both cases. This family fixes that mean throughout its act, so the recomputed native unitary at the given extent is, up to scalar phase, \(e^{i\pi X/4}\). It sends \(Y\) to \(-Z\), giving conditional final \(Z\)-mean \(-\epsilon q/2\). The writer has the common whole-state ready mean \(1/\sqrt2\) and writes precisely that sign. Both acts commute with the old label operator, so its archived value is preserved. \(\square\)

The current data-\(Z\) probabilities describe available tests. Writing them to a separate archive before the act would change the experiment. Here identical probability tables and scalar accounts conceal different coherences in the two initial states.

There is also an exact failure of branchwise native recomputation. Replace the conditional data states by \((I+qX/2+Y/2)/2\). Their unread data-\(X\) mean is zero; the actual binary logarithm is scalar and the process remains stationary, with \(\langle QZ\rangle=0\). Artificially using each normalised branch's gap \(q\log3\) at extent \(\pi/(2\log3)\) would instead give \(\langle QZ\rangle=-1/2\). The discrepancy comes from changing the native generator, not from conditioning the actual record law.

Agreement under an uninterrupted response is a statement about a specified class of continuations. If a change of boundary discards correlations, the successor test has to include that change.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-4.9}\textcolor{accent}{\textbf{Proposition 4.9 (Retained-state covariance obstruction).}} Let \(q=\bigoplus_zr_z\) be the retained block density. Suppose \(K(q)\in\mathcal A\) is selected using only \(q\), the protected labelled decomposition and scalar data, and is covariant under every block unitary \(U=\bigoplus_zU_z\). Then \([K(q),q]=0\). Every such selected native act is stationary on the retained state.

\emph{Proof.} Every \(U_s=e^{isq}\) belongs to \(\mathcal A\), fixes \(q\) and the protected decomposition. Covariance yields \(K(q)=U_sK(q)U_s^*\) for all \(s\). Differentiation gives the commutator identity. Unitaries within each block eigenspace give the stronger statement that \(K(q)\) is scalar on that eigenspace, including zero eigenspaces. A covariantly selected family's actual native slope satisfies the same covariance, so its conjugation fixes \(q\). \(\square\)

This is visible stationarity. Different sector phases can still change omitted ambient coherences, inaccessible within the maintained algebra. An additional noncommuting relation, coupling orientation or controller-action specification can break the stabiliser, but merely adjoining an unoriented controller state does not do so.~\textcolor{accent}{\mbox{\cite[Theorem 6.3]{bib-1}}} and \cite[Construction 6.9]{bib-1} show that active, covariantly constructed alternatives can still disagree once such relations are available. Maintenance provides a rigorous compatibility class and an adequate state for common-policy prediction; it does not determine the occurring policy.

\clearpage

\roomfor{146pt}
\addtocontents{toc}{\protect\newpage\protect\section*{Contents continued}}
\setlength{\parskip}{5pt plus 1pt minus 1pt}
\section{5. Protection, escape and stable sectors}\label{protection-escape-and-stable-sectors}

We now give a candidate identity by a projection. The first task is to bound the loss of its weight. The second is to find every projection that the specified encounters protect. We then ask whether a sector preferred by a cost comparison has to be protected.

\roomfor{100pt}
\subsection{5.1 Escape in a single native segment}\label{escape-in-a-single-native-segment}

The organisation of a state or response does not by itself establish persistence. A composite can retain a specified support while changing other readings, leave that support without factorising, or return to it after an excursion. These distinctions can be tested within the same native action and cost account.

Here a fixed projection specifies a support reading. It is a comparison variable, not a physical spatial boundary or a universal definition of binding. A class of protecting families remains a conditional hypothesis unless existing relations entail its restriction. The results calculate retention and escape without selecting which permitted act occurs.

Work on \(M_d(\mathbb C)\) with a density \(\rho\), a fixed projection \(P\), and \(Q=I-P\). The two-outcome reader is \(\{P,Q\}\). When \(0<P<I\), its abelian algebra is available through the A1 distinction \(2P-I\). The statement that this reader is fixed does not assert that a measurement is repeatedly performed.

Assume initially \(\rho=P\rho P\), and write \(R=\operatorname{supp}\rho\le P\). Select any A1 family \(S\), compute its exact own slope \(K=K_S(\rho)=\log_+\rho_S\), and use its native action

\[
\rho_t=U_t\rho U_t^*,\qquad U_t=e^{itK}.
\]

By \cite[Proposition 1.25]{bib-1}, this family's recomputed native solution has constant own density and slope. All the following fixed-\(K\) calculations therefore apply to this native segment without introducing another Hamiltonian. The zero extension makes \(K\) a finite Hermitian matrix at every fixed finite configuration, including singular own densities.

Define the escape probability of the fixed reader by

\[
\ell_P(t)=\operatorname{Tr}(Q\rho_t).
\]

This is a counterfactual or terminal reading of that state, rather than a claim that an escape event has occurred in a continuously monitored history.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.1}\textcolor{accent}{\textbf{Theorem 5.1 (Exact leakage and faithful-support protection).}} For every real \(t\),

\[
\ell_P(t)=\|QU_t\rho^{1/2}\|_{\rm HS}^2,
\qquad
\ell_P(t)=0\ \Longleftrightarrow\ U_tR\mathcal H\subseteq P\mathcal H.
\tag{5.1}\label{eq-5.1}
\]

Its short-extent expansion is

\[
\ell_P(t)
=t^2\|QK\rho^{1/2}\|_{\rm HS}^2+O(|t|^3).
\tag{5.2}\label{eq-5.2}
\]

If \(R=P\), the following conditions are equivalent:

\begin{enumerate}
\tightlist
\item
  The coefficient in \hyperref[eq-5.2]{(5.2)} is zero.
\item
  \(QKP=0\).
\item
  \([K,P]=0\).
\item
  The whole \(P\)-sector is invariant under every \(U_t\).
\item
  This preparation has \(\ell_P(t)=0\) for every \(t\).
\end{enumerate}

In particular, a nonzero coupling block gives positive escape probability at every sufficiently small nonzero extent for a state faithful on \(P\).

\emph{Proof.} The support identity~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-1}}} applied to the evolved density and \(Q\) gives the squared norm and the exact support condition in \hyperref[eq-5.1]{(5.1)}. Since \(Q\rho^{1/2}=0\), expansion of the exponential gives

\[
QU_t\rho^{1/2}
=itQK\rho^{1/2}-\frac{t^2}{2}QK^2\rho^{1/2}+O(|t|^3).
\]

Squaring the Hilbert--Schmidt norm proves \hyperref[eq-5.2]{(5.2)}. If \(\rho\) is faithful on \(P\), its supported square root is invertible there, so \(QK\rho^{1/2}=0\) is equivalent to \(QKP=0\). Hermiticity then also gives \(PKQ=0\), hence commutation with \(P\). Commutation implies invariance by exponentiation and therefore retention of every state supported in \(P\). Conversely, all-time retention of this preparation makes its quadratic coefficient zero. If that coefficient is positive, division by \(t^2\) and the limit at zero prove the last assertion. \(\square\)

The first derivative of leakage is always zero at a supported preparation. Its vanishing therefore does not diagnose protection. Even the quadratic test is sufficient only with the stated full-support hypothesis. A full return at one nonzero extent likewise does not establish protection between endpoints.

The edge cases are explicit. If \(P=I\), then \(Q=0\) and all leakage vanishes. No normalised density can initially be supported on \(P=0\); a zero-weight conditional branch is not a normalised preparation to which these statements are applied. A scalar or zero native slope is permitted and gives a stationary segment.

\textbf{How large can the leakage be?} Large internal slope differences do not by themselves imply escape. The block coupling the sector to its complement is the relevant quantity.

The subspace speed limit of Albeverio and Motovilov~\textcolor{accent}{\mbox{\cite{bib-23}}} bounds the angle through which a subspace can move by the norm of the crossing block times the elapsed parameter. The squared sine bound below gives the corresponding leakage estimate for densities supported in that subspace.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.2}\textcolor{accent}{\textbf{Theorem 5.2 (Crossing-block bound).}} Put

\[
\gamma_P(K)=\|QKP\|_{\rm op}.
\]

For every initially supported density,

\[
\ell_P(t)\le
\sin^2\!\left(\min\{\gamma_P(K)|t|,\pi/2\}\right).
\tag{5.3}\label{eq-5.3}
\]

Consequently, attaining an escape probability at least \(\varepsilon\in(0,1]\) under this fixed segment requires

\[
|t|\ge \frac{\arcsin\sqrt\varepsilon}{\gamma_P(K)}
\]

when \(\gamma_P(K)>0\). If \(\gamma_P(K)=0\), positive escape is impossible. The bound is unchanged by adding a scalar to \(K\).

\emph{Proof.} Work directly with the Hilbert--Schmidt matrices \(a_t=PU_t\rho^{1/2}\), \(b_t=QU_t\rho^{1/2}\). Their squared norms are \(1-\ell\) and \(\ell\), respectively. In \(\dot b_t=iQKP\,a_t+iQKQ\,b_t\), the pairing \(\langle b_t,iQKQb_t\rangle_{\rm HS}\) is purely imaginary, so it contributes zero to the derivative of \(\|b_t\|_{\rm HS}^2\). The Hilbert--Schmidt Cauchy--Schwarz inequality therefore gives

\[
|\dot\ell|
\le2\|QKP\|\,\|a_t\|_{\rm HS}\,\|b_t\|_{\rm HS}
=2\gamma_P(K)\sqrt{\ell(1-\ell)}.
\]

Where \(0<\ell<1\), this says

\[
\left|\frac{d}{dt}\arcsin\sqrt\ell\right|\le\gamma_P(K).
\]

Integrate on the open intervals between boundary values and pass to their endpoints by continuity. Starting at \(\ell(0)=0\), the angle cannot exceed \(\gamma_P(K)|t|\) before \(\pi/2\); after that, the probability bound is the trivial upper bound one. This proves \hyperref[eq-5.3]{(5.3)}, and inversion gives the necessary extent. Scalar shifts have no crossing block. \(\square\)

This is a bound for one established native family in its current state. It is not a universal physical lifetime, a gap of an energy Hamiltonian, or a rule maximising protection. For a pure state with \(P=R\), its quadratic coefficient equals \(\operatorname{Var}_\rho K\), whereas the bound uses the crossing norm for the fixed sector.~\textcolor{accent}{\mbox{\cite[Theorem 5.6]{bib-1}}} and~\textcolor{accent}{\mbox{\cite[Theorem 5.7]{bib-1}}} address the different optimisation over all native families and finite words.

\roomfor{100pt}
\subsection{5.2 Delayed escape and protection over histories}\label{delayed-escape-and-protection-over-histories}

If the preparation occupies only part of \(P\), the first coupling can remain inside \(P\), followed by an eventual outward coupling. A positive answer to the one-step quadratic test then says too little.

Finite support iteration also computes reachability in concurrent quantum programs~\textcolor{accent}{\mbox{\cite{bib-24}}} and quantum Markov chains~\textcolor{accent}{\mbox{\cite{bib-25}}}. We use that finite-dimensional span argument for fixed operators. The first nonvanishing escape coefficient and the case in which the operators are recomputed require separate arguments.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.3}\textcolor{accent}{\textbf{Theorem 5.3 (Finite test and first escape order).}} Define

\[
\mathcal K_K(R)=
\operatorname{span}\{K^nv:v\in R\mathcal H,\ 0\le n\le d-1\}.
\]

The following are equivalent:

\begin{enumerate}
\tightlist
\item
  \(\ell_P(t)=0\) for every \(t\).
\item
  \(\ell_P(t)=0\) throughout some interval of positive length.
\item
  \(QK^nR=0\) for \(0\le n\le d-1\).
\item
  \(\mathcal K_K(R)\subseteq P\mathcal H\).
\end{enumerate}

If retention fails, let \(m\) be the smallest integer with \(QK^m\rho^{1/2}\ne0\). Then \(1\le m\le d-1\), and

\[
\ell_P(t)=
\frac{t^{2m}}{(m!)^2}
\|QK^m\rho^{1/2}\|_{\rm HS}^2
+O(|t|^{2m+1}).
\tag{5.4}\label{eq-5.4}
\]

\emph{Proof.} All-time retention implies that every matrix entry of the entire function \(QU_t\rho^{1/2}\) vanishes, hence all its derivatives at zero vanish. Vanishing on an interval also suffices by analyticity; the nonnegative norm identity \hyperref[eq-5.1]{(5.1)} identifies this with zero leakage. The range of \(\rho^{1/2}\) is \(R\mathcal H\), so derivatives vanish exactly when \(QK^nR=0\).

The characteristic polynomial of \(K\) expresses \(K^d\) as a linear combination of lower powers. Multiplying the identity by further powers shows inductively that every \(K^n\), \(n\ge d\), lies in the span of \(I,K,\ldots,K^{d-1}\). The finite criterion therefore implies all derivative conditions and all-time retention by the exponential series. It is exactly the displayed subspace condition. If retention fails, a first nonzero derivative occurs by degree \(d-1\), with degree zero excluded by initial support. The first nonzero term of \(QU_t\rho^{1/2}\) is \((it)^mQK^m\rho^{1/2}/m!\). Squaring gives \hyperref[eq-5.4]{(5.4)}. \(\square\)

\textbf{Native delayed-escape witness.} On \(M_3\), take the diagonal maximal abelian family, probabilities

\[
(p_1,p_2,p_3)=\left(\frac12,\frac13,\frac16\right),
\qquad
\psi=\sum_i\sqrt{p_i}\,e_i,
\qquad K=\operatorname{diag}(\log p_i).
\]

This is the exact own-log slope in the pure state \(\rho=|\psi\rangle\langle\psi|\). Let the fixed reader \(P\) project onto \(\operatorname{span}\{\psi,K\psi\}\), which has dimension two. Then \(QK\psi=0\), so the quadratic coefficient is zero. The three vectors \(\psi,K\psi,K^2\psi\) are linearly independent: in the chosen basis their determinant is a nonzero product of \(\sqrt{p_1p_2p_3}\) and the Vandermonde determinant of the three distinct logarithms. Thus \(QK^2\psi\ne0\), and

\[
\ell_P(t)=\frac{t^4}{4}\|QK^2\psi\|^2+O(|t|^5)>0
\]

for sufficiently small nonzero \(t\).

The coefficient is explicit. Put \(\mu_j=\sum_i p_i(\log p_i)^j\), with \(\mu_0=1\). Projection onto \(\psi,K\psi\) gives

\[
\|QK^2\psi\|^2
=\frac{\det(\mu_{a+b})_{a,b=0}^2}{\mu_2-\mu_1^2}
=\frac{p_1p_2p_3
\prod_{i<j}(\log p_i-\log p_j)^2}
{\operatorname{Var}_p(\log p)}>0.
\]

The first equality is the Gram determinant formula, obtained by orthogonally removing the first two vectors from the third. The second is the squared Vandermonde determinant. The reader \(P\) stays fixed; it is not enlarged to follow the evolving vector.

\textbf{The protected subspace.} First consider fixed Hermitian matrices \(K_1,\ldots,K_m\), held fixed in every compared word. This applies to replay of an established transaction list; it applies to recomputed native words only when their slopes really remain these matrices.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.4}\textcolor{accent}{\textbf{Theorem 5.4 (Word protection).}} Starting with \(R=\operatorname{supp}\rho\), recursively set

\[
V_0=R\mathcal H,\qquad
V_{n+1}=V_n+\sum_jK_jV_n.
\]

The recursion stabilises by \(n=d-\operatorname{rank}R\). Its limit \(V_\infty\) is the least common invariant subspace containing \(R\mathcal H\). Every finite word of the one-parameter groups, including every intermediate point, retains this preparation inside \(P\) exactly when

\[
V_\infty\subseteq P\mathcal H.
\]

Equivalently, start with \(W_0=P\mathcal H\) and descend by

\[
W_{n+1}=W_n\cap\bigcap_jK_j^{-1}(W_n).
\]

This stabilises by \(n=\operatorname{rank}P\), at the greatest common invariant subspace \(W_\infty\) contained in \(P\mathcal H\). Protection of \(\rho\) is equivalent to \(R\mathcal H\subseteq W_\infty\). The projection onto \(W_\infty\) is the greatest projection below \(P\) commuting with every \(K_j\).

\emph{Proof.} The increasing recursion spans all generator monomials of length at most \(n\) applied to \(R\mathcal H\). If one step adds no dimension, the subspace is already invariant and all later steps agree. Otherwise each step increases dimension by at least one, proving the bound. Any common invariant subspace containing \(R\mathcal H\) contains every recursion term, proving minimality.

If \(V_\infty\subseteq P\mathcal H\), each exponential preserves it by its convergent power series, so every word retains the initial support. Conversely, if every word retains support, then \(Qe^{it_\ell K_{j_\ell}}\cdots e^{it_1K_{j_1}}R=0\) for all real parameters. Repeated differentiation at zero gives zero on every generator monomial. Thus \(V_\infty\subseteq P\mathcal H\).

The descending recursion characterises vectors whose generator images of all lengths up to \(n\) remain in \(P\mathcal H\). As above, equality at one step means stability; every strict step loses at least one dimension. Its limit is invariant, and every invariant subspace inside \(P\) lies in each term by induction. This proves maximality and the equivalence with the increasing criterion. An invariant subspace of a Hermitian operator is reducing: its orthogonal complement is invariant by the inner-product identity. Hence its projection commutes with all the \(K_j\). Conversely, any commuting projection below \(P\) defines such an invariant subspace. \(\square\)

The theorem gives an exact finite algorithm for a fixed list. It does not infer that list from a state or turn its common protected subspace into the actual composite identity. In particular, \([K_j,P]=0\) for every \(j\) protects the whole sector, while \(R\subsetneq P\) can occupy a smaller protected part even when \(P\) itself is not invariant.

\textbf{When the generator changes after an act.} For a realised native word, put

\[
\rho_j=e^{it_jK_j}\rho_{j-1}e^{-it_jK_j},
\qquad
K_j=K_{S_j}(\rho_{j-1}),
\qquad R_j=\operatorname{supp}\rho_j.
\]

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.5}\textcolor{accent}{\textbf{Proposition 5.5 (Retention along a recomputed native word).}} The word has exact continuous retention in \(P\) precisely when the initial state is supported there and, for every segment with \(t_j\ne0\),

\[
QK_j^nR_{j-1}=0,\qquad 0\le n\le d-1.
\tag{5.5}\label{eq-5.5}
\]

For a state initially faithful on \(P\), exact retention keeps that same support; then \hyperref[eq-5.5]{(5.5)} reduces to \([K_j,P]=0\) at the actual prefix of each nonzero segment.

\emph{Proof.} Theorem \hyperref[res-5.3]{5.3} applies at each actual starting state, and vanishing on the entire nonzero segment is vanishing on a nonempty interval. The criterion is checked successively using the recomputed own densities. A unitary preserves rank; if its image remains in \(P\) and its initial support is all of \(P\), that image support is again \(P\). Theorem \hyperref[res-5.1]{5.1} then gives the commutator criterion at the starting prefix of each nonzero segment. \(\square\)

Checking only sampled endpoints is weaker. An endpoint return does not establish preservation throughout the segment; continuous retention requires the criterion just proved. Installing intermediate measurements changes the protocol and can also change later native slopes.

For a fixed family list \(\{S_j\}\), a useful uniform statement has an exact scope. Its entire state face

\[
\mathscr F(P)=\{\sigma\ge0:\operatorname{Tr}\sigma=1,\quad
\operatorname{supp}\sigma\le P\}
\]

is preserved by every recomputed native word exactly when

\[
QK_{S_j}(\sigma)^n\operatorname{supp}\sigma=0
\quad\text{for every }\sigma\in\mathscr F(P),\ j,\quad
0\le n\le d-1.
\]

Necessity follows by considering one segment from each state; sufficiency follows by induction over words using Theorem \hyperref[res-5.3]{5.3}. Strong commutation \([K_{S_j}(\sigma),P]=0\) throughout this face is sufficient, and is necessary at every faithful-on-\(P\) state if the whole face is preserved. This does not require differentiating across changing own supports.

These are quantified criteria, not an assertion that all allowed families satisfy them. Nor may the fixed-generator recursion Theorem \hyperref[res-5.4]{5.4} be applied after freezing initial slopes that would change under another family.~\textcolor{accent}{\mbox{\cite[Theorem 6.7]{bib-1}}} proves one exact exception: mutually commuting family algebras keep every other's own density fixed, including singular supports. Their recomputed words are therefore governed by their initial fixed slopes, and Theorem \hyperref[res-5.4]{5.4} applies. The \(Y/Z\) qubit example in~\textcolor{accent}{\mbox{\cite[Theorem 6.7]{bib-1}}} demonstrates why initial slope commutation alone is insufficient.

\roomfor{100pt}
\subsection{5.3 Formation and release by native acts}\label{formation-and-release-by-native-acts}

The crossing-block estimate is sharp for the native construction of \cite[Definition 1.24]{bib-1}. The construction also separates opening a chosen exchange sector from destroying correlations.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.6}\textcolor{accent}{\textbf{Construction 5.6 (Balanced native MASA transfer).}} Let \(d\ge3\) and let \(s,t\) be orthogonal unit vectors in the fixed stage. Put

\[
e_\pm=\frac{s\pm t}{\sqrt2}.
\]

To realise~\textcolor{accent}{\mbox{\cite[Lemma 5.5]{bib-1}}} at \(q=1/2\), take an orthonormal basis \(v_0=e_-,v_1,\ldots,v_{d-2}\) of \(e_+^\perp\). Set \(m=d-1\) and use its Fourier basis

\[
f_j=\frac1{\sqrt m}\sum_{k=0}^{m-1}e^{2\pi i jk/m}v_k,
\qquad 0\le j<m.
\]

The rank-one projections of \(e_+,f_0,\ldots,f_{m-1}\) generate a maximal abelian subalgebra (MASA). Its own weights in either \(s\) or \(t\) are

\[
\frac12,\quad\underbrace{\frac1{2(d-1)},\ldots,
\frac1{2(d-1)}}_{d-1\text{ entries}}.
\]

Its exact slope is

\[
K=-\log(2(d-1))I+\log(d-1)|e_+\rangle\langle e_+|.
\tag{5.6}\label{eq-5.6}
\]

The intrinsic path from \(s\), up to scalar phase, is

\[
\psi_\tau=\cos\theta\,s+i\sin\theta\,t,
\qquad
\theta=\frac{\tau\log(d-1)}2.
\tag{5.7}\label{eq-5.7}
\]

\Needspace{5\baselineskip}

For the initial ray the escape probability and crossing norm are

\[
P=|s\rangle\langle s|,\qquad
\ell_P(\tau)=\sin^2\theta,\qquad
\gamma_P(K)=\frac{\log(d-1)}2.
\]

It saturates Theorem \hyperref[res-5.2]{5.2} until \(|\theta|=\pi/2\). At the positive extent \(\pi/\log(d-1)\), the act transfers \(s\) to \(t\); the same native family and extent transfer \(t\) to \(s\).

\emph{Proof.} Orthogonality of the Fourier columns follows by summing the \(m\)-th roots of unity. Each \(f_j\) has \(e_-\) coefficient \(1/\sqrt m\). Since \(s=(e_++e_-)/\sqrt2\) and \(t=(e_+-e_-)/\sqrt2\), the squared overlaps with every \(f_j\) are \(1/(2m)\) for both endpoints. Taking the logarithms of the weights gives \hyperref[eq-5.6]{(5.6)}. On \(\operatorname{span}\{s,t\}\), the rank-one projection onto \(e_+\) is one half of the sum of the identity and the off-diagonal swap. Exponentiation gives \hyperref[eq-5.7]{(5.7)}, and the block norm and exact leakage follow. At \(\theta=\pi/2\) the vector is \(it\) up to a scalar phase. Starting from \(t\) gives \(is\) up to the same phase. \(\square\)

The gap \(\log(d-1)\) comes from resolving the complementary weight into \(d-1\) equal parts. The binary algebra generated by \(|e_+\rangle\langle e_+|\) alone gives weights \(1/2,1/2\) and a scalar slope. For \(d=2\) this construction is already binary and inactive.

Together with~\textcolor{accent}{\mbox{\cite[Theorem 5.1]{bib-1}}}, this sharpens the pure-state segment count: every pair of distinct pure states on \(M_d\), \(d\ge3\), is joined by one native act. On \(M_2\), orthogonal pure endpoints require at least two acts, and~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}} supplies two. Indeed the only proper nontrivial unital family algebras in \(M_2\) are binary abelian algebras; the full-stage family and scalar family are inactive. An active binary family's pure-state survival is

\[
\left|p e^{it\log p}+(1-p)e^{it\log(1-p)}\right|^2
\ge(2p-1)^2>0,
\]

since activity requires \(0<p<1\), \(p\ne1/2\). The endpoint cases and \(p=1/2\) are stationary. Thus no single qubit act reaches an orthogonal ray. This is a possibility-count refinement, not a designation of which act occurs.

For two binary constituents take \(d=4\) and use the negative exchange eigenvector \(s\) of \cite[Definition 4.8]{bib-1},

\[
s=\frac{|01\rangle-|10\rangle}{\sqrt2},\qquad t=|00\rangle,
\qquad v_1=\frac{|01\rangle+|10\rangle}{\sqrt2},\quad v_2=|11\rangle.
\]

With \(\omega=e^{2\pi i/3}\) the three vectors accompanying \(e_+\) are

\[
f_j=(e_-+\omega^j v_1+\omega^{2j}v_2)/\sqrt3,
\qquad j=0,1,2.
\]

The unmixed basis would give weights \(1/2,1/2,0,0\) and leave the singlet ray fixed. The Fourier basis gives \(1/2,1/6,1/6,1/6\) and gap \(\log3\). The act reaches \(|00\rangle\) at extent \(\pi/\log3\). Its reverse is a native formation witness. The normalised original exchange has expectation

\[
-\cos^2\theta+\sin^2\theta=-\cos(2\theta).
\]

The exchange operator stays fixed as the state leaves its negative eigenspace. The global pure-state cost remains \(2\log2\), while the marginal and correlation terms obey the cut identity in~\textcolor{accent}{\mbox{\cite[Theorem 1.23]{bib-1}}}. At extent \(2\pi/\log3\), the state returns to the singlet. Its terminal survival probability is then one despite complete escape at the intermediate extent.

To see why sector opening alone is weaker than factorisation, use instead the orthogonal target

\[
t'=\frac{|01\rangle+|10\rangle}{\sqrt2}
\]

in the same general construction. The endpoint has zero overlap with the singlet sector, yet its marginals remain blank and its mutual information is still \(2\log2\). Thus a complete loss of that fixed sector can preserve maximal bipartite correlation. Conversely, a unitary acting nontrivially within a larger protected sector can change other identity readings while giving \(\ell_P=0\). A support test certifies its stated property, not every property of a node.

Both examples are possible native acts, rather than laws selecting formation or release. They use the finite stage of A1, the own densities determined by the state and intrinsic trace in \cite[Definition 1.2]{bib-1} and~\textcolor{accent}{\mbox{\cite[Theorem 1.3]{bib-1}}}, and the supported logarithmic slope of \cite[Definition 1.24]{bib-1}, without an added coupling coefficient.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.7}\textcolor{accent}{\textbf{Corollary 5.7 (Rank criterion and unrestricted escape range).}} Let \(\rho\) be any density of rank \(r\), and let \(P\) have rank \(p\). Some finite native word ends with support contained in \(P\) exactly when

\[
r\le p.
\]

An endpoint with support exactly \(P\) exists precisely when \(r=p\). For \(1\le p<d\), if the initial state is already supported in \(P\), its attainable escape probabilities over all finite native words are exactly

\[
\left[0,\ \sum_{i=1}^{d-p}\lambda_i\right],
\]

where \(\lambda_1\ge\cdots\ge\lambda_d\) are its global eigenvalues. Complete escape is possible exactly when \(r\le d-p\). Every proper sector containing a normalised state admits some positive escape. No such sector is universally protected against all native words formed from the A1 family class.

\emph{Proof.} Unitary conjugation preserves rank, so support contained in \(P\) requires \(r\le p\). If this holds, a unitary can move an orthonormal basis of the occupied support into \(P\mathcal H\).~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}} realises the resulting isospectral endpoint by a finite native word, proving sufficiency. Rank preservation gives the exact-support assertion by the same argument. For escape, apply the sharp projection range~\textcolor{accent}{\mbox{\cite[Theorem 5.4]{bib-1}}} to \(Q\), of rank \(d-p\). Since the initial support is in \(P\), its spectrum has at least \(d-p\) zero entries, so the lower bound is zero. The upper bound is the sum of the largest \(d-p\) weights and all intermediate values occur. That sum is one exactly when \(r\le d-p\), and is positive whenever \(d-p\ge1\). \(\square\)

The pure-state case on a full matrix stage is especially broad: every nonzero target sector can be reached, and every proper initially occupied sector can be completely exited. This proves possibility, not a probability distribution on endpoints, a preferred time, or an actual successor. A full-stage native act is also stationary, so the same present condition admits retention. The point of the exact criteria is to identify which protection and escape statements a configuration really supports, rather than to adopt one continuation by naming it binding or unbinding.

\roomfor{100pt}
\subsection{5.4 Stable sectors for a family of encounters}\label{stable-sectors-for-a-family-of-encounters}

A particle description needs a test of identity. A system can change its position in a register, or exchange a mark with another system, while all tests of a particular identity continue to pass. If the identity sector splits into two smaller sectors that always pass their own tests, we have grouped two possibilities together. Here we determine how far this division can go for an explicit class of acts.

On a full finite matrix stage let \(\mathcal G\) be a collection of binary distinctions \(g=g^*=g^{-1}\), acting by~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} with the current state. A nonzero projection \(P\) is stable for a menu if every input supported in \(P\) remains there throughout every permitted word. Call such a sector \textbf{elementary for that menu} if no proper nonzero subprojection is stable for the same menu. This is minimality under continuation. Factorisation over constituents is the different question of Theorem \hyperref[res-4.1]{4.1}.

There is a subtlety in this definition. A possible coupling can be silent on every state in a sector. We therefore distinguish the bare menu from one that also permits the following test. Supply an independent two-valued register with probabilities \(3/4,1/4\). In the two alternatives use the single distinction

\[
 \widehat g=I\otimes |0\rangle\langle0|+g\otimes |1\rangle\langle1|.
\]

Compute its slope on the joint state and test \(P\otimes I\). Keep the register in the account. A new test may use a fresh register. We call this the enlarged menu. In particular we have specified how to test a coupling whose mean might vanish in isolation.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.8}\textcolor{accent}{\textbf{Theorem 5.8 (Stable sectors of binary encounters).}} For the bare menu stability holds exactly when, for each \(g\),

\[
 [P,g]=0\qquad\text{or}\qquad PgP=0 .
\]

For the enlarged menu it holds exactly when \(P\) commutes with every \(g\). Write \(\mathcal A\) for the unital algebra they generate. In a block presentation

\[
 \mathcal H=\bigoplus_\lambda U_\lambda\otimes V_\lambda,\qquad
 \mathcal A=\bigoplus_\lambda \operatorname{End}(U_\lambda)\otimes I_{V_\lambda},
\]

the elementary sectors of the enlarged menu are precisely \(U_\lambda\otimes\ell\) for lines \(\ell\subset V_\lambda\). The block label \(\lambda\) is independent of a choice of basis in the multiplicity space.

\emph{Proof.} Put \(J=(I-P)gP\). For a state \(\rho\) supported in \(P\) let \(s=\operatorname{Tr}(\rho g)\). When \(|s|<1\) the leakage in~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} is

\[
 \sin^2(t\Delta(s)/2)\operatorname{Tr}(\rho J^*J).
\]

This is Theorem \hyperref[res-5.1]{5.1} applied to the actual slope. If \(J=0\) then \(P\) reduces \(g\). If \(PgP=0\) then \(s=0\) and the act is stationary. Conversely if both \(J\) and \(PgP\) are nonzero, choose a state faithful on \(P\) with nonzero mean. Such a state is obtained by mixing a vector of nonzero mean with a sufficiently small faithful part. A sharp mean would place all of \(P\) in one eigenspace, contrary to \(J\ne0\). The leakage is positive at some extent.

For the enlarged test the mean is \((3+s)/4\) and the crossing weight is \(\operatorname{Tr}(\rho J^*J)/4\). A faithful input on \(P\) with \(J\ne0\) has \(s<1\). The new mean is strictly between zero and one. Conversely commutation survives tensoring with identities, adjoining the registers and recomputing the slopes, even with old registers present. Induction gives the word assertion. In the displayed decomposition the commuting projections are the sums of \(I_{U_\lambda}\otimes P_\lambda\). Their minimal nonzero members have a single rank-one \(P_\lambda\). \(\square\)

For \(g=X\) on a binary stage the line \(|0\rangle\) is stable in the bare menu. The enlarged test gives a mean of \(3/4\) and a maximum escape probability of \(1/4\). A computation on the bare line alone would have mistaken a vanishing slope for protection against the coupling.

A block with \(\dim V_\lambda>1\) contains many choices of elementary copy. Every test in \(\mathcal A\) gives the same statistics on \(\rho_U\otimes|\ell\rangle\langle\ell|\) for all unit vectors \(\ell\) in that copy space. Resolving the copies requires additional readings. Conversely, the central block projections belong to \(\mathcal A\). Whether a particular reader has them is a question about the actual tests of~\textcolor{accent}{\mbox{\cite[Theorem 1.5]{bib-2}}}. A stable label, a chosen copy and an observable label can therefore differ.

\roomfor{100pt}
\subsection{5.5 Selecting a sector by output cost}\label{selecting-a-sector-by-output-cost}

The stability test in Theorem \hyperref[res-5.8]{5.8} asks whether every permitted encounter keeps the state in a given sector. Consider a different experiment. Fix one of the tracial symmetric responses of Chapter 2, run it for a specified extent \(t>0\) and compare all pure inputs. Which inputs leave the least reference cost at the output?

For this comparison, say that the response \textbf{selects} \(P\) when the minimisers are exactly the unit vectors in \(\operatorname{ran}P\), up to phase. Equivalently, these inputs maximise the output entropy. We supply the candidate projection and construct the response. We can then test separately whether the selected sector is protected and whether the available records identify it.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.9}\textcolor{accent}{\textbf{Theorem 5.9 (A finite sector selector).}} Let \(P\) be a nonzero proper projection in dimension \(D\), \(Q=I-P\), \(r=\operatorname{rank}P\) and \(s=\operatorname{rank}Q\ge2\). For \(\gamma>0\) define

\[
L_P(X)=\gamma\left[\operatorname{Tr}(X)P+
\operatorname{Tr}(PX)Q-\tfrac12\{DP+rQ,X\}\right].
\tag{5.8}\label{eq-5.8}
\]

It is a primitive tracial symmetric generator. For every finite \(t>0\), the pure inputs minimising \(c_D(e^{tL_P}|\psi\rangle\langle\psi|)\) are precisely the rays in \(\operatorname{ran}P\).

\emph{Proof.} Choose temporary bases \(z_i,w_j\) of the two sectors. Hermitian cross jumps \((|z_i\rangle\langle w_j|+|w_j\rangle\langle z_i|)/\sqrt2\) and their imaginary counterparts, together with a full orthonormal Hermitian basis in \(PM_DP\), all at coefficient \(\gamma\), sum to \hyperref[eq-5.8]{(5.8)}. The cross jumps have scalar common commutant, proving primitivity by \hyperref[eq-2.1]{(2.1)}. In particular the stationary state is \(I/D\). In the equation for \(\sigma_t=e^{tL_P}\sigma\), the \(P\) block satisfies \(\dot\sigma_{PP}=\gamma(P-D\sigma_{PP})\). The traceless part of the \(Q\) block decays at rate \(r\gamma\), and the cross block at rate \((D+r)\gamma/2\). Trace preservation determines the scalar part of the \(Q\) block.

Put \(y=e^{-D\gamma t},\ x=e^{-r\gamma t},\ a=(1-y)/D\) and \(q=\operatorname{Tr}(Q\sigma)\). The complete coherent solution is

\[
P\sigma_tP=aP+yP\sigma P,\quad
Q\sigma_tQ=aQ+xQ\sigma Q-\frac{q(x-y)}sQ,\quad
P\sigma_tQ=\sqrt{xy}P\sigma Q.
\]

For a target pure input the spectrum is \(\mu=(a+y,a,\ldots,a)\). Write a general pure input as \(\sqrt{1-q}z+\sqrt q\,w\) for unit vectors in the two sectors. Besides \(r-1\) eigenvalues \(a\) and \(s-1\) eigenvalues \(a-q(x-y)/s\), its spectrum comes from \(aI_2+B\), where

\[
B=\begin{pmatrix}
(1-q)y&\sqrt{q(1-q)xy}\\
\sqrt{q(1-q)xy}&q[(1-1/s)x+y/s]
\end{pmatrix}.
\]

Its determinant is \(-q(1-q)y(x-y)/s\le0\) and its trace is \(y+q(1-1/s)(x-y)\). Thus for \(q>0\) its largest eigenvalue exceeds \(y\) by at least \(q(1-1/s)(x-y)\). If \(\lambda\) is the sorted full output spectrum, expanding relative entropy gives

\[
c_D(\lambda)-c_D(\mu)
=D_{\rm cl}(\lambda\Vert\mu)
+(\lambda_1-a-y)\log\frac{a+y}{a}
\ge q(1-1/s)(x-y)\log\frac{a+y}{a}>0
\]

for \(q>0\). All \(q=0\) inputs have the same spectrum, proving the claim. \(\square\)

\textbf{Which input stays in the sector most often?} For every initial density \(\sigma\) the same solution gives

\[
\operatorname{Tr}(Q\sigma_t)=\frac{s}{D}(1-e^{-D\gamma t})+e^{-D\gamma t}\operatorname{Tr}(Q\sigma).
\]

The least escape probability occurs precisely for inputs supported in \(P\). It is strictly positive at every positive extent. Even the best prepared input can therefore leave the sector. The effect for failure is \(\tfrac{s}{D}(1-e^{-D\gamma t})I+e^{-D\gamma t}Q\). Its kernel is zero. Section \hyperref[when-does-a-record-certify-protection]{8.1} extends this test to a recorded history.

For example, take \(N\) ordered slots with \(d\) letters each, \(D=d^N\), and let \(P_{\rm ZD}\) project onto words with all letters distinct. For \(2\le N\le d\) the complement contains at least the \(d\) constant words. Theorem \hyperref[res-5.9]{5.9} selects the entire distinct-letter subspace, including superpositions of its words. This gives a response for a prescribed target. A derivation of the target itself would have to explain why the encounters have this form.

\textbf{Which rates select the whole sector?} Keep the split \(P+Q=I\) and allow the rates to vary. Require the generator to commute with conjugation by every block unitary \(U_P\oplus U_Q\). This symmetry treats different directions within a block alike. It is an assumption on the response. A list of labels for a basis alone would not give it.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.10}\textcolor{accent}{\textbf{Theorem 5.10 (Exact four-coefficient region).}} For ranks \(r,s\ge2\), the tracial symmetric generators covariant under every \(U_P\oplus U_Q\) have four nonnegative GKS coefficients. They are \(\alpha\) on the traceless \(P\)-block, \(\delta\) on the traceless \(Q\)-block, \(\beta\) on the cross-block space and \(\zeta\) on

\[
A_0=\sqrt{\frac{s}{rD}}P-\sqrt{\frac{r}{sD}}Q.
\]

Write \(A,B,G,H\) for decay rates on traceless \(P\) matrices, traceless \(Q\) matrices, the block imbalance \(A_0\) and cross-block coherences, respectively. They satisfy

\[
A=r\alpha+s\beta,\quad B=s\delta+r\beta,\quad G=D\beta,
\quad H=\frac{D\beta+\alpha(r-1/r)+\delta(s-1/s)+\zeta D/(rs)}2.
\tag{5.9}\label{eq-5.9}
\]

On \(\alpha=\beta>0\), the pure-input minimising set is exactly \(\operatorname{ran}P\) at every finite positive extent if and only if \(\delta<\beta\) and \(H\le D\beta\).

\emph{Proof.} By uniqueness in Theorem \hyperref[res-2.2]{2.2} the real symmetric GKS matrix commutes with conjugation by every block unitary. The two traceless Hermitian blocks are irreducible under conjugation by their respective unitary groups, as in Theorem \hyperref[res-2.2]{2.2}. Each group acts trivially on the other block, so the two representations are inequivalent even when \(r=s\). The only traceless invariant line fixed pointwise is \(\mathbb R A_0\).

Identify a Hermitian cross block with its rectangular \(P\)--\(Q\) entry \(Z\). The action is \(Z\mapsto U_P ZU_Q^*\). A relative central phase rotates this whole space and fixes the block-diagonal part, excluding couplings between them. Independent diagonal phases multiply \(Z_{ij}\) by \(e^{i(\theta_i-\phi_j)}\). These characters are distinct even up to conjugation, so the form cannot couple different coordinate planes. On each real plane \(\mathbb C E_{ij}\) rotation invariance makes the form scalar. Independent row and column permutations act transitively on the planes, forcing one common scalar. Each traceless block likewise has a single coefficient since the eigenspaces of a commuting symmetric matrix are invariant. Positivity gives four nonnegative coefficients, and any such choice is invariant.

For the rates, use orthonormal Hermitian jump bases. A full basis on \(P\) satisfies \(\sum_i F_i X F_i=\operatorname{Tr}(PX)P\) and \(\sum_i F_i^2=rP\). Subtract the contribution of \(P/\sqrt r\) to obtain the traceless block. Interchanging \(P,Q\) gives the other block. The cross jumps send \(X\) in the positive term to \(\operatorname{Tr}(QX)P+\operatorname{Tr}(PX)Q\) and their squares sum to \(sP+rQ\). The two eigenvalues of \(A_0\) differ by \(\sqrt{D/(rs)}\). Substitution in \hyperref[eq-2.1]{(2.1)} gives \hyperref[eq-5.9]{(5.9)}.

On \(\alpha=\beta\) write \(y=e^{-D\beta t},\ v=e^{-Bt},\ w=e^{-Ht},\ c=(1-y)/D\). Target spectra are \(\mu=(c+y,c,\ldots)\). For complement mass \(q\) the exceptional two-dimensional correction is

\[
\begin{pmatrix}(1-q)y&\sqrt{q(1-q)}w\\
\sqrt{q(1-q)}w&q[(s-1)v+y]/s\end{pmatrix}.
\]

Put \(b=((s-1)v+y)/s\) and denote the displayed correction by \(K\). If \(\delta<\beta\) and \(H\le D\beta\), then \(v>y\) and \(w\ge y\). For \(q>0\),

\[
\det(yI-K)=q\bigl[y(y-qb)-(1-q)w^2\bigr]
\le q^2 y(y-b)<0.
\]

The larger eigenvalue exceeds \(y\), so the entropy comparison in Theorem \hyperref[res-5.9]{5.9} applies. For \(\delta=\beta\) a pure \(Q\) input ties. For \(\delta>\beta\) it has lower cost, since the exceptional \(Q\) weight is then spread more evenly within that block. At \(q=0\) the larger eigenvalue of the correction is \(y\). Differentiating its characteristic equation gives derivative \(w^2/y-y\). All other output eigenvalues start at \(c\), and their derivatives sum to the negative of this derivative by trace preservation. Thus the right cost derivative at \(q=0\) is

\[
\left(\frac{w^2}{y}-y\right)\log\frac{c+y}{c},
\]

which is negative when \(H>D\beta\). This proves necessity. \(\square\)

The process in Theorem \hyperref[res-5.9]{5.9} corresponds to \(\alpha=\beta=\gamma,\ \delta=0,\ \zeta=s\gamma/D\).

\roomfor{100pt}
\subsection{5.6 Which inputs can population histories identify?}\label{which-inputs-can-population-histories-identify}

Section \hyperref[maintenance-retained-blocks-and-future-motion]{4.4} gave two states with the same current records and different successors. Here we hold the input fixed and vary the process. Suppose every intervention pulls each diagonal effect back to a diagonal effect on every outcome branch. Even complete agreement on all finite histories of these interventions can leave the minimising inputs undetermined.

Channels with a fixed classical transition matrix can have different Choi entropies~\textcolor{accent}{\mbox{\cite{bib-26}}}. The restriction on each intervention branch below is the Heisenberg version of the detection-incoherence condition for channels~\textcolor{accent}{\mbox{\cite{bib-27}}}. Applying it separately to each outcome lets us compare entire adaptive histories while varying the pure inputs of least output cost.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.11}\textcolor{accent}{\textbf{Theorem 5.11 (Equal frame response, different selection).}} Let \(L_0\) be \hyperref[eq-5.8]{(5.8)}, with \(r,s\ge2\) and \(P\) diagonal in the tuple frame, \(E_b(X)=PXP+QXQ\) and \(L_\lambda=L_0+\lambda(E_b-\mathrm{id})\), \(\lambda\ge0\). All members are primitive and have identical action on the complete diagonal tuple algebra. For any common initial state, all finite histories with the same interventions and feedback rule have identical laws whenever the adjoint of each instrument branch preserves that algebra. Yet their exact minimising sector is \(\operatorname{ran}P\) if and only if \(\lambda\le s\gamma/2\), and their positive finite-time Choi cost is strictly decreasing in \(\lambda\).

Whenever the criterion holds, a target pure input loses more cumulative reference cost by every positive extent and crosses each common remaining-cost threshold in \((0,\log D)\) earlier than any pure input outside \(P\).

\emph{Proof.} Block pinching commutes with \(L_0\) and is identity on the diagonal algebra, so

\[
e^{tL_\lambda}=[E_b+e^{-\lambda t}(\mathrm{id}-E_b)]e^{tL_0}.
\]

The backward branch calculation of~\textcolor{accent}{\mbox{\cite[Theorem 3.1]{bib-2}}} starts at the identity. The common instrument adjoints keep every intermediate effect diagonal, and the responses agree on that algebra. Induction gives the same initial effect for each history, including histories that determine subsequent controls. Only the cross-block rate changes. It becomes \(H=(D+r)\gamma/2+\lambda\), so Theorem \hyperref[res-5.10]{5.10} gives the threshold.

For fixed \(t>0\), write \(J_\lambda=J(e^{tL_\lambda})\) and \(J_\infty=(\mathrm{id}\otimes E_b)J_0\). The factorisation gives

\[
J_\lambda=J_\infty+e^{-\lambda t}(J_0-J_\infty).
\]

A cross-block matrix unit retains a nonzero coefficient at finite extent, so \(J_0\ne J_\infty\). By the pinching identity~\textcolor{accent}{\mbox{\cite[Lemma 1.5]{bib-1}}},

\[
\mathcal C(e^{tL_\lambda})-D(J_\infty\Vert I_{D^2}/D^2)=D(J_\lambda\Vert J_\infty).
\]

Strict convexity along the segment makes the right side strictly decreasing in \(\lambda\).

All pure inputs start at cost \(\log D\). For a successful selector the strict output comparison therefore orders the losses. To see why each threshold is crossed once, write \(R=\sqrt y P+\sqrt x Q\) in the solution of Theorem \hyperref[res-5.9]{5.9}. Before the extra pinching, the output is \(R\sigma R+aI-q(x-y)Q/s\). Its minimum eigenvalue, also after the extra unital channel, is at least

\[
a-\frac{x-y}{s}=\frac{s-De^{-r\gamma t}+re^{-D\gamma t}}{Ds}>0.
\]

The numerator vanishes at zero and has positive derivative \(Dr\gamma(e^{-r\gamma t}-e^{-D\gamma t})\) thereafter. In an eigenbasis of a faithful output with eigenvalues \(p_i\), a Hermitian jump \(F\) at rate \(b>0\) contributes

\[
\frac b2\sum_{i,j}|F_{ij}|^2(p_i-p_j)(\log p_i-\log p_j)
\]

to the entropy derivative. Equality for all jumps forces the state into their common commutant, hence to the blank. A finite exponential is invertible and fixes the blank, so it cannot take a pure input there at a finite extent. Cost decreases strictly to zero, proving the crossing claim. \(\square\)

\textbf{A four-dimensional comparison.} Take \(r=s=2\). Both \(\lambda=0\) and \(\lambda=2\gamma\) give the return probability \((1+e^{-4\gamma t})/2\) for any input supported in \(P\). Only the first selects \(P\) by output cost, since the boundary is \(\lambda=\gamma\). At \(t=(\log 2)/(4\gamma)\) a target ray has cost about \(0.31275\) in both processes. A pure superposition with mass \(1/10\) in \(Q\) gives about \(0.34493\) and \(0.29484\), respectively, using the two eigenvalues in Theorem \hyperref[res-5.10]{5.10} and the two remaining diagonal weights. The same population experiment misses the change in the order of the two costs.

The restriction on interventions matters even if the last reading is a population. Take frame vectors \(p\in\operatorname{ran}P\), \(w\in\operatorname{ran}Q\) and prepare \(u=(p+w)/\sqrt2\). After the response, apply a unitary taking \(u\) to \(p\) and read the population of \(p\). The pulled-back effect \(|u\rangle\langle u|\) has a cross block. If \(d_p,d_w\) are the populations just before that unitary, the final probability is

\[
\frac{d_p+d_w}{2}+\frac12 e^{-(3\gamma+\lambda)t}.
\]

The two populations are independent of \(\lambda\), while the last term distinguishes the responses at every positive extent.

\hyperref[fig-V.1]{Figure V.1} locates the example in the larger family of Theorem \hyperref[res-5.10]{5.10}. Fix \(r=s=2\), \(\alpha=\beta=\gamma>0\) and \(\zeta=\gamma/2+2\lambda\) with \(\lambda\ge0\). Vary \(x=\delta/\beta\) and \(z=\lambda/(s\gamma)\). Equation \hyperref[eq-5.9]{(5.9)} gives \(H=3\gamma+3\delta/4+\lambda\). The full target is therefore selected precisely for

\[
0\le x<1,\qquad 0\le z\le\tfrac12-\tfrac38 x.
\]

The example above lies on \(x=0\). The sloping boundary describes the effect of also increasing the internal rate in the complementary block.

\bookfigure{%
\node[lead] at (39,64) {Rates selecting the full sector};
\node[lead] at (119,64) {Output cost of a pure input};
\draw[gridline] (2,59.7)--(158,59.7);
\draw[gridline] (79,2)--(79,57.5);
% x maps to 13+52x and z maps to 14+38z.
\fill[light] (13,14)--(65,14)--(65,18.75)--(13,33)--cycle;
\foreach \z/\t in {14/0,33/{1/2},52/1}{
  \draw[gridline] (13,\z)--(73,\z);
  \node[note,anchor=east] at (11.5,\z) {$\t$};
}
\draw[wire] (13,55)--(13,14)--(73,14);
\foreach \x/\t in {13/0,39/{1/2},65/1}{
  \draw[wire] (\x,14)--(\x,13);
  \node[note] at (\x,10) {$\t$};
}
\node[note] at (42,4) {$x=\delta/\beta$};
\node[note,anchor=west] at (17,55.4) {$z=\lambda/(s\gamma)$};
\draw[curve] (13,33)--(65,18.75);
\draw[accent,dashed,line width=.85pt] (65,14)--(65,18.75);
\filldraw[fill=white,draw=accent,line width=.7pt] (65,18.75) circle (.95mm);
\node[note,text=accent] at (32,20) {Selected};
\node[note] at (47,42.5) {Outside the region};
\node[note,rotate=-15.32,text=accent] at (43,29) {$z=1/2-3x/8$};
\fill[accent] (13,14) circle (1.2mm);
\fill[brick] (11.9,50.9) rectangle (14.1,53.1);
\foreach \y/\t in {16.6/0.28,27/0.32,37.4/0.36,47.8/0.40}{
  \draw[gridline] (94,\y)--(154,\y);
  \node[font=\sffamily\footnotesize,anchor=east] at (93,\y) {$\t$};
}
\draw[wire] (94,53)--(94,14)--(155,14);
\foreach \x/\t in {94/0,114/{0.1},134/{0.2},154/{0.3}}{
  \draw[wire] (\x,14)--(\x,13);
  \node[note] at (\x,10) {$\t$};
}
\node[note] at (124,4) {Complement mass $q$};
\node[note,text=accent] at (111,51) {$\lambda=0$};
\node[note,text=brick] at (140,22.4) {$\lambda=2\gamma$};
\draw[gridline,densely dashed] (114,14)--(114,37);
\draw[wire,densely dotted] (94,25.11539)--(154,25.11539);
\draw[curve,accent] plot coordinates {
(94,25.11539) (95,25.54797) (96,25.97903) (97,26.40860) (98,26.83666) (99,27.26321)
(100,27.68826) (101,28.11181) (102,28.53384) (103,28.95438) (104,29.37340) (105,29.79092)
(106,30.20694) (107,30.62144) (108,31.03444) (109,31.44594) (110,31.85593) (111,32.26442)
(112,32.67140) (113,33.07688) (114,33.48085) (115,33.88333) (116,34.28430) (117,34.68377)
(118,35.08174) (119,35.47821) (120,35.87319) (121,36.26667) (122,36.65865) (123,37.04915)
(124,37.43815) (125,37.82566) (126,38.21168) (127,38.59621) (128,38.97926) (129,39.36083)
(130,39.74092) (131,40.11953) (132,40.49666) (133,40.87232) (134,41.24651) (135,41.61922)
(136,41.99048) (137,42.36027) (138,42.72859) (139,43.09546) (140,43.46088) (141,43.82484)
(142,44.18736) (143,44.54843) (144,44.90806) (145,45.26625) (146,45.62301) (147,45.97834)
(148,46.33224) (149,46.68472) (150,47.03578) (151,47.38543) (152,47.73367) (153,48.08050)
(154,48.42593)
};
\fill[accent] (114,33.48085) circle (1.1mm);
\draw[curve,brick,densely dashed] plot coordinates {
(94,25.11539) (95,24.81284) (96,24.51796) (97,24.23068) (98,23.95095) (99,23.67871)
(100,23.41391) (101,23.15648) (102,22.90639) (103,22.66357) (104,22.42797) (105,22.19955)
(106,21.97826) (107,21.76405) (108,21.55687) (109,21.35669) (110,21.16345) (111,20.97712)
(112,20.79766) (113,20.62502) (114,20.45916) (115,20.30005) (116,20.14765) (117,20.00192)
(118,19.86283) (119,19.73034) (120,19.60443) (121,19.48504) (122,19.37216) (123,19.26575)
(124,19.16578) (125,19.07222) (126,18.98504) (127,18.90422) (128,18.82972) (129,18.76152)
(130,18.69959) (131,18.64390) (132,18.59443) (133,18.55116) (134,18.51406) (135,18.48311)
(136,18.45828) (137,18.43955) (138,18.42690) (139,18.42031) (140,18.41977) (141,18.42523)
(142,18.43670) (143,18.45415) (144,18.47756) (145,18.50691) (146,18.54219) (147,18.58337)
(148,18.63045) (149,18.68340) (150,18.74221) (151,18.80687) (152,18.87735) (153,18.95365)
(154,19.03575)
};
\fill[brick] (114,20.45916) ++(-1,-1) rectangle ++(2,2);
\fill[ink] (94,25.11539) circle (.85mm);
}{\emph{\phantomsection\label{fig-V.1}Figure V.1. The shaded region selects all target rays. Its upper edge is included and the dashed edge is excluded. At right both responses have \(x=0\) and \(t=(\log 2)/(4\gamma)\). The markers compare the same pure input at \(q=0.1\) with the target at \(q=0\).}}

\textbf{Basis rays and superpositions.} There are two coherence questions. Do all superpositions inside \(P\) tie with its basis rays? Can a superposition reaching into \(Q\) do better? The answer to the first question alone cannot settle the second.

The half-sum of outgoing population rates and the additional dephasing rate occur in the relaxation analysis of Schirmer and Solomon~\textcolor{accent}{\mbox{\cite{bib-28}}}. Lostaglio, Korzekwa and Milne~\textcolor{accent}{\mbox{\cite{bib-29}}} bound coherence evolution at fixed population dynamics under time-translation symmetry. Here we test which coherence rates select the specified sector under the stated tracial assumptions.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.12}\textcolor{accent}{\textbf{Proposition 5.12 (Two separate coherence requirements).}} Work with the tracial symmetric generators of Theorem \hyperref[res-2.2]{2.2}. Retain \(r,s\ge2\) and the diagonal \(P\) of Theorem \hyperref[res-5.11]{5.11}. Fix the fine population law of \(L_0\): rate \(\gamma\) on unordered frame pairs with at least one label in \(P\) and zero on distinct \(Q\)--\(Q\) pairs. Use matrix units in this frame and the Hilbert--Schmidt unit vectors

\[
 X_{ij}=(E_{ij}+E_{ji})/\sqrt2,\qquad
 Y_{ij}=i(E_{ji}-E_{ij})/\sqrt2.
\]

With this normalisation the sum of the two dissipators for an edge gives unit population rate before multiplication by \(\gamma\). Under diagonal-phase covariance the least GKS form in the order of Theorem \hyperref[res-2.2]{2.2} is

\[
L_{\rm edge}=\gamma\sum_{i<j:\ i\in P\text{ or }j\in P}
(D_{X_{ij}}+D_{Y_{ij}}),
\quad D_A=-\tfrac12\operatorname{ad}_A^2.
\]

It selects only the basis rays in \(P\). A diagonal remainder with Hermitian jumps \(\operatorname{diag}(a_{k,i})\), \(a_{k,i}\in\mathbb R\), makes all pure \(P\) inputs tie if and only if \(d_{ij}=\tfrac12\sum_k(a_{k,i}-a_{k,j})^2=\gamma\) for every distinct \(i,j\in P\). Under full block covariance instead, the least GKS form fixes \(\alpha=\beta=\gamma,\ \delta=\zeta=0\) and successfully selects all of \(\operatorname{ran}P\).

Write \(L_{\rm diag}=\gamma\sum_{i\in P}D_{E_{ii}}\). The family

\[
L_{\theta,\lambda}=L_{\rm edge}+\theta L_{\rm diag}+\lambda(E_b-\mathrm{id}),
\quad\theta>0,\ \lambda\ge0,
\]

selects precisely the full target if and only if \(\theta=1\) and \(\lambda\le s\gamma/2\). Its fine populations, primitive fixed algebra and positive GKS support are unchanged, while increasing either coefficient strictly lowers Choi cost at every finite \(t>0\).

\emph{Proof.} Diagonal phases split jump space into the diagonal module and one two-dimensional plane for each unordered off-diagonal pair. The population law fixes each plane coefficient. The remaining diagonal PSD form can be removed, giving \(L_{\rm edge}\). The summands in \(L_0=L_{\rm edge}+L_{\rm diag}\) commute. Applying the diagonal dephasing after the edge response can only lower the cost. By Theorem \hyperref[res-5.9]{5.9}, all rays outside \(P\) therefore cost strictly more under the edge response than a basis ray in \(P\), whose output is diagonal and unchanged by dephasing. For \(\psi\in\operatorname{ran}P\) with \(q_i=|\psi_i|^2\) put \(y=e^{-D\gamma t}\) and \(c=(1-y)/D\). Its output is

\[
cI+u|\psi\rangle\langle\psi|+(y-u)\operatorname{diag}(q),
\quad u=e^{-(D-1)\gamma t}>y=e^{-D\gamma t}.
\]

The Rayleigh quotient on \(\psi\) exceeds \(c+y\) unless \(\sum_iq_i^2=1\). Hence only basis rays attain the optimum. A balanced superposition of \(i,j\) has exceptional eigenvalues \(c+(y\pm w)/2\), with \(w=e^{-[(D-1)\gamma+d_{ij}]t}\). Strict entropy dependence on \(w\) forces \(d_{ij}=\gamma\) for equality with a basis ray, and those rates suffice for within-target equality.

Full block covariance transfers the prescribed diagonal rates to all traceless block directions, forcing \(\alpha=\beta=\gamma,\ \delta=0\). Its least central coefficient is \(\zeta=0\) and \(H=(D+r-1/r)\gamma/2<D\gamma\), so Theorem \hyperref[res-5.10]{5.10} applies. In the two-parameter family the off-diagonal coherences \(E_{ij}\) for distinct \(i,j\in P\) decay at rate \((D-1+\theta)\gamma\). The diagonal contrasts \(E_{ii}-E_{jj}\) decay at rate \(D\gamma\) for every \(\theta\). A tie throughout \(P\) therefore requires \(\theta=1\). Theorem \hyperref[res-5.11]{5.11} supplies the independent \(\lambda\) bound. Both deformations compose with commuting nontrivial phase mixtures, strictly increasing finite-time Choi entropy. \(\square\)

Least coefficient form, least production and least Choi cost are distinct objectives. In the block-covariant completion, adding \(\eta(E_b-\mathrm{id})\) to the generator contributes, at a faithful state \(\sigma\),

\[
\eta\,[D(\sigma\Vert E_b\sigma)+D(E_b\sigma\Vert\sigma)]
\]

to the instantaneous rate of cost loss, while lowering Choi cost.

Even the numbers of independent jump directions and Kraus operators can stay fixed. In Theorem \hyperref[res-5.11]{5.11} the traceless directions are the \(r^2-1\) internal directions of \(P\), the \(2rs\) cross directions and the central direction \(A_0\), giving GKS rank \(r^2+2rs\). At \(t>0\) the Choi rank is \(D^2\). Indeed, the Hermitian cross jumps span both orientations of the cross matrix units over \(\mathbb C\). Two successive cross jumps span the remaining matrix units. In the expansion of the semigroup by successive jumps, the factors between jumps are exponentials of linear combinations of \(P,Q\), so they scale these units by nonzero factors. A vector in the Choi kernel would have to be orthogonal to all these one- and two-jump vectors, since their positive contributions are integrated over intervals of positive length. They span the whole double.

For the added dephasing alone, couple the two blocks to unit record vectors with inner product \(e^{-\lambda t}\). Tracing out the record multiplies each cross block by this overlap. The trace distance of the two pure record states is \(\sqrt{1-e^{-2\lambda t}}\). The same complementarity identity holds on both sides of the selection threshold.

\textbf{When a lower channel cost defeats selection.} Section \hyperref[comparing-generators-at-a-common-scale]{2.4} fixed a scale and compared generators by their Choi cost. Return now to a fixed positive extent and allow rates to vary freely along one direction. Does reducing the cost of the channel favour the same inputs?

\roomfor{62pt}

\leavevmode\phantomsection\label{res-5.13}\textcolor{accent}{\textbf{Theorem 5.13 (Directions that defeat selection).}} In the four-coefficient class of Theorem \hyperref[res-5.10]{5.10}, all generators commute and increasing any coefficient cannot increase any fixed-input output cost or Choi cost. Choi cost decreases strictly along \(\alpha,\delta,\zeta\) at positive extent. At each finite \(t>0\), for fixed \(\beta>0\) and the other coefficients, sufficiently increasing any one of \(\alpha,\delta,\zeta\) makes every target ray fail local minimality. Therefore a feasible class containing the entire corresponding upward ray from each target-selecting member has no target-selecting Choi-cost minimiser.

Moreover, for \(2\le N\le d\), a sum of independent single-slot tracial symmetric generators cannot make all injective basis tuples minimise while every collision tuple is strictly worse.

\emph{Proof.} The generators act by scalar rates on the common modules \(I,V_P,V_Q,V_{\rm cross},A_0\). Increasing a coefficient composes the channel with a commuting unital CPTP map, giving monotonicity. The Choi Hilbert--Schmidt purity is

\[
D^{-2}[1+(r^2-1)e^{-2At}+(s^2-1)e^{-2Bt}
+2rs e^{-2Ht}+e^{-2D\beta t}].
\]

Increasing any of the three specified coefficients strictly decreases this purity. The original spectrum majorises the spectrum after composition by the unital channel, so strict Schur concavity makes Choi entropy increase.

For the local target test fix \(t>0\) and put \(y=e^{-D\beta t},\ u=e^{-At},\ w=e^{-Ht},\ c=(1-y)/D\),

\[
g=u+(y-u)/r,\quad\Lambda=c+g,\quad a=c+(y-u)/r,
\quad \Xi=g\log\Lambda+(y-g)\log a-y\log c.
\]

All logarithm arguments are positive. Indeed, with \(x=e^{-\beta t}\in(0,1)\), the coefficient condition \(A=r\alpha+s\beta\ge s\beta\) gives \(u\le x^s\), while \(y=x^D\). Thus

\[
a\ge\frac{r+s x^D-Dx^s}{rD}>0.
\]

The strict inequality is weighted AM--GM for \(1,x^D\) with positive weights \(r/D,s/D\). Also \(c>0\) and \(g=((r-1)u+y)/r>0\). The right cost derivative toward complement mass \(q\) at zero is

\[
-\Xi+\frac{w^2}{g}\log\frac{\Lambda}{c}.
\]

Indeed the exceptional block before diagonalisation has entries

\[
\begin{pmatrix}
c+(1-q)g & w\sqrt{q(1-q)}\\
w\sqrt{q(1-q)} & c+q(v+(y-v)/s)
\end{pmatrix},\qquad v=e^{-Bt}.
\]

At \(q=0\) its eigenvalues are \(\Lambda,c\) and the larger one has derivative \(-g+w^2/g\). The \(r-1\) other \(P\) eigenvalues each have derivative \(-(y-u)/r\) at value \(a\). All remaining eigenvalues start at \(c\). The sum of the derivatives vanishes, which gives the displayed derivative of cost. To determine its sign, write

\[
\Xi=g\log(1+g/c)+(y-g)\log(a/c)>0.
\]

The first summand is positive. The second is nonnegative because \(y-g=(r-1)(y-u)/r\) and \(a-c=(y-u)/r\) have the same sign. Increasing \(\delta\) or \(\zeta\) leaves \(\Xi,g\) fixed while \(w\to0\). Increasing \(\alpha\) gives \(g\to y/r\) and \(\Xi\to y\log(1+y/(rc))>0\), again with \(w\to0\). The derivative is eventually negative. Strictly decreasing Choi cost then defeats every target-selecting member along its retained feasible ray. On the full cone the Choi infimum is zero, as seen in §\hyperref[comparing-generators-at-a-common-scale]{2.4}. Depolarisation approaches the reset channel, while a finite exponential remains invertible.

For independent label channels, a basis tuple's cost is \(\sum_af_a(i_a)\). The \(d\) collision tuples \((i,\ldots,i)\) and the \(d\) cyclic injective tuples \((i,i+1,\ldots,i+N-1\pmod d)\) have the same total \(\sum_a\sum_if_a(i)\). If every injective tuple had the common minimum and each collision tuple were strictly worse, these totals would differ. \(\square\)

The three directions have different effects on an individual preparation. Cross dephasing leaves every block-diagonal trajectory unchanged. Increasing \(\delta\) leaves all target trajectories unchanged, while increasing \(\alpha\) generally changes them. The Choi cost detects changes in the channel in all three cases.

We have used three tests of the same candidate sector. Theorem \hyperref[res-5.8]{5.8} tests preservation throughout encounters. Theorem \hyperref[res-5.9]{5.9} through Theorem \hyperref[res-5.13]{5.13} compare input rays at a given extent. Theorem \hyperref[res-5.11]{5.11} asks what the available histories identify about the comparison itself. To compute the actual distance to an escaped state we must return to the allowed acts and their extent.

\clearpage

\roomfor{146pt}
\section{6. How far must an organisation move?}\label{how-far-must-an-organisation-move}

Leaving a subspace and reaching a product state define different target sets. On a fixed pure stage we can measure the distance to each and use the native extent formula.

\roomfor{100pt}
\subsection{6.1 Exact extent for a change of support}\label{exact-extent-for-a-change-of-support}

Leaving a support sector, separating a block from its complement, and factorising every constituent impose different endpoint conditions. Their sharp native-extent comparisons can be calculated without selecting an actual destination or process. Fix a pure condition \(\rho=|\psi\rangle\langle\psi|\) on one stage \(M_D(\mathbb C)\), \(D\ge2\). Every native word below uses families in this same stage, with their own logarithms recomputed at the successive states, and has accumulated extent \(L=\sum_j|t_j|\).

Let \(V_D\) be the dimension constant of~\textcolor{accent}{\mbox{\cite[Theorem 5.6]{bib-1}}}.~\textcolor{accent}{\mbox{\cite[Theorem 5.7]{bib-1}}} gives the fixed-endpoint identity

\[
\inf_{\rho\leadsto\sigma}L
=\frac{\vartheta(\rho,\sigma)}{\sqrt{V_D}},
\qquad
\vartheta(\rho,\sigma)=\arccos|\langle\psi,\phi\rangle|,
\]

and proves that no finite word attains a positive infimum. The dimension is that of the full stage on which the compared acts operate. A constituent capacity, Schmidt rank or occupied-support dimension cannot replace it. No auxiliary stage, calibrated duration or energy interpretation is included in this extent comparison.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.1}\textcolor{accent}{\textbf{Theorem 6.1 (Extent to a target class).}} For a nonempty compact set \(\mathcal C\) of pure states on the fixed stage,

\[
\inf_{\rho\leadsto\mathcal C}L
=\frac{\min_{\sigma\in\mathcal C}\vartheta(\rho,\sigma)}
{\sqrt{V_D}}.
\]

If \(\rho\notin\mathcal C\), the value is positive and no finite word attains it. If \(\rho\in\mathcal C\), the empty word attains zero.

\emph{Proof.} Compactness gives a closest target \(\sigma_*\). Every word to \(\mathcal C\) obeys the lower bound by~\textcolor{accent}{\mbox{\cite[Theorem 5.7]{bib-1}}}. Finite words reaching \(\sigma_*\) exactly approach its fixed-endpoint infimum, proving the reverse inequality. If \(\rho\notin\mathcal C\), compactness gives positive distance, and every possible endpoint differs from \(\rho\).~\textcolor{accent}{\mbox{\cite[Theorem 5.7]{bib-1}}} then gives the strict inequality

\[
L>\frac{\vartheta(\rho,\sigma)}{\sqrt{V_D}}
\ge\frac{\min_{\tau\in\mathcal C}\vartheta(\rho,\tau)}
{\sqrt{V_D}}.
\]

Thus no finite word attains the positive infimum. \(\square\)

The comparison is reversible. A family's own density stays fixed along its act, so the inverse segment is the same native family with extent \(-t\), calculated at its new state. Consequently Theorem \hyperref[res-6.1]{6.1} also gives the formation infimum from the target class to the specified state. This symmetry concerns possible words, not an actual policy choosing their endpoints.

Only the endpoint is constrained in Theorem \hyperref[res-6.1]{6.1}. A word may leave a sector and return, or change correlations before reaching its target. Requiring continuous retention, locality of every encounter, or an unchanged record imposes a smaller comparison class whose extent can be larger or whose target can be unreachable. The preservation criteria above determine those additional restrictions; they are not silently included in the unrestricted infimum.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.2}\textcolor{accent}{\textbf{Theorem 6.2 (Exact support-probability extent).}} Let \(\Pi\) be a projection with \(0<\operatorname{rank}\Pi<D\), and put

\[
p=\operatorname{Tr}(\rho\Pi),\qquad
\alpha(p)=\arccos\sqrt p.
\]

For any desired final probability \(r\in[0,1]\),

\[
\inf_{\rho\leadsto\{\sigma:\operatorname{Tr}(\sigma\Pi)=r\}}L
=\frac{|\alpha(p)-\alpha(r)|}{\sqrt{V_D}}.
\]

The infimum is positive and unattained precisely when \(p\ne r\). For a budget \(B>0\), a final probability \(r\) is achievable by a finite word with \(L\le B\) exactly when

\[
|\alpha(p)-\alpha(r)|<\sqrt{V_D}B.
\]

At \(B=0\), only \(r=p\) is achievable.

\emph{Proof.} For \(0<p<1\), decompose \(\psi=\sqrt p\,a+\sqrt{1-p}\,b\) into unit vectors in \(\operatorname{ran}\Pi\) and \(\operatorname{ker}\Pi\). A target of probability \(r\) has the analogous form \(\phi=\sqrt r\,c+\sqrt{1-r}\,d\). Orthogonality and Cauchy--Schwarz give

\[
|\langle\psi,\phi\rangle|
\le\sqrt{pr}+\sqrt{(1-p)(1-r)}
=\cos(\alpha(p)-\alpha(r)).
\]

Taking \(c=a,d=b\) attains the bound. If \(p=0\) or \(1\), use the existing component and any unit vector in the other nonzero subspace. The same formula includes \(r=0,1\). The probability level set is compact, so Theorem \hyperref[res-6.1]{6.1} proves the extent statement.

For \(p\ne r\), the strict finite-word inequality in~\textcolor{accent}{\mbox{\cite[Theorem 5.7]{bib-1}}} makes the strict budget condition necessary. For sufficiency, choose a closest target and a finite word sufficiently near its smaller infimum. The unchanged probability is attained by the empty word. \(\square\)

The closure of the finite-budget probability range has endpoints

\[
\cos^2\!\bigl(\min\{\alpha(p)+\sqrt{V_D}B,\pi/2\}\bigr),
\qquad
\cos^2\!\bigl(\max\{\alpha(p)-\sqrt{V_D}B,0\}\bigr).
\]

A boundary whose angular difference equals the positive angular budget \(\sqrt{V_D}B\) is not attained. A boundary obtained by clipping strictly inside that angular budget is attained by some finite word. The distinction follows from the strict inequality in Theorem \hyperref[res-6.2]{6.2} and prevents replacing an infimum by an attained minimum.

For an initially supported state, \(p=1\), leakage at least \(\varepsilon\in(0,1]\) has infimum

\[
\frac{\arcsin\sqrt\varepsilon}{\sqrt{V_D}}.
\]

Complete orthogonal escape has infimum \(\pi/(2\sqrt{V_D})\). Merely acquiring some nonzero leakage has infimum zero, approached as \(\varepsilon\downarrow0\), but no leaking word attains zero. From a general initial probability \(p\), entry into the support has angle \(\arccos\sqrt p\), while complete escape has angle \(\arcsin\sqrt p\). None of these support conditions alone identifies factorisation or emission.

For a specified threshold \(r\), final survival at least \(r\) has angle \(\max\{\alpha(p)-\alpha(r),0\}\); final survival at most \(r\) has angle \(\max\{\alpha(r)-\alpha(p),0\}\). To obtain these statements, minimise the exact angular difference in Theorem \hyperref[res-6.2]{6.2} over the corresponding closed probability interval. If the initial probability already satisfies the inequality, the empty word qualifies. Otherwise a closest endpoint has probability exactly \(r\), and its positive infimum remains unattained. Dividing these angles by \(\sqrt{V_D}\) gives the respective extent values. The hypotheses excluding zero and identity projections are essential: both component subspaces used in the overlap construction must exist.

\roomfor{100pt}
\subsection{6.2 Factorisation and formation across a fixed cut}\label{factorisation-and-formation-across-a-fixed-cut}

Fix a tensor cut \(\mathcal H_A\otimes\mathcal H_B\), with \(D=d_A d_B\), and write \(\rho_A=\operatorname{Tr}_B\rho\). The nearest-product angle is the established geometric-entanglement comparison \cite[§II, Eq. (7) and the following Schmidt discussion]{bib-8}. Its native-extent consequence is exact.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.3}\textcolor{accent}{\textbf{Theorem 6.3 (Bipartite factorisation extent).}} If \(\lambda_{\max}\) is the largest eigenvalue of \(\rho_A\), then

\[
\max_{\|a\|=\|b\|=1}
|\langle a\otimes b,\psi\rangle|^2=\lambda_{\max},
\]

and

\[
\inf_{\rho\leadsto{\rm Prod}(A:B)}L
=\frac{\arccos\sqrt{\lambda_{\max}}}{\sqrt{V_{d_A d_B}}}.
\]

For an entangled initial state the infimum is positive and unattained by any finite word. It is also the formation infimum from an optimally chosen pure product to this specified state.

\emph{Proof.} For a fixed unit vector \(a\), the partial inner product \(v_a=(\langle a|\otimes I)\psi\) has squared norm \(\langle a,\rho_Aa\rangle\). Maximising its squared pairing with unit \(b\) gives that norm; maximising over \(a\) gives \(\lambda_{\max}\). Equality holds for \(a\) in the top eigenspace and \(b=v_a/\|v_a\|\), with compatible phases. The pure-product set is compact, so Theorem \hyperref[res-6.1]{6.1} gives the infimum and nonattainment. Reversing native words gives the formation statement. \(\square\)

A simple largest Schmidt weight determines one closest product ray; degeneracy permits a continuum. Even a unique closest target does not supply a minimising finite word. From a particular product, rather than an optimised one, the extent infimum uses that product's actual overlap with the desired state.

Here factorisation changes the constituent marginals. A globally pure trajectory remains pure, so a product endpoint has pure local densities. It cannot preserve both initially mixed marginals of an entangled pair. Marginal-preserving removal of correlation requires an included exterior and a different target class; the resource results that follow treat that problem on its complete stage.

The fixed-cut account throughout a pure trajectory is

\[
c_A+c_B+I(A:B)=\log D,\qquad I(A:B)=2H(\rho_A).
\]

At a product endpoint, \(I=0\), \(c_A=\log d_A\) and \(c_B=\log d_B\). Formation reverses this allocation: increasing correlation decreases the sum of local costs by exactly the same amount. Global cost is constant.

Guessing the most likely Schmidt label gives the classical Fano bound \cite[Theorem 10.7.3]{bib-30}. At fixed largest weight a uniform remaining tail attains it. We combine this envelope with the product overlap~\textcolor{accent}{\mbox{\cite{bib-8}}} and the native extent result of Volume III.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-6.4}\textcolor{accent}{\textbf{Theorem 6.4 (Sharp extent for correlation formation).}} Start from any fixed pure product \(a\otimes b\), and put \(r=\min(d_A,d_B)\ge2\). For \(0<h\le\log r\), let \(q_h\in[1/r,1)\) be the unique solution

\[
H_{\mathrm{bin}}(q_h)+(1-q_h)\log(r-1)=h.
\]

The exact extent infimum to reach a pure state with \(I(A:B)\ge2h\) is

\[
\frac{\arccos\sqrt{q_h}}{\sqrt{V_{d_A d_B}}},
\]

and no finite word attains it. At \(h=0\), the initial product already qualifies.

\emph{Proof.} Let \(q\ge1/r\) be a target's largest Schmidt weight. For \(q<1\), normalising the remaining weights gives

\[
H(\rho_A)
=H_{\mathrm{bin}}(q)+(1-q)H\!\left(
\frac{\lambda_2}{1-q},\ldots,\frac{\lambda_r}{1-q}\right)
\le H_{\mathrm{bin}}(q)+(1-q)\log(r-1).
\]

The right side decreases strictly from \(\log r\) to zero on \([1/r,1]\). Entropy at least \(h>0\) therefore requires \(q\le q_h\). Theorem \hyperref[res-6.3]{6.3} bounds the overlap with the specified initial product by \(\sqrt{q_h}\).

Complete \(a,b\) to orthonormal lists of length \(r\), with \(a_1=a,b_1=b\). The target

\[
\psi_h=\sqrt{q_h}\,a_1\otimes b_1+
\sqrt{\frac{1-q_h}{r-1}}\sum_{i=2}^{r}a_i\otimes b_i
\]

has entropy exactly \(h\) and overlap \(\sqrt{q_h}\) with the initial product. It attains the closest geometric target in the compact entropy-superlevel set. Theorem \hyperref[res-6.1]{6.1} proves the positive extent infimum and its nonattainment. \(\square\)

The comparison value \(h\) is not a threshold law declaring when binding occurs. Without a positive threshold, formation of some nonzero correlation has infimum zero: the entangled vectors \(\cos\alpha\,a_1b_1+\sin\alpha\,a_2b_2\) approach the initial product as \(\alpha\downarrow0\). Exact factorisation of a specified entangled state remains a positive-distance task.

At the maximal comparison value \(h=\log r\), the target has a uniform Schmidt list and correlation \(2\log r\). Its local costs are \(\log d_A-\log r\) and \(\log d_B-\log r\). If the factor dimensions differ, the larger constituent retains a positive capacity floor. Maximum correlation at that cut therefore does not make both constituents blank; the fixed own capacities remain in the account.

Correlation amount does not determine the release extent even within one fixed stage. On \(M_3\otimes M_3\), compare

\[
\psi_1=(|00\rangle+|11\rangle)/\sqrt2,\qquad
\psi_2=\sqrt a\,|00\rangle+
\sqrt{(1-a)/2}\,(|11\rangle+|22\rangle),
\]

where \(a\in(1/2,1)\) solves \(H_{\mathrm{bin}}(a)+(1-a)\log2=\log2\). Existence and uniqueness follow from the decreasing entropy function used in Theorem \hyperref[res-6.4]{6.4}: at \(a=1/2\) its value exceeds \(\log2\), and at one it is zero. Both states have marginal entropy \(\log2\), local costs \(\log3-\log2\), correlation \(2\log2\), and global cost \(\log9\). Their largest Schmidt weights are nevertheless \(1/2\) and \(a>1/2\). Theorem \hyperref[res-6.3]{6.3} therefore gives distinct factorisation infima, with the second strictly smaller. The entire scalar cut account agrees, while the retained Schmidt information changes the geometric release comparison.

\roomfor{100pt}
\subsection{6.3 Two routes out of the singlet sector}\label{two-routes-out-of-the-singlet-sector}

\cite[Proposition 4.9]{bib-1} supplies an exact cycle under one selected exchange. For a product \(a\otimes b\), \(s=|\langle a,b\rangle|^2\in(0,1)\), its own logarithmic gap is \(\Delta=\log[(1+s)/(1-s)]\). Correlation starts at zero, peaks at \(t=\pi/(2\Delta)\), vanishes at the swapped product at \(\pi/\Delta\), and the original pure condition returns at \(2\pi/\Delta\). Throughout,

\[
c_A+c_B=2\log k-2H_{\mathrm{bin}}(\lambda_+(t)),
\qquad I(A:B)=2H_{\mathrm{bin}}(\lambda_+(t)),
\]

with the marginal eigenvalue \(\lambda_+\) of \cite[Proposition 4.9]{bib-1}. For \(a=|0\rangle\), \(b=(|0\rangle+|1\rangle)/\sqrt2\), the gap is \(\log3\) and the peak eigenvalues are \((2\pm\sqrt3)/4\). At \(s=0\) or \(1\), the native exchange is inactive. The cycle preserves \(\langle g\rangle=s\ge0\), so it cannot reach the negative-exchange sector merely by creating correlation.

The exchange's own act preserves its sector weights: its slope is a function of the normalised exchange \(F\), hence commutes with \(F\). For any independent matched product, \(\langle F\rangle=\operatorname{tr}(\rho_A\rho_B)\ge0\). Such an act can create correlation but cannot concentrate that product into the negative-exchange sector. Preparation of the singlet therefore requires a different native family.

For \(k=2\) on two qubits, restrict the product-to-singlet reflection of~\textcolor{accent}{\mbox{\cite[Theorem 5.1]{bib-1}}} to the span of its two endpoints, and extend it by \(+I\) on the orthogonal complement. This specifies a native family with the same occupied orbit as~\textcolor{accent}{\mbox{\cite[Theorem 5.1]{bib-1}}}, though a different extension on the full stage. On the two-cell stage put

\[
u=|01\rangle,\quad w=|10\rangle,\quad
P=|u\rangle\langle u|+|w\rangle\langle w|,
\]

\[
Z=|u\rangle\langle u|-|w\rangle\langle w|,\qquad
X=|u\rangle\langle w|+|w\rangle\langle u|,\qquad
G=(I-P)+(Z-X)/\sqrt2.
\]

The relations \(Z^2=X^2=P\) and \(ZX+XZ=0\) give \(G^2=I\). In the product \(u\), its expectation is \(m=1/\sqrt2\).~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} gives the own weights \((1\pm m)/2\) and gap

\[
\Delta=\log\frac{1+m}{1-m}=\log(3+2\sqrt2).
\]

Up to scalar phase, the resulting native orbit is

\[
\psi_t=
\left(\cos\theta+\frac{i}{\sqrt2}\sin\theta\right)|01\rangle
-\frac{i}{\sqrt2}\sin\theta\,|10\rangle,
\qquad\theta=t\Delta/2.
\]

At the positive extent \(t_*=\pi/\Delta\), this is the singlet. Recomputing the same family's slope there gives the same own weights, by~\textcolor{accent}{\mbox{\cite[Theorem 1.27]{bib-1}}}; repeating the same extent returns the product ray. The exchange and the constituent cut remain fixed throughout.

The exchange expectation is \(-\sin^2\theta\), and the singlet probability is \((1+\sin^2\theta)/2\). Writing \(r=\sin^2\theta/2\), the marginal eigenweights are \(r,1-r\), so

\[
c_A=c_B=\log2-H_{\mathrm{bin}}(r),\qquad
I(A:B)=2H_{\mathrm{bin}}(r),\qquad
c_A+c_B+I=2\log2.
\]

The singlet endpoint converts the two local costs entirely into correlation cost; the return reverses that allocation. This is a native formation and release witness with no added coupling or omitted environment. It does not choose that family or extent as the actual continuation.

The same orbit quantifies extent error. At \(t_*+h\), the singlet infidelity is \(\tfrac12\sin^2(h\Delta/2)\le\Delta^2h^2/8\). At \(2t_*+h\), the return-to-product infidelity is \(\sin^2(h\Delta/2)/2\). For input trace-distance error \(\epsilon<w_-=(1-1/\sqrt2)/2\), the two binary restrictions have common support and eigenvalue floor \(w_--\epsilon\).~\textcolor{accent}{\mbox{\cite[Theorem 3.5]{bib-2}}} therefore bounds the output error for the same family and extent by \(\min\{1,(1+|t|/(w_--\epsilon))\epsilon\}\), recomputing each slope at its own input. These are intrinsic-extent and state-error bounds; they do not supply a physical clock or overcome the mixed-state rank obstruction.

For Construction \hyperref[res-5.6]{5.6}'s four-weight maximal abelian release from the singlet \(s\) to \(|00\rangle\), retain its orbit \hyperref[eq-5.7]{(5.7)} and put \(\theta=t\log3/2\). The amplitude matrix has determinant \(\cos^2\theta/2\), so its marginal eigenvalues are

\[
\mu_\pm=\frac{1\pm\sqrt{1-\cos^4\theta}}2.
\]

Thus \(c_A+c_B=2\log2-2H_{\mathrm{bin}}(\mu_+)\) and \(I(A:B)=2H_{\mathrm{bin}}(\mu_+)\). Correlation vanishes at \(\theta=\pi/2\) and returns at \(\pi\). \hyperref[fig-V.2]{Figure V.2} compares two orthogonal transfers. A nearer product has overlap \(1/\sqrt2\) with the singlet (Theorem \hyperref[res-6.3]{6.3}). Thus

\[
\frac{\pi}{4\sqrt{V_4}}<\frac{\pi}{2\sqrt{V_4}}<\frac{\pi}{\log 3}.
\]

For the strict upper bound use \(V_4>(\log 3)^2/4\)~\textcolor{accent}{\mbox{\cite[Theorem 5.6]{bib-1}}}. The first two values are infima over finite native words. The balanced transfer attains the third.

\bookfigure{%
\node[lead] at (39,64) {Two targets orthogonal to the input};
\node[lead] at (119,64) {Extent on the four-state stage};
\draw[gridline] (2,59.7)--(158,59.7);
\draw[gridline] (79,2)--(79,57.5);
\node[lead,text=blueink] at (16,39) {Singlet};
\node[note] at (16,29) {$\dfrac{|01\rangle-|10\rangle}{\sqrt{2}}$};
\draw[wire,->] (31,33)--(39,46)--(44,46);
\draw[wire,->] (31,33)--(39,18)--(44,18);
\node[lead,text=accent] at (60,52) {Product};
\node[note] at (60,46) {$|00\rangle$};
\node[note] at (60,40) {$I(A{:}B)=0$};
\node[lead,text=brick] at (60,26) {Bell pair};
\node[note] at (60,19) {$\dfrac{|01\rangle+|10\rangle}{\sqrt{2}}$};
\node[note] at (60,10.5) {$I(A{:}B)=2\log 2$};
\foreach \x/\t in {85/0,108/1,131/2,154/3}{
 \draw[gridline] (\x,8)--(\x,54);
 \node[note] at (\x,4) {$\t$};
}
\draw[wire] (85,8)--(154,8);
\node[note,anchor=west,fill=white] at (84,52) {Nearest product};
\node[note,anchor=east,fill=white,text=accent] at (156,52) {$\pi/(4\sqrt{V_4})$};
\draw[curve,accent] (85,46)--(102.85566,46);
\filldraw[draw=accent,fill=white,line width=1pt] (102.85566,46) circle (1.25mm);
\node[note,anchor=west,fill=white] at (84,36) {Orthogonal ray};
\node[note,anchor=east,fill=white,text=accent] at (156,36) {$\pi/(2\sqrt{V_4})$};
\draw[curve,accent] (85,30)--(120.71131,30);
\filldraw[draw=accent,fill=white,line width=1pt] (120.71131,30) circle (1.25mm);
\node[note,anchor=west,fill=white] at (84,20) {Balanced transfer};
\node[note,anchor=east,fill=white,text=brick] at (156,20) {$\pi/\log 3$};
\draw[curve,brick] (85,14)--(150.77082,14);
\filldraw[draw=brick,fill=brick,line width=1pt] (150.77082,14) circle (1.25mm);
}{\emph{\phantomsection\label{fig-V.2}Figure V.2. Both transfers remove the singlet weight completely. Only the upper target is a product. Open circles indicate infima and the solid point an attained extent for the balanced transfer.}}

The cycle rules out strict descent under every native continuation~\textcolor{accent}{\mbox{\cite[Theorem 5.3]{bib-1}}}. The extent bounds alone specify neither an encounter nor a physical time or binding energy.

\clearpage

\roomfor{146pt}
\setlength{\parskip}{5.1pt plus 1pt minus 1pt}
\section{7. What must the environment carry?}\label{what-must-the-environment-carry}

An internal unitary cannot change the spectrum of the whole. If the desired product has another spectrum, name the extra system that takes up the difference. Its preparation and final correlations enter the comparison.

\roomfor{100pt}
\subsection{7.1 The internal budget and the spectral obstruction}\label{the-internal-budget-and-the-spectral-obstruction}

A change of correlation organisation is not yet formation, persistent binding, dissociation or emission. Those interpretations require the corresponding transaction and identifying readings. Two release tasks must be distinguished. A pure pair can become a pure product by changing its marginals. Removing its correlations while preserving both marginals instead requires an environment. The following results quantify that difference using the same preservation rule.

Use the fixed three-factor account of \cite[Proposition 3.9]{bib-1} on \(A\otimes B\otimes E\), of capacities \(d_A,d_B,e\). The same algebras and capacities are used at both endpoints, and \(E\) includes the transaction's additional factors and any purifiers. The common ledger is

\[
\Delta c_A+\Delta c_B+\Delta c_E+\Delta I(A:B)+\Delta I(AB:E)=0.
\]

For an act supported only on \(AB\), it reduces to \(\Delta c_A+\Delta c_B=-\Delta I(A:B)\). This immediately excludes decorrelation with both marginals unchanged under an internal unitary. The following applications distinguish which marginal changes or environmental resources permit release.

For pure \(AB\), with Schmidt entropy \(h\), \(I(A:B)=2h\). If an \(AB\)-only unitary makes the pair a product, its final state is a pure product. Consequently

\[
\Delta c_A=\Delta c_B=h,\qquad
\Delta c_A+\Delta c_B=I(A:B)_{\rm initial}.
\]

Conversely, producing a pure entangled pair of Schmidt entropy \(h\) from a pure product lowers each marginal cost by \(h\) and creates \(2h\) of mutual information. Such endpoints are natively reachable by~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}}. This is conversion between local distinction and correlation under fixed parent cost. No receiver necessarily gains anything, no factor must escape, and no energy observable has been identified.

At every fixed \(AB\) stage,

\[
0\le I(A:B)\le
\min\{c_{AB},\,2\log\min(d_A,d_B)\}.
\]

The first upper bound follows from \(c_{AB}=c_A+c_B+I(A:B)\) and nonnegative marginal costs. The second follows from \(I(A:B)\le2\min\{H(A),H(B)\}\). These are capacity bounds, not persistence laws.

The unitary-orbit problem of minimising mutual information was studied by Jevtic, Jennings and Rudolph~\textcolor{accent}{\mbox{\cite{bib-31}}}. We first identify when zero is possible, then give a simple lower bound using quantum Pinsker's inequality \cite[Theorem 11.9.1]{bib-30}.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-7.1}\textcolor{accent}{\textbf{Theorem 7.1 (Spectral criterion for internal decorrelation).}} Let \(\rho\) be a density on \(M_{d_A}\otimes M_{d_B}\). An \(AB\)-only unitary makes it a product if and only if its eigenvalue multiset, including zeros and multiplicities, can be written

\[
\operatorname{spec}(\rho)
=\{a_i b_j:1\le i\le d_A,\ 1\le j\le d_B\},
\]

for probability vectors \(a,b\). The same criterion holds for existence of a finite native word supported on \(AB\).

\emph{Proof.} A product density has exactly the eigenvalues in the displayed product spectrum, and unitary conjugation preserves the spectrum. Conversely, the diagonal product with these factors is isospectral to \(\rho\), hence unitarily conjugate to it by the spectral theorem.~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}} realises that same endpoint by a finite word of current-state native acts within the \(AB\) algebra. \(\square\)

Every pure spectrum factorises in this sense, but a generic mixed spectrum does not. Entropy alone is not the criterion: the full spectrum must factor. Nor does the theorem preserve the original marginals; \cite[Proposition 3.9]{bib-1} rules out that stronger claim whenever the initial mutual information is positive.

For two qubits, let \(\lambda_1\ge\lambda_2\ge\lambda_3\ge\lambda_4\). Then the displayed product spectrum is equivalent to

\[
\lambda_1\lambda_4=\lambda_2\lambda_3.
\]

For a product spectrum, order the two factor probability pairs so their larger entries come first. The largest and smallest products multiply to the product of the two middle entries. Conversely, the determinant equality says that the nonnegative matrix

\[
\begin{pmatrix}\lambda_1&\lambda_2\\
\lambda_3&\lambda_4\end{pmatrix}
\]

has rank one, or zero determinant. Its entries sum to one, so it is the outer product of its row-sum and column-sum probability vectors. This proof also covers zeros.

There is a quantitative obstruction, not merely a failed exact equation.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-7.2}\textcolor{accent}{\textbf{Proposition 7.2 (A residual correlation floor from a qubit-pair spectrum).}} For a two-qubit density \(\rho\) with decreasing eigenvalues \(\lambda_i\), define

\[
\chi=|\lambda_1\lambda_4-\lambda_2\lambda_3|.
\]

Every state \(\sigma\) on the unitary orbit of \(\rho\) obeys

\[
T(\sigma,\sigma_A\otimes\sigma_B)\ge\chi,
\qquad I(A:B)_\sigma\ge2\chi^2,
\]

where \(T(X,Y)=\tfrac12\|X-Y\|_1\).

\emph{Proof.} Let \(\mu\) be the decreasing eigenvalue list of the product \(\sigma_A\otimes\sigma_B\). It satisfies the determinant equality. On the probability simplex the function \(f(x)=x_1x_4-x_2x_3\) has gradient \((x_4,-x_3,-x_2,x_1)\) of \(\ell^1\)-norm one. Integrating along the segment from \(\lambda\) to \(\mu\) gives

\[
\chi\le\|\lambda-\mu\|_\infty.
\]

The min--max characterisation of ordered Hermitian eigenvalues bounds the last quantity by \(\|\sigma-\sigma_A\otimes\sigma_B\|_{\rm op}\). This difference is traceless. Its largest positive and largest negative eigenvalue magnitudes are each at most the sum of the positive eigenvalues, namely half its trace norm. Hence the operator norm is at most \(T\). Finally~\textcolor{accent}{\mbox{\cite[Lemma 1.8]{bib-1}}} gives \(I(A:B)_\sigma=D(\sigma\|\sigma_A\otimes\sigma_B)\ge2T^2\). \(\square\)

For spectrum \((0.4,0.3,0.2,0.1)\), \(\chi=0.02\), so every internal native continuation retains at least \(0.0008\) nats of mutual information. The bound is not asserted optimal. In arbitrary dimensions, compactness gives a positive correlation minimum on every orbit disjoint from the compact product-state set; here the certificate is explicit.

For two qubits the exact orbit minimum is known~\textcolor{accent}{\mbox{\cite{bib-31}}}. With the ordering above, a diagonal state with successive rows \((\lambda_1,\lambda_2)\) and \((\lambda_3,\lambda_4)\) attains it. In nats it equals

\[
H_{\mathrm{bin}}(\lambda_3+\lambda_4)+H_{\mathrm{bin}}(\lambda_2+\lambda_4)-H(\lambda).
\]

For this spectrum the minimum is approximately \(0.004022\) nats. Volume III's reachability theorem~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}} makes the same minimum attainable by a finite native word. The determinant bound gives a quantitative certificate without evaluating entropies.

The floor still is not persistent binding: it constrains one correlation quantity for one fixed cut, without identifying a body, a location or a force. Conversely, leaving one protected sector need not decrease correlation at all. The orthogonal Bell states \(\Phi^+\) and \(\Phi^-\) have zero overlap with each other's rank-one sectors but identical marginals and \(I=2\log2\);~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}} joins them natively. A ``sector escaped'' statement therefore needs a separate relation to the intended dissociation test.

\roomfor{100pt}
\subsection{7.2 Local erasure and the retained environment}\label{local-erasure-and-the-retained-environment}

Separate local channels cannot create correlations from a product:

\[
(\Lambda_A\otimes\Lambda_B)(\rho_A\otimes\rho_B)
=\Lambda_A(\rho_A)\otimes\Lambda_B(\rho_B).
\]

This concerns trace-preserving product channels with no shared correlated controller. A correlated environment or a joint conditioning event is additional relational data and must be included.

Groisman, Popescu and Winter~\textcolor{accent}{\mbox{\cite{bib-32}}} measure the asymptotic randomness needed to erase correlations. Our account concerns one input and explicitly retained environments. We use strong subadditivity and the entropy triangle inequality~\textcolor{accent}{\mbox{\cite{bib-30}}}.

Local channels can remove correlations. Their complete unitary account identifies where the omitted information goes.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-7.3}\textcolor{accent}{\textbf{Theorem 7.3 (Exact local-erasure account and capacity bound).}} Start from \(\rho_{AB}\otimes\tau_E\), and apply a unitary supported on \(AE\). If \(\xi'\) is its output, then

\[
I(A:B)_\rho-I(A:B)_{\xi'}
=I(E:B\mid A)_{\xi'}\ge0,
\]

and

\[
I(A:B)_\rho-I(A:B)_{\xi'}
\le2H(E)_{\xi'}\le2\log e.
\]

\emph{Proof.} Initially \(I(AE:B)=I(A:B)_\rho\), because \(E\) is independent. A unitary on \(AE\) preserves the entropies of \(AE\), \(B\) and \(ABE\), hence this mutual information. The conditional-information chain identity, equivalently the overlap account~\textcolor{accent}{\mbox{\cite[Theorem 3.11]{bib-1}}}, gives

\[
I(AE:B)_{\xi'}=I(A:B)_{\xi'}+I(E:B\mid A)_{\xi'}.
\]

Strong subadditivity gives nonnegativity. Moreover

\[
I(E:B\mid A)=H(E\mid A)-H(E\mid AB)\le2H(E):
\]

subadditivity bounds the first conditional entropy by \(H(E)\), and the Araki--Lieb inequality bounds the second below by \(-H(E)\). Finally \(H(E)\le\log e\). \(\square\)

Thus removing \(\Delta I\) by one local unitary dilation requires \(e\ge\exp(\Delta I/2)\). It does not require a chosen bath temperature. For a maximally entangled rank-\(r\) pair, complete local erasure needs \(e\ge r\), and the reset construction below attains this capacity. The bound applies to the included environment for that local dilation; a succession of fresh environments must count their joint capacity and state.

For an initially correlated \(\xi_{ABE}\), the same chain calculation instead gives

\[
\Delta I(A:B)
=I(E:B\mid A)_{\rm initial}
-I(E:B\mid A)_{\rm final}.
\]

Therefore local \(AE\) action can increase \(A:B\) correlation by using an initially present conditional correlation. The one-sided erasure formula above uses the stated independence hypothesis, or more generally vanishing initial conditional mutual information.

For a pure pair of Schmidt rank \(r\) and an independent pure environment one can obtain the exact dimension bound even for unequal Schmidt weights. The global output is pure. If \(A\) and \(B\) are independent there, its \(AB\) rank is \(\operatorname{rank}(\rho'_A)r\) because the \(B\) marginal has not changed. The same rank must fit in \(E\). Hence \(e\ge r\).

For a pure Schmidt pair \(\psi_{AB}\), a pure ready \(r\)-dimensional factor \(E\) can receive \(A\) by a full swap on its Schmidt support. Then \(A\) is sharp and \(BE\) retains the original entanglement. The final \(AB\) state is \(|0\rangle\langle0|_A\otimes\rho_B\), so it is a product, but only the \(B\) marginal is unchanged. Its ledger, with \(h=H(\rho_A)\), is

\[
(\Delta c_A,\Delta c_B,\Delta c_E,
\Delta I(A:B),\Delta I(AB:E))
=(h,0,-h,-2h,2h).
\]

For \(r>1\), taking the ready vector to have a positive nonunit Schmidt weight makes the swap expectation lie strictly between zero and one. The binary exchange's own logarithm then performs this full swap at a finite positive intrinsic extent, as detailed below. For \(r=1\), the pair is already a product and no correlation erasure is needed. This is a native erasure witness with every factor present.

\roomfor{100pt}
\subsection{7.3 Preserving both marginals at minimum extent}\label{preserving-both-marginals-at-minimum-extent}

Fix a pure pair

\[
|\psi\rangle_{AB}=\sum_{i=1}^r\sqrt{\lambda_i}\,|a_i b_i\rangle,
\qquad \lambda_i>0,\quad \sum_i\lambda_i=1,\quad
h=-\sum_i\lambda_i\log\lambda_i.
\]

The target is now specifically

\[
\sigma_{AB}=\rho_A\otimes\rho_B.
\]

This removes correlation while preserving both original local densities. The distinction from the previous reset is essential.

Decorrelation by a single channel required to work across a family of inputs is a separate problem~\textcolor{accent}{\mbox{\cite{bib-40}}}. Here the joint unitary may be chosen for the given state.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-7.4}\textcolor{accent}{\textbf{Theorem 7.4 (Marginal-preserving decorrelation resources).}} Let \(E\) initially be independent of the pure pair \(AB\), of dimension \(e\) and density rank \(s\). Any unitary on \(ABE\) whose final pair density is \(\rho_A\otimes\rho_B\) satisfies

\[
r^2\le es,\qquad 2h\le H(\tau_E)+\log e.
\]

If \(E\) starts pure, then \(e\ge r^2\). This dimension bound is sufficient. Every successful pure-environment realisation has the exact endpoint account

\[
\Delta c_A=\Delta c_B=0,\quad
\Delta c_E=-2h,\quad
\Delta I(A:B)=-2h,\quad
\Delta I(AB:E)=4h.
\]

\emph{Proof.} Initially the total density has rank \(s\) and entropy \(H(\tau_E)\). A partial trace over an \(e\)-dimensional factor increases rank by at most a factor \(e\): decompose the total density into \(s\) rank-one terms, each having marginal rank at most \(e\), and bound the rank of their sum by the sum of ranks. The target product has rank \(r^2\), proving the rank bound. The entropy inequality

\[
H(AB)\le H(ABE)+H(E)
\]

follows from Araki--Lieb; the target has \(H(AB)=2h\), and \(H(E)\le\log e\). This proves the capacity bounds.

For pure \(E\), the final complete state remains pure. Its environment therefore has the same nonzero spectrum as the stated product: entropy \(2h\), rank \(r^2\). Initial \(E\) entropy and \(AB:E\) mutual information vanish. Final \(AB:E\) mutual information is \(2H(AB)=4h\), proving the pure-environment ledger. A purification of the stated product exists whenever \(e\ge r^2\), and any two complete pure states are unitarily related.~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}} gives a finite native realisation. The following construction proves sufficiency using a single native exchange. \(\square\)

Work first on the Schmidt supports \(A,B,E_1,E_2\), each of dimension \(r\). Prepare

\[
|\psi\rangle_{AB}\otimes|\psi\rangle_{E_1E_2},
\qquad E=E_1E_2,
\]

and exchange \(A,E_1\). The output is the product of Schmidt pairs on \(AE_2\) and \(E_1B\); its \(AB\) restriction is exactly the stated product. Unused dimensions can be included by identity extension.

This exchange is itself native. On larger unequal-capacity factors, its identity extension is an allowed binary involution supported on the Schmidt subspaces; it need not exchange the entire factor algebras. Put \(s_2=\sum_i\lambda_i^2\). Its expectation before the act is \(s_2\), because the exchanged supported marginals are independent copies of \(\rho_A\). For \(r>1\), \(0<s_2<1\).~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} therefore gives the positive native gap

\[
\gamma_2=\log\frac{1+s_2}{1-s_2},
\]

and realises \(G\), up to scalar phase, at extent \(\pi/\gamma_2\). Thus a single current-state native act attains the decorrelated target with the minimum pure-environment dimension for the displayed prepared Schmidt-pair environment. For an arbitrary fixed pure ready vector, sufficiency still follows from~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}}; the same single exchange is not asserted to perform the task without preparing the required environmental correlations.

The pure environment here contains an initial internal Schmidt correlation. It is represented and counted. At the four-factor cut the two initial entangled pairs and the two final pairs have the same total correlation \(4h\). At the coarser \(AB:E\) cut its initially pure environment becomes mixed, giving exactly the pure-environment ledger. This is the same state under two resolutions, not an uncharged extra resource.

A mixed environment shows why the pure-environment hypothesis cannot be omitted. Prepare a single \(r\)-dimensional \(E\) in \(\rho_A\), independent of the pure \(AB\) pair, and exchange \(A,E\). Again the target is the stated product, but now

\[
\Delta c_E=0,\qquad
\Delta I(A:B)=-2h,\qquad
\Delta I(AB:E)=2h.
\]

The environment marginal is unchanged, yet it now carries the old \(AB\) entanglement with \(B\). Its return marginal is not a reusable independent reservoir. This saturates the rank requirement \(e=s=r\) and, for uniform Schmidt weights, the entropy/capacity bound.

If a pure complete description is required, include the mixed environment's purifier \(F\). The complete initially pure environment \(EF\) again has dimension at least \(r^2\), and the pure-environment ledger applies to \(EF\). The smaller \(E\) is the active interaction factor, not the whole pure environmental resource. No bound above assumes that mixed or correlated preparations are freely supplied.

For the two-cell bias \(\lambda=(3/4,1/4)\), \(s_2=5/8\), so the pure four-cell and mixed three-cell exchanges both have native gap \(\log(13/3)\). Their different environmental ledgers follow from different represented initial resources, despite identical exchange weights.

\textbf{The least environmental extent.} The environment dimension condition permits a further positive quantitative result. It concerns the whole allowed native class on the fixed total stage, not just local \(AE\) exchanges.

The overlap identity is the pure-input case of Uhlmann's theorem~\textcolor{accent}{\mbox{\cite{bib-33}}}, as stated in \cite[Theorem 9.2.1]{bib-30}, with squared fidelity. We give a direct proof so that the required environment dimension is explicit.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-7.5}\textcolor{accent}{\textbf{Lemma 7.5 (Closest prescribed-marginal purification).}} Let \(\psi\) be a unit vector on a finite matrix factor \(S\), let \(\tau\) be a density there, and let \(e_0\) be a unit vector in an environment of dimension \(e\ge\operatorname{rank}\tau\). The pure states on \(SE\) with marginal \(\tau\) form a nonempty compact target class. Their maximum squared overlap with \(\psi\otimes e_0\) is

\[
f=\langle\psi,\tau\psi\rangle.
\]

This includes \(f=0\), rank-one \(\tau\), and \(f=1\). The last case occurs exactly when \(\tau=|\psi\rangle\langle\psi|\), so the initial pure state itself belongs to the target class.

\emph{Proof.} The rank bound permits a spectral purification. The target class is a closed subset of the finite pure-state space, hence compact. Expand a target in an orthonormal environment basis beginning with \(e_0\):

\[
|\Phi\rangle=\sum_{a=0}^{e-1}|v_a\rangle\otimes|e_a\rangle,
\qquad \tau=\sum_a|v_a\rangle\langle v_a|.
\]

Its squared overlap is \(|\langle\psi,v_0\rangle|^2\le f\). If \(f=0\), every purification attains that bound. If \(f>0\), set

\[
v_0=\tau\psi/\sqrt f,
\qquad u=\tau^{1/2}\psi/\sqrt f.
\]

On the support of \(\tau\), \(u\) is unit and

\[
\tau-|v_0\rangle\langle v_0|
=\tau^{1/2}(I-|u\rangle\langle u|)\tau^{1/2}
\]

is positive, with rank one less than that of \(\tau\). Its spectral decomposition supplies the remaining vectors in the available \(e-1\) environment coordinates. The resulting purification attains \(f\), including the rank-one case with zero remainder. Finally a positive unit-trace matrix has expectation one in \(\psi\) exactly when it is the rank-one density on that ray. \(\square\)

\roomfor{62pt}

\leavevmode\phantomsection\label{res-7.6}\textcolor{accent}{\textbf{Theorem 7.6 (Marginal-preserving decorrelation extent).}} Suppose \(E\) starts in a pure vector \(e_0\), \(e\ge r^2\), and \(r>1\). Put \(D=d_A d_B e\), and let \(V_D\) be the dimension-dependent sharp variance of~\textcolor{accent}{\mbox{\cite[Theorem 5.6]{bib-1}}}. Over all finite native words on this fixed stage whose final \(AB\) restriction equals the stated product,

\[
\inf\sum_j|t_j|
=\frac{\arccos\sqrt{\sum_i\lambda_i^3}}{\sqrt{V_D}}.
\]

No finite word attains this infimum. If \(r=1\), the target already holds and the empty word attains zero.

\emph{Proof.} The prescribed product has rank \(r^2\), and its expectation in the initial Schmidt vector is

\[
\langle\psi,(\rho_A\otimes\rho_B)\psi\rangle
=\sum_i\lambda_i^3.
\]

Lemma \hyperref[res-7.5]{7.5} supplies the nearest purification and its angle. Theorem \hyperref[res-6.1]{6.1} applied on \(M_D\) gives the displayed extent infimum. For \(r>1\), every Schmidt weight is strictly below one, so \(\sum_i\lambda_i^3<1\); the positive infimum is unattained. For \(r=1\), the initial state already has the required product marginal. \(\square\)

The dimension and ready environment remain in this comparison. Enlarging the stage changes \(V_D\) and its resources. The infimum is not a physical dissociation time or an actual minimising process. Theorem \hyperref[res-6.3]{6.3} treats the different internal task with changing marginals, whose closest-product squared overlap is \(\lambda_{\max}\).

The same two common results give the full-constituent version. Let a pure \(S\) have a fixed tensor cut into cells, and require the target

\[
\tau=\bigotimes_i\rho_i
\]

to preserve every original cell marginal. For an initially independent pure environment, its minimum dimension is

\[
e_{\min}=\operatorname{rank}\tau=\prod_i\operatorname{rank}\rho_i.
\]

Necessity follows from equality of the two marginal ranks of a pure \(SE\) state. A purification in every \(e\ge e_{\min}\), followed by~\textcolor{accent}{\mbox{\cite[Theorem 5.2]{bib-1}}}, proves sufficiency for any fixed pure ready vector. With \(d_S=\dim\mathcal H_S\), for a correlated input the unrestricted native extent infimum on the fixed complete stage is

\[
\frac{\arccos\sqrt{\langle\psi,\tau\psi\rangle}}
{\sqrt{V_{d_Se}}}.
\]

\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-1}}} places \(\psi\) in the product of its marginal supports, where \(\tau\) is faithful, so \(f=\langle\psi,\tau\psi\rangle>0\). Lemma \hyperref[res-7.5]{7.5} gives the maximal purification overlap and characterises \(f=1\): that case is precisely an already product input. Theorem \hyperref[res-6.1]{6.1} then gives the stated infimum, its strict nonattainment for correlated inputs, and the empty word for a product input. The endpoint account is

\[
\Delta c_E=-H(\tau),\qquad
\Delta C_{\rm cells}=-H(\tau),\qquad
\Delta I(S:E)=2H(\tau),
\]

with every cell cost fixed. These identities follow from initial and final global purity and \(H(\tau)=\sum_iH(\rho_i)\).

For a pure state on \(k\) factors of dimension \(k\) with every one-site marginal blank, full decorrelation preserving those marginals gives \(\tau=I_{k^k}/k^k\), so \(e_{\min}=k^k\) and \(f=k^{-k}\). For three such factors this requires dimension at least \(27\). Across one site versus the other two the Schmidt rank is three because that site is blank. Preserving just the two block marginals therefore needs dimension nine. The target cut changes the resource question.

\hyperref[fig-V.3]{Figure V.3} compares three tasks on the same pure input. The first allows both marginals to change. The second can change only the marginal on \(A\). The third must keep both. For a pure environment the two dimension bounds are sharp.

\bookfigure{%
% Pure input AB with Schmidt rank r and marginal entropy h.
\foreach \x/\title/\gate in {26/Internal unitary/U_{AB},80/Local erasure/U_{AE},134/Both marginals fixed/U_{ABE}}{
  \node[lead] at (\x,64) {\title};
  \node[state,draw=accent,text=accent] at (\x,50) {$\gate$};
  \draw[wire,->] (\x,45)--(\x,39.5);
}
\draw[gridline] (2,59.7)--(158,59.7);
\draw[gridline] (53,2)--(53,58);
\draw[gridline] (107,2)--(107,58);
\node[note] at (26,36) {Pure product on $AB$};
\node[note] at (80,36) {$|0\rangle\langle0|_A\otimes\rho_B$};
\node[note] at (134,36) {$\rho_A\otimes\rho_B$};
\node[note] at (26,29) {Neither marginal fixed};
\node[note] at (80,29) {$B$ unchanged};
\node[note] at (134,29) {$A$ and $B$ unchanged};
\foreach \x in {26,80,134}{
  \fill[light] (\x-24,11.5) rectangle (\x+24,22.5);
}
\node[lead,text=accent] at (26,17) {Spectrum must factor};
\node[lead,text=accent] at (80,17) {$e\ge r$};
\node[lead,text=accent] at (134,17) {$e\ge r^2$};
\node[note] at (26,5.8) {No environment};
\node[note] at (80,5.8) {$\Delta I(AB{:}E)=2h$};
\node[note] at (134,5.8) {$\Delta I(AB{:}E)=4h$};
}{\emph{\phantomsection\label{fig-V.3}Figure V.3. The pair has Schmidt rank \(r\) and marginal entropy \(h\). The environment starts pure and independent when present. The middle column gives the swap witness at minimum dimension. The last column gives the ledger of every successful pure-environment realisation.}}

\roomfor{100pt}
\subsection{7.4 Formation reserves and changes of resolution}\label{formation-reserves-and-changes-of-resolution}

The same complete budget has a useful formation direction. Define a blank-reference exterior reserve for the grouping \(AB:E\) by

\[
\mathscr B_E=c_E+I(AB:E)\ge0.
\]

Then the whole-stage identity is \(c_{ABE}=c_{AB}+\mathscr B_E\).

\roomfor{62pt}

\leavevmode\phantomsection\label{res-7.7}\textcolor{accent}{\textbf{Proposition 7.7 (Formation reserve).}} For every unitary on \(ABE\), if both \(A\) and \(B\) marginals have the same values at its endpoints, then

\[
\Delta I(A:B)=-\Delta\mathscr B_E.
\]

Consequently the increase in internal correlation is at most the initial \(\mathscr B_E\). If the environment is initially independent and blank, no positive increase is possible under this fixed-marginal requirement.

\emph{Proof.} Fixed marginals give \(\Delta c_{AB}=\Delta I(A:B)\). Whole-stage cost conservation gives \(\Delta c_{AB}+\Delta\mathscr B_E=0\). Nonnegativity of the final reserve proves the bound. An independent blank environment has both reserve terms zero. \(\square\)

The decrease need not be a decrease in the environment's marginal cost alone: exterior correlations contribute. Conversely, an unchanged environment marginal can cease to be reusable because its correlations have changed, as in the mixed-environment exchange above.

A native witness attains the correlation increase through marginal-cost consumption with no cross-correlation remainder. On the same Schmidt supports start with

\[
(\rho_A\otimes\rho_B)_{AB}
\otimes|\psi\rangle\langle\psi|_{E_1E_2}.
\]

Exchange the entire \(AB\) pair with \(E_1E_2\). The final \(AB\) state is \(\psi\), its marginals are unchanged, and the environment holds the original product. Both endpoints factor across \(AB:E\). Therefore

\[
\Delta I(A:B)=2h,\qquad
\Delta c_E=-2h,\qquad \Delta I(AB:E)=0.
\]

The expectation of the composite swap is

\[
m=\langle\psi|\rho_A\otimes\rho_B|\psi\rangle=\sum_i\lambda_i^3.
\]

For \(r>1\) we have \(0<m<1\). By~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} the two logarithmic slopes differ by \(\Delta=\log[(1+m)/(1-m)]\). A full swap up to phase requires their relative phase to be \(\pi\). The first positive extent is therefore

\[
t_{\mathrm{swap}}=\frac{\pi}{\Delta}
=\frac{\pi}{\displaystyle\log\frac{1+\sum_i\lambda_i^3}{1-\sum_i\lambda_i^3}}.
\]

The pure reservoir dimension \(r^2\) is necessary for this formation task as well: initially the full state has rank \(r^2\);~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-1}}} makes a final pure \(AB\) marginal factorise with the environment, whose density must then have that rank. This is a capacity minimum for the stated pure-reservoir task, not a universal minimum over arbitrary initially correlated resources.

Repeated maintenance is subject to Theorem \hyperref[res-3.10]{3.10}'s stronger complete reserve. For a maintained \(AB\) target and blank \(AB\) reference, its relative-reference cost is \(c_{AB}\). When a specified disturbance preserves the target's two marginals but lowers \(I(A:B)\) by \(\ell\), its cost loss is exactly \(\ell\). A restoration unitary with a represented reservoir must supply that loss, including the change of source--reservoir correlations. Theorem \hyperref[res-3.10]{3.10} gives the precise accumulated bound and, for a positive uniform loss, a finite restoration count. Disturbance realisations, their ready factors and any external signed supply must also be included; neither a positive loss per cycle nor a cycle duration follows from the correlation ledger alone.

\textbf{Coarse and overlapping accounts.} For fixed interfaces \(\mathcal I_X\subseteq\mathcal A_X\), write the~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-1}}} decomposition

\[
c_X=c_{\mathcal I_X}+\delta_X(\mathcal I_X)+r_{X|\mathcal I_X}.
\]

Substitution into the complete budget gives the exact observable-boundary account:

\[
\sum_{X=A,B,E}
\left[
\Delta c_{\mathcal I_X}
+\Delta\delta_X(\mathcal I_X)
+\Delta r_{X|\mathcal I_X}
\right]
+\Delta I(A:B)+\Delta I(AB:E)=0.
\]

Room and retention terms cannot be dropped because the external reader is coarse. Comparing different interfaces at the two endpoints is a different question; a common refinement and the room conversion are needed before attributing their numerical difference to a transaction.

Likewise grouping \(A,B\) as one node replaces \(c_A+c_B+I(A:B)\) by the same number \(c_{AB}\). The state has not changed. Calling that regrouping formation would turn an algebraic relabelling into an unperformed act. Overlapping clusters require~\textcolor{accent}{\mbox{\cite[Theorem 3.11]{bib-1}}} rather than summing cluster budgets:

\[
c_{ABC}=c_{AB}+c_{BC}-c_B+I(A:C\mid B).
\]

The shared \(B\) must be subtracted, and the conditional-information remainder retained. This supplies a consistent account at overlapping resolutions, not an automatic force holding the clusters together.

These accounts keep the distinctions needed for a physical application. Correlation organisation belongs to a state and cut; persistence requires identifying readings preserved by the actual continuation. Sector leakage need not reduce correlation, and decorrelation need not produce a departing body or receiving record. No entropy or cost identity alone supplies physical free energy, temperature, a Hamiltonian calibration or an emitted-energy observation map. Native reachability establishes the possibility of the displayed processes, while their occurrence and physical identification remain separate derivation obligations.

\clearpage

\roomfor{146pt}
\setlength{\parskip}{5pt plus 1pt minus 1pt}
\section{8. A recorded exit and a return}\label{a-recorded-exit-and-a-return}

A product at the final check says little about the path. To ask when an organisation first left a sector, we must include the interventions that recorded its occupancy.

\roomfor{100pt}
\subsection{8.1 When does a record certify protection?}\label{when-does-a-record-certify-protection}

The preceding results identify correlation components, their possible native transitions, protected supports and complete resource accounts. We now ask what the available records establish about those objects. Keep one finite stage and one reader algebra \(\mathcal I\), including any ready record registers from the outset. A projection \(P\in\mathcal I\) asks one fixed sector question; it is not transported with a candidate continuation.

A node's retained response remains the object of Definition \hyperref[res-3.8]{3.8}, and its response identity is governed by Theorem \hyperref[res-3.15]{3.15}. Theorem \hyperref[res-4.1]{4.1} and Theorem \hyperref[res-4.2]{4.2} through Proposition \hyperref[res-4.5]{4.5} describe its partitions. \cite[Proposition 3.8]{bib-1} compares the correlation costs at different resolutions. Equal sector weights do not establish equality of channels; equal one-step averages do not establish equality of memoryful responses. Sector occupation, correlation organisation and response identity must therefore enter the account with their own tests.

Sharp \(P\)-occupation means \(\operatorname{tr}(\rho P)=1\). Formation into this sector compares a \(P^\perp\)-supported input with a \(P\)-supported output; release from it compares the reverse supports. Persistence at sampled prefixes requires \(P\)-support at every named prefix. These definitions introduce questions, not a threshold or law of binding. The constructions below quantify over finite possibilities under the existing axioms.

Use the history fibre \(\mathscr C_\Pi(y)\) of~\textcolor{accent}{\mbox{\cite[Theorem 1.5]{bib-2}}}. Its support \(q=q_y\) is the join of all compatible supports, and its least-cost representative \(\widehat\rho\) is faithful on \(q\). Consider finitely many candidate realisations \(r\), each with CPTP prefix maps \(\Phi_{r,j}\), \(0\le j\le n_r\), and \(\Phi_{r,0}=\mathrm{id}\). Hold each map fixed over the input fibre. Let \(\mathcal J\) be a finite set of the prefix labels \((r,j)\) whose sector readings are to be certified. It may contain only post-step prefixes, only endpoints, or the initial identity prefix as well. Put

\[
Q=I-P,\qquad
\Phi_{r,j}(\rho)=\sum_aK_{r,j,a}\rho K_{r,j,a}^{*},
\qquad
L_{\mathcal J}=\sum_{(r,j)\in\mathcal J}\Phi_{r,j}^{*}(Q).
\]

Write \(L=L_{\mathcal J}\). These are exactly the named prefixes of the comparison; evaluating their possible readings does not install monitoring. For an empty checked set, \(L=0\) and the certificate imposes no sector condition.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-8.1}\textcolor{accent}{\textbf{Theorem 8.1 (History-fibre sector certificate).}} The following are equivalent:

\begin{enumerate}
\tightlist
\item
  \(\operatorname{tr}[P\Phi_{r,j}(\rho)]=1\) for every \(\rho\in\mathscr C_\Pi(y)\) and every \((r,j)\in\mathcal J\).
\item
  \(QK_{r,j,a}q=0\) for every \((r,j)\in\mathcal J\) and every Kraus index \(a\).
\item
  \(q\le\operatorname{proj}\ker L\).
\item
  \(\operatorname{tr}(\widehat\rho L)=0\).
\end{enumerate}

The largest initial subspace on which all the named prefixes produce sector occupation with certainty is

\[
\mathcal K=\bigcap_{\substack{(r,j)\in\mathcal J\\a}}\ker(QK_{r,j,a})=\ker L.
\]

For \(\delta=\operatorname{tr}(\widehat\rho L)\) and \(\mu=\lambda_{\min}(\widehat\rho|_q)>0\), every compatible state and every \((r,j)\in\mathcal J\) also satisfy

\[
1-\operatorname{tr}[P\Phi_{r,j}(\rho)]
\le\min\{1,\|qLq\|\}
\le\min\{1,\delta/\mu\}.
\]

\emph{Proof.} Trace preservation and positivity give

\[
1-\operatorname{tr}[P\Phi_{r,j}(\rho)]
=\sum_a\|QK_{r,j,a}\rho^{1/2}\|_{\mathrm{HS}}^2.
\]

Apply the common-kernel and zero-expectation identities of~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-1}}}. Vanishing throughout the fibre means that every \(QK_{r,j,a}\) annihilates the span of all compatible supports, exactly \(q\). Conversely this annihilation makes every term zero. The sum-of-squares kernel identity of~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-1}}} applied to \(L=\sum_{(r,j)\in\mathcal J}\sum_a(QK_{r,j,a})^*(QK_{r,j,a})\) identifies the displayed common kernel. Its positive-support criterion, together with faithfulness of \(\widehat\rho\) on \(q\), makes \(\operatorname{tr}(\widehat\rho L)=0\) equivalent to \(q\le\operatorname{proj}\ker L\). Finally each positive summand of \(L\) is at most \(L\), and

\[
\delta\ge\mu\operatorname{tr}(qLq)\ge\mu\|qLq\|.
\]

Every compatible density is supported on \(q\), proving the bounds. The expression through the channels shows that the certificate is independent of Kraus representation. \(\square\)

\textcolor{accent}{\mbox{\cite[Theorem 1.9]{bib-2}}} identifies arbitrary continuation laws. Here positivity gives a maximal subspace certificate for sharp occupation at specified prefixes. A fixed label in an orthogonal sector partition is certified exactly when its kernel contains \(q\); for a nonempty checked set, different labels cannot both pass for a normalised fibre.

For the persistence question that includes the initial state, include an identity prefix. If \(\mathcal J_+\) lists the post-step checks and one identity prefix is added, then

\[
L_0=Q+L_{\mathcal J_+},\qquad
\ker L_0=\operatorname{ran}P\cap\ker L_{\mathcal J_+}.
\]

Thus persistence including the initial state also requires \(q\le P\). If an identity prefix is included once for each of \(m\ge1\) candidates, \(Q\) is replaced by \(mQ\), with the same kernel. A post-step certificate may instead describe formation into \(P\) from outside it.

The representative test works because its support contains every compatible support, rather than because its predictions are privileged. A strictly positive leakage at that representative already witnesses failure of uniform certainty. A zero leakage proves certainty for every compatible state only under the theorem's common-map hypothesis. If the present density is known completely, the fibre is a singleton and the criterion still compares all candidate prefixes; removing state uncertainty need not remove continuation uncertainty.

Endpoint certification uses only terminal maps and can give a larger kernel. Formation uses \(q\le I-P\) and \(QK_{r,n_r,a}q=0\); release uses \(q\le P\) and \(PK_{r,n_r,a}q=0\). Neither endpoint condition proves persistence between endpoints. Continuous retention instead uses the Krylov and recomputed-word criteria Theorem \hyperref[res-5.3]{5.3} and Proposition \hyperref[res-5.5]{5.5}.

The bound can be weak when \(\mu\) is small. The exact conservative endpoint interval is

\[
\left[
\min_{r,\rho\in\mathscr C_\Pi(y)}
\operatorname{tr}[\rho\Phi_{r,n_r}^{*}(P)],
\quad
\max_{r,\rho\in\mathscr C_\Pi(y)}
\operatorname{tr}[\rho\Phi_{r,n_r}^{*}(P)]
\right].
\]

Compactness gives the extrema; convexity gives an interval for each fixed candidate. Their union can have gaps.~\textcolor{accent}{\mbox{\cite[Theorem 1.9]{bib-2}}} specifies exactly when the entire prediction is identified by the record. This enclosing range supplies no probability distribution over continuations.

If its endpoints are \(\ell,u\), the scalar forecast minimising worst-case absolute error is \((\ell+u)/2\), with error \((u-\ell)/2\). This is the endpoint midpoint principle in~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-2}}}, applied to the enclosing range; convexity of the union of candidates is unnecessary. Thus even an unresolved continuation has an exact conservative prediction problem. A small error establishes reliable occupation probabilities for the specified reader, rather than exact support or permanence.

\textbf{When a representative is misleading.} For native prescriptions (\cite[Definition 1.24]{bib-1}) evaluated separately at unknown inputs, the unitary can depend on the state. Without a common channel on the fibre, the exact sharp condition is pointwise:

\[
Q\,U_{r,j}(\rho)\rho^{1/2}=0
\quad\text{for every compatible }\rho,r,j,
\]

with each intermediate slope recomputed at its actual preceding state. A single representative cannot replace this quantifier.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-8.2}\textcolor{accent}{\textbf{Construction 8.2 (Representative retention with native escape).}} In the ordered basis \((|0\rangle,|1\rangle,|2\rangle,|3\rangle)\), put

\[
P=\begin{pmatrix}I_2&0\\0&0\end{pmatrix},\qquad
g=\begin{pmatrix}aZ&bI_2\\bI_2&-aZ\end{pmatrix},
\qquad a=\tfrac12,\quad b=\tfrac{\sqrt3}{2}.
\]

The history gives only \(P\)-occupation one, so its fibre consists of all states supported on \(P\), with representative \(P/2\). The same binary family \(\operatorname{alg}(I,g)\) at extent \(\pi/\log3\) retains that representative but gives leakage \(3/4\) from the compatible state \(|0\rangle\langle0|\).

\emph{Proof.} Since \(a^2+b^2=1\) and the off-diagonal blocks cancel, \(g=g^*\) and \(g^2=I\). By~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}}, zero expectation at \(P/2\) gives equal own weights and a scalar slope. At \(|0\rangle\), the expectation is \(1/2\), so the own weights are \(3/4,1/4\) and the gap is \(\log3\). The stated extent therefore realises \(g\) up to phase, sending the vector to \(a|0\rangle+b|2\rangle\). Its \(P\)-weight is \(a^2=1/4\). \(\square\)

Thus Theorem \hyperref[res-8.1]{8.1}'s fixed-map qualification is essential. The least-cost attribution of~\textcolor{accent}{\mbox{\cite[Theorem 1.5]{bib-2}}} does not become the actual preparation or its dynamics.

\roomfor{100pt}
\subsection{8.2 A correlation pattern and its readable label}\label{a-correlation-pattern-and-its-readable-label}

For a density \(\rho_{AB}\), put \(\sigma=\rho_A\otimes\rho_B\).~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-1}}} gives

\[
\operatorname{supp}\rho_{AB}\le
\operatorname{supp}\rho_A\otimes\operatorname{supp}\rho_B
=\operatorname{supp}\sigma,
\]

and the product is faithful on that tensor support.

This is the zero-miss case of binary quantum hypothesis testing~\textcolor{accent}{\mbox{\cite{bib-34}}}. Perfect acceptance of the first state forces acceptance on its support. We also ask which tests a specified reader can implement.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-8.3}\textcolor{accent}{\textbf{Proposition 8.3 (Single-copy sector discrimination).}} Write \(s=\operatorname{supp}\rho_{AB}\). Among effects accepting \(\rho_{AB}\) with certainty, the smallest acceptance probability for the product of its marginals is

\[
\min_{0\le E\le I,\ \operatorname{tr}(\rho_{AB}E)=1}
\operatorname{tr}(\sigma E)
=\operatorname{tr}(\sigma s)>0.
\]

The minimum is attained at \(E=s\). Restricting effects to the reader algebra retains the lower bound. The test \(E=s\) is available precisely when \(s\) belongs to that algebra.

\emph{Proof.} Certainty and~\textcolor{accent}{\mbox{\cite[Lemma 1.4]{bib-1}}} give \((I-E)\rho_{AB}^{1/2}=0\), hence \(Es=sE=s\). The cross blocks vanish and \(E=s+(I-s)E(I-s)\ge s\). This proves the bound and attainment. Faithfulness of \(\sigma\) on a support containing the nonzero \(s\) makes it strictly positive. \(\square\)

\Needspace{4\baselineskip}

A correlated state and the product of its marginals therefore cannot receive perfectly opposite labels from one such test. Complete preparation tomography can identify factorisation; the nonlinear factorisation predicate itself is not a sharp single-specimen outcome. For a pure Bell pair the unavoidable product acceptance is exactly \(1/4\).

This claim concerns effects on the same \(AB\) family. A test also using an exterior record asks a larger relational question and must include that record in its effect and prediction fibre. Likewise, repeated preparation protocols can supply more information than one specimen. Neither possibility alters the displayed single-copy minimum or licenses a missing cross-record test.

An entirely native transaction exhibits organisation hidden from local marginal protocols. In fixed order \(A,B,C,D\), compare

\[
|\Psi\rangle=|\Phi^+\rangle_{AB}|\Phi^+\rangle_{CD},
\qquad
|\Xi\rangle=|\Phi^+\rangle_{AC}|\Phi^+\rangle_{BD}.
\]

Every one-cell marginal is blank. The \(AB\) marginal changes from a Bell pair to \(I_4/4\), so the same fixed Bell projection gives weights \(1\) and \(1/4\).

This is Theorem \hyperref[res-7.4]{7.4}'s prepared-environment exchange at uniform Schmidt weights, with the participating factors relabelled. The normalised exchange \(G_{BC}\) has expectation \(1/2\) because its \(BC\) marginal is blank;~\textcolor{accent}{\mbox{\cite[Lemma 1.26]{bib-1}}} gives gap \(\log3\) and extent \(\pi/\log3\) for the full exchange carrying \(\Psi\) to \(\Xi\). Along \(e^{i\theta G_{BC}}\), all one-cell marginals remain blank and

\[
\rho_{AB}(\theta)
=\cos^2\theta\,|\Phi^+\rangle\langle\Phi^+|
+\sin^2\theta\,I_4/4,
\qquad
\operatorname{tr}[\rho_{AB}(\theta)P_{AB}]
=1-\tfrac34\sin^2\theta.
\]

For the reduced formula, trace the independent blank \(C\) in \(\rho_{AB}\otimes I_C/2\); the partial-exchange cross term is the commutator with \(I_B/2\), hence zero.

The whole pure-stage cost remains \(4\log2\), the single-cell costs remain zero, and the four-cell correlation cost remains \(4\log2\). The \(AB\) correlation amount drops from \(2\log2\) to zero, while the correlation cost on the coarser \(AB|CD\) cut rises from zero to \(4\log2\). Keeping the exterior in the budget \cite[Proposition 3.9]{bib-1} shows where the correlation goes in the exchange of Theorem \hyperref[res-7.4]{7.4}.

Separate one-cell protocols cannot distinguish these organisations. Their actual effect span excludes the required cross tests even though the algebraic closure of the local factors is the full stage. The Bell reader remains fixed; its prediction is simply not determined by those marginal records. Correlation organisation still needs a preservation statement before it can establish persistent binding.

\Needspace{11\baselineskip}

\roomfor{100pt}
\subsection{8.3 First exit under a recording protocol}\label{first-exit-under-a-recording-protocol}

For a specified instrument sequence, let \(\Phi_j\) be its CPTP maps between checks, including memory and conditional controls. A Lüders test has branches \(\mathcal M_P(X)=PXP\) and \(\mathcal M_Q(X)=QXQ\). Define

\[
\mathcal S_0=\mathrm{id},\qquad
\mathcal S_j=\mathcal M_P\circ\Phi_j\circ\mathcal S_{j-1},
\qquad B_j=\mathcal S_j^*(I).
\]

The maps are those of this recorded protocol, including the continuation after its surviving branch.

First-detection protocols for quantum walks~\textcolor{accent}{\mbox{\cite{bib-35}}} iterate a unitary step and a test for a designated state. We keep the survival branch explicitly so that the steps can be general channels and the sector can have any rank.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-8.4}\textcolor{accent}{\textbf{Proposition 8.4 (Finite first-exit instrument).}} The effects

\[
D_j=B_{j-1}-B_j,\qquad B_n
\]

are positive and sum to identity. They give first exit at check \(j\) and survival through all \(n\) checks. For unitary intervening maps,

\[
A_j=PU_jPU_{j-1}\cdots PU_1,\qquad
B_j=A_j^*A_j,\qquad
D_j=A_{j-1}^*U_j^*QU_jA_{j-1},
\]

where \(A_0=I\).

\emph{Proof.} Complete positivity and trace preservation give

\[
B_{j-1}-B_j
=\mathcal S_{j-1}^*\Phi_j^*(Q)\ge0.
\]

Telescoping gives total effect \(B_0=I\). The unitary formulas follow by composing the surviving Kraus branches and using \(P+Q=I\). In particular, if \(s_j=\operatorname{tr}(\rho B_j)\), the first-exit weight is \(s_{j-1}-s_j\). \(\square\)

The unmonitored endpoint effect is instead \(U_1^*\cdots U_n^*P U_n\cdots U_1\). Inserted projections represent a different process; hypothetical prefix probabilities alone do not supply a joint first-exit law.

The branch maps can be obtained from a fully represented recording interaction followed by a boundary reading, with the register retained in the complete state. The probability calculation therefore needs no claim that the whole stage collapses. What matters is that the recording interaction and its outcomes belong to the protocol whose effects are being composed.

For a fixed list of CPTP maps, define the unmonitored post-step prefixes

\[
\Psi_j=\Phi_j\circ\cdots\circ\Phi_1,\qquad 1\le j\le n.
\]

Monitored survival has weight one precisely when every \(\Psi_j(\rho)\) is sharply \(P\)-supported. Indeed, survival weight one makes every positive first-exit weight zero. Zero first-check loss makes that output \(P\)-supported, so its Lüders branch leaves it unchanged; induction identifies the monitored and unmonitored states at each subsequent check. The same induction proves the converse. Theorem \hyperref[res-8.1]{8.1} certifies this property throughout a fibre by taking exactly these post-step prefixes, for each candidate list being compared.

No check precedes \(\Phi_1\) in Proposition \hyperref[res-8.4]{8.4}, so this certainty statement does not require initial \(P\)-support. For example, a qubit flip can take an initial \(|1\rangle\) to the checked sector \(P=|0\rangle\langle0|\) with certainty. Adding the identity prefix asks the stronger persistence question and gives Theorem \hyperref[res-8.1]{8.1}'s kernel for initial and later checks. The two certificates agree on a fibre already supported in \(P\). General survival probabilities have no equality with unmonitored prefix probabilities.

\Needspace{11\baselineskip}

\roomfor{100pt}
\subsection{8.4 Frequent checks under two different motions}\label{frequent-checks-under-two-different-motions}

The first limit is the quantum Zeno effect \mbox{\cite{bib-36,bib-37}}. For general generators, selective projective checks yield a compressed evolution~\textcolor{accent}{\mbox{\cite{bib-38}}}. Our second example gives the survival probability at every finite check count and shows why the first-exit record misses the change of minimisers.

Fix a self-adjoint finite generator \(K\), a pure initial vector \(\psi\), and the projection \(P=|\psi\rangle\langle\psi|\). For the intrinsic application, \(K\) must be the slope of a specified family at the specified reference state. Let \(v=\langle K^2\rangle_\psi-\langle K\rangle_\psi^2\).

\roomfor{62pt}

\leavevmode\phantomsection\label{res-8.5}\textcolor{accent}{\textbf{Proposition 8.5 (Repeated survival tests).}} After \(N\) equal unitary intervals \(t/N\), each followed by the two-outcome test \(\{P,I-P\}\), the weight of the all-survival record satisfies

\[
\Pr(\mathrm{all\ survival})
=|\langle\psi,e^{i(t/N)K}\psi\rangle|^{2N}
\ge1-\frac{vt^2}{N}
\]

whenever the right side is nonnegative. It tends to one.

\emph{Proof.} The all-survival branch is the fixed-generator rank-one specialisation of the composed instrument in Proposition \hyperref[res-8.4]{8.4}. Centre \(K\) by its mean. The spectral inequality \(|e^{ix}-1|\le|x|\) gives \(\|(e^{is(K-\langle K\rangle)}-I)\psi\|^2\le vs^2\). The orthogonal escaped component is no larger, so one-step survival is at least \(1-vs^2\). Each survival branch returns to \(\psi\). Multiplication and \((1-a)^N\ge1-Na\) give the result. \(\square\)

Each finite \(N\) is a finite protocol and can include all register factors. The limit compares these protocols. It does not give an infinite test sequence at no cost, a physical rate bound, or a way for a family's own invariant inside to detect its intrinsic orbit. The survival projection must be an actual accessible test of the moving global state.

\textbf{A dissipative comparison.} Proposition \hyperref[res-8.5]{8.5} uses the quadratic short-interval escape probability of a fixed unitary motion. The selector of §\hyperref[selecting-a-sector-by-output-cost]{5.5} has a positive first-order loss. To compare the two protocols, keep the test fixed and specify which response acts between successful checks.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-8.6}\textcolor{accent}{\textbf{Proposition 8.6 (Repeated survival under a sector selector).}} Let \(P\) have rank \(r\ge1\) in dimension \(D=r+s\) with \(s\ge2\), and put \(Q=I-P\). Begin in any state supported in \(P\). Use the response generated by \(L_P\) in Theorem \hyperref[res-5.9]{5.9} at rate \(\gamma>0\) between successive Lüders tests of \(\{P,Q\}\). The same conclusions hold for every \(L_\lambda\) of Theorem \hyperref[res-5.11]{5.11} when \(r,s\ge2\). After \(N\ge1\) equal intervals of extent \(t/N\), \(t>0\), the probability of passing every check is

\[
S_N(t)=\left(\frac rD+\frac sD e^{-D\gamma t/N}\right)^N,
\qquad
\lim_{N\to\infty}S_N(t)=e^{-s\gamma t}.
\]

For \(r,s\ge2\) the entire first-exit law is independent of \(\lambda\), even across the boundary \(\lambda=s\gamma/2\) for selection by output cost.

\emph{Proof.} The block equation in Theorem \hyperref[res-5.9]{5.9} gives, for any state \(\sigma\) and interval \(h\),

\[
\operatorname{Tr}(P e^{hL_P}\sigma)=\frac rD+
e^{-D\gamma h}\left(\operatorname{Tr}(P\sigma)-\frac rD\right).
\]

The additional pinching in Theorem \hyperref[res-5.11]{5.11} leaves the block weights unchanged. A successful test returns a normalised state supported in \(P\), possibly a different state at each check. Every such state has the same next survival probability

\[
p(h)=\frac rD+\frac sD e^{-D\gamma h}.
\]

For fixed \(h\), the surviving branch in Proposition \hyperref[res-8.4]{8.4} thus has weight \(p(h)^j\) after \(j\) checks, by induction. First exit at check \(j\) has weight \(p(h)^{j-1}(1-p(h))\). This calculation uses conditional probabilities and requires no independence assumption. Taking \(h=t/N\) gives the formula. Since \(p(0)=1\) and \(p'(0)=-s\gamma\),

\[
N\log p(t/N)\longrightarrow -s\gamma t.
\]

Exponentiating proves the limit. \(\square\)

For \(r=1\) the same rank-one test can be used in Proposition \hyperref[res-8.5]{8.5} and in the \(L_P\) case of Proposition \hyperref[res-8.6]{8.6}. With the fixed unitary generator, the sum of the short-interval loss bounds tends to zero. With the specified dissipative semigroup, the accumulated first-order loss survives the limit. The difference is already visible in the derivative of the one-check probability at zero.

For an explicit comparison take \(D=3\), \(P=|0\rangle\langle0|\) and \(t=1\). Choose the fixed generator \(K=|0\rangle\langle1|+|1\rangle\langle0|\) for the unitary trial and the rate \(\gamma=1/2\) for the dissipative trial. Since \(K\) interchanges the first two basis vectors, its return amplitude at extent \(h\) is \(\cos h\). The probabilities in \hyperref[fig-V.4]{Figure V.4} are

\[
S_N^{\rm u}=\cos^{2N}(1/N),\qquad
S_N^{\rm d}=\left(\frac{1+2e^{-3/(2N)}}3\right)^N.
\]

\bookfigure{%
\node[lead,anchor=west] at (1,64) {Probability of passing all checks};
\draw[gridline] (2,59.7)--(158,59.7);
\draw[wire] (15,56)--(15,14)--(125,14);
\foreach \k/\n in {0/1,1/2,2/4,3/8,4/16,5/32,6/64}{
  \draw[gridline] (16+18*\k,14)--(16+18*\k,54);
  \node[note] at (16+18*\k,10) {$\n$};
}
\foreach \y/\t in {14/0,24/{0.25},34/{0.50},44/{0.75},54/1}{
  \draw[gridline] (15,\y)--(125,\y);
  \node[note,anchor=east] at (14,\y) {$\t$};
}
\node[note] at (70,4) {Number of checks $N$ (successive doublings)};
\node[lead,anchor=west,text=accent] at (128,51) {Unitary};
\node[note,anchor=west] at (128,45) {Limit $1$};
\node[lead,anchor=west,text=brick] at (128,27) {Dissipative};
\node[note,anchor=west] at (128,21) {Limit $e^{-1}$};
\draw[accent,densely dashed] (15,54.00000)--(126,54.00000);
\draw[curve,accent] (16,25.67706)--(34,37.72531)--(52,45.06964)--(70,49.28834)--(88,51.57499)--(106,52.76913)--(124,53.37983);
\fill[accent] (16,25.67706) circle (1mm);
\fill[accent] (34,37.72531) circle (1mm);
\fill[accent] (52,45.06964) circle (1mm);
\fill[accent] (70,49.28834) circle (1mm);
\fill[accent] (88,51.57499) circle (1mm);
\fill[accent] (106,52.76913) circle (1mm);
\fill[accent] (124,53.37983) circle (1mm);
\draw[brick,densely dashed] (15,28.71518)--(126,28.71518);
\draw[curve,brick] (16,33.28347)--(34,30.80883)--(52,29.70078)--(70,29.19168)--(88,28.94928)--(106,28.83119)--(124,28.77292);
\fill[brick] (16,33.28347) ++(-.9,-.9) rectangle ++(1.8,1.8);
\fill[brick] (34,30.80883) ++(-.9,-.9) rectangle ++(1.8,1.8);
\fill[brick] (52,29.70078) ++(-.9,-.9) rectangle ++(1.8,1.8);
\fill[brick] (70,29.19168) ++(-.9,-.9) rectangle ++(1.8,1.8);
\fill[brick] (88,28.94928) ++(-.9,-.9) rectangle ++(1.8,1.8);
\fill[brick] (106,28.83119) ++(-.9,-.9) rectangle ++(1.8,1.8);
\fill[brick] (124,28.77292) ++(-.9,-.9) rectangle ++(1.8,1.8);
}{\emph{\phantomsection\label{fig-V.4}Figure V.4. The same rank-one test follows each of \(N\) equal intervals. Each point represents a complete finite protocol. The horizontal lines mark the two limits.}}

For \(r=s=2\) the two responses of §\hyperref[which-inputs-can-population-histories-identify]{5.6} give identical first-exit statistics on every common schedule. Monitoring \(P\) alone misses the coherence that reverses the cost order.

Each success must restart the same reduced response. If memory changes the next map, Proposition \hyperref[res-8.4]{8.4} still applies but the scalar recurrence needs a new proof. The limit compares finite protocols. It presumes no unlimited supply of carriers or calibration to physical time.

\clearpage

\roomfor{146pt}
\section{9. Persistence under enlargement}\label{persistence-under-enlargement}

In §\hyperref[frequent-checks-under-two-different-motions]{8.4} we increased the number of tests on the same system. Keep a single test fixed now and enlarge the system on which it is performed. Can a distant addition change what the test will read? Throughout this chapter, the inclusions specify which observable counts as the same test at two stages. They carry no assumption about distance in space.

\roomfor{100pt}
\subsection{9.1 When do local predictions converge?}\label{when-do-local-predictions-converge}

A family of states is compatible when each state restricts to the previous one. The argument in~\textcolor{accent}{\mbox{\cite[§1.5]{bib-2}}} bounds a fixed reading under nested constraints.~\textcolor{accent}{\mbox{\cite[Theorem 1.10]{bib-2}}} and~\textcolor{accent}{\mbox{\cite[Theorem 1.11]{bib-2}}} give finite error and cost certificates for specified observations. \cite[Proposition 2.5]{bib-2} shows how even an entire record law can leave the cost of an unobserved part open. In §\hyperref[persistence-sharpness-and-the-limits-of-counting]{3.5}, Proposition \hyperref[res-3.13]{3.13} gave four possible tails for the same finite product prefix.

There is a further question even if we supply a state at every stage. Evolve the same initial observable at each stage, using the response defined there. The resulting operators may now depend on the added sites. To compare them we embed an earlier operator as \(A\otimes I\) on all new factors and use the operator norm. A bound in this norm controls expectations in every state.

\textbf{Comparing dynamics on successive stages.} A unital completely positive (UCP) response is contractive in the operator norm. Measure how much the response of a single observable changes at one enlargement, over a fixed interval of the comparison parameter.

Lieb--Robinson estimates can establish a thermodynamic limit for irreversible dynamics under spatial assumptions~\textcolor{accent}{\mbox{\cite{bib-39}}}. Here we assume summability of successive differences directly. This isolates what must be checked for a proposed continuation when no spatial estimate is supplied.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-9.1}\textcolor{accent}{\textbf{Theorem 9.1 (Summable finite comparison defects).}} Choose tensor embeddings \(\mathcal A_n\subset\mathcal A_{n+1}\) and a specified continuous UCP semigroup \(P_t^{(n)}\) on each stage, \(t\ge0\), with \(P_0^{(n)}=\mathrm{id}\). Extend each map by the identity on later tensor factors. For \(A\in\mathcal A_m\) and finite \(T\ge0\), put

\[
\delta_n(A,T)=\sup_{0\le t\le T}
\|(P_t^{(n+1)}-P_t^{(n)})A\|_\infty.
\]

At every finite \(N>m\),

\[
\sup_{0\le t\le T}\|(P_t^{(N)}-P_t^{(m)})A\|_\infty
\le\sum_{n=m}^{N-1}\delta_n(A,T).
\]

If these series converge for every local \(A\) and finite \(T\), the maps have a unique point-norm continuous UCP semigroup limit on the norm completion of the local union, uniformly on compact parameter intervals. The tail sum bounds the finite-stage error.

\emph{Proof.} Telescoping proves the finite estimate. Summability makes the maps uniformly Cauchy on each local observable over each compact parameter interval. UCP maps are contractions, so approximation by local observables extends the limits, and the uniform convergence, to the norm completion. Unitality survives directly. At every finite matrix level, entrywise norm convergence and closedness of the positive cone preserve positivity, proving complete positivity. Compact-uniform convergence and continuity of each approximant give point-norm continuity. For the semigroup law,

\[
\begin{aligned}
\|P_t^{(n)}P_s^{(n)}A-P_tP_sA\|
&\le\|P_s^{(n)}A-P_sA\|\\
&\quad+\|(P_t^{(n)}-P_t)P_sA\|\longrightarrow0.
\end{aligned}
\]

The same left product converges to \(P_{t+s}A\), hence \(P_tP_s=P_{t+s}\). Density gives uniqueness. \(\square\)

The tensor embeddings and semigroups are arguments of the theorem. The norm-completed limit is an optional mathematical construction. The finite estimate needs no actual infinite stage. For bounded finite generators \(L_n\), an explicit sufficient comparison follows from Duhamel's identity.

\[
\delta_n(A,T)\le T\epsilon_n(A,T),\qquad
\epsilon_n(A,T)=\sup_{0\le s\le T}
\|(L_{n+1}-L_n)P_s^{(n)}A\|.
\]

The difference of semigroups is the integral of \(P_{t-s}^{(n+1)}(L_{n+1}-L_n)P_s^{(n)}A\). Contractivity proves the bound. Every finite comparison lies in a finite matrix algebra. Summability must be proved for the specified extension rule. A suitable locality theorem could provide it, but locality, a spatial distance and a physical rate have not been assumed.

\textbf{From one test to a history.} This control passes to finite histories. Let a fixed history use local CP subunital branch maps \(\mathcal J_j\) and response steps \(P_{t_j}^{(n)}\), and let \(F_h^{(n)}\) be its backward effect. Choose \(m\) containing all instrument supports. Calculate each backward remainder \(B_j^{(m)}\), just after the \(j\)-th response step, with the \(m\)-stage maps. It is an effect in \(\mathcal A_m\). Replacing the response factors one at a time gives

\[
\|F_h^{(N)}-F_h^{(m)}\|
\le\sum_j
\|(P_{t_j}^{(N)}-P_{t_j}^{(m)})B_j^{(m)}\|.
\]

All maps to the left of a replaced factor are contractions. All factors to its right have already become the \(m\)-stage remainder. This proves the displayed estimate for two finite stages. For compatible input states, the same bound controls each history probability. Thus selected dynamics satisfying finite comparison estimates gives controlled observable histories without an independent statistical assumption.

For convergence, keep the history length fixed. Start from \(I\) and apply the maps backwards. If the current effects \(B^{(n)}\) converge in norm to \(B\), the next response satisfies

\[
\|P_t^{(n)}B^{(n)}-P_t B\|
\le \|B^{(n)}-B\|+\|(P_t^{(n)}-P_t)B\|.
\]

The first term tends to zero by hypothesis and the second by Theorem \hyperref[res-9.1]{9.1} on the completion. Each fixed branch map preserves convergence by contractivity. Induction gives convergence of the history effects. Compatibility gives a common state on the local union, continuous in norm, so the corresponding probabilities converge as well. This argument avoids assuming a uniform tail estimate for the changing remainders \(B_j^{(m)}\).

Summability is sufficient. It can fail even for convergent responses. For instance, let the first qubit rotate by conjugation with \(\operatorname{diag}(1,e^{it(-1)^n/n})\) at stage \(n\), with identity action elsewhere. These maps converge to the identity uniformly on bounded intervals. On \(|0\rangle\langle1|\) the adjacent difference at \(t=1\) has modulus \(2\sin((1/n+1/(n+1))/2)\), whose series diverges.

\roomfor{100pt}
\subsection{9.2 Compatible states with incompatible dynamics}\label{compatible-states-with-incompatible-dynamics}

The preceding comparison supplied a response at each level. One might expect compatibility to suffice if the state itself determines the evolution. Consider the intrinsic action generated by the logarithm of each faithful density.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-9.2}\textcolor{accent}{\textbf{Proposition 9.2 (Compatible states without local norm stabilisation).}} On \(n\) qubits, let

\[
\rho_n=\tfrac12\operatorname{diag}(3/4,1/4)^{\otimes n}
+\tfrac12\operatorname{diag}(1/4,3/4)^{\otimes n}.
\]

These densities are faithful and compatible under partial trace. For the fixed first-site test \(X\otimes I\), their intrinsic conjugations \(\sigma_t^{(n)}=\operatorname{Ad}(\rho_n^{it})\) are not norm Cauchy whenever \(e^{it\log(5/3)}\ne1\), in particular at \(t=1\).

\emph{Proof.} Faithfulness and compatibility follow from the two product terms. First use the first-site matrix unit \(A=|0\rangle\langle1|\otimes I\). For a rest string having \(k\) more zeroes than ones, the ratio of diagonal weights with the first bit zero or one is

\[
r(k)=\frac{3\cdot3^k+1}{3^k+3}.
\]

Conjugation multiplies that matrix unit by \(r(k)^{it}\). For every odd \(n\), choose a balanced string on the other \(n-1\) sites, giving \(r(0)=1\). Append one zero at site \(n+1\). The ratio becomes \(r(1)=5/3\). Thus the adjacent actions differ on that block by a phase of modulus

\[
|e^{it\log(5/3)}-1|.
\]

For the Hermitian test \(A+A^*=X\otimes I\), the difference on this block is a two-by-two Hermitian matrix with off-diagonal entries equal to this phase difference and its conjugate. Its norm is the same positive modulus. This lower bound holds for every odd \(n\), whereas adjacent differences of a norm-Cauchy sequence must tend to zero. \(\square\)

Changing the normalisation of the trace adds a scalar to the logarithm and leaves this action unchanged. The lower bound concerns operator norm. It does not establish divergence of any particular observed probability. In fact, the state defining each conjugation is invariant under it.

\textbf{Two continuations of exactly the same data.} Stop at any finite level \(m\). Keep the family in Proposition \hyperref[res-9.2]{9.2} through that level. For \(n>m\) take instead

\[
\widetilde\rho_n=\rho_m\otimes(I/2)^{\otimes(n-m)}.
\]

The new states are faithful and compatible. The added term in the logarithm is \(-(n-m)\log 2\) times the identity, so conjugation acts by the \(m\)-site action tensored with the identity. On every fixed local observable it stabilises as soon as the stage contains both that observable and the first \(m\) sites. Continuing the original mixture fails the norm test at \(t=1\).

Thus \textbf{for each finite cutoff} there are two continuations that agree up to that cutoff and give opposite answers to the convergence question. The pair of continuations depends on the cutoff. By the recovery criterion of~\textcolor{accent}{\mbox{\cite[Theorem 1.2]{bib-2}}}, the convergence property cannot be read from the finite prefix alone.

\roomfor{100pt}
\subsection{9.3 Closing gaps and limits of approximation}\label{closing-gaps-and-limits-of-approximation}

A local history can also stabilise perfectly while the slowest response of the whole system gets slower. Recall the distinction between retained and transient contrast in Theorem \hyperref[res-1.5]{1.5}.

For the two binary sites \(\Omega_c=(I+cZ\otimes Z)/4\), the round trip multiplies \(Z\) by \(c^2\). The Poisson response therefore has decay rate \(1-c^2\) on \(Z\). To keep earlier restrictions fixed, append independent pairs with \(c_j=\sqrt{1-2^{-j}}\), \(j\ge1\). Use the sum of their independent local Poisson generators. Its action on any old local test is unchanged. Every finite product state is faithful. The generator on the first \(n\) pairs has a mode of rate \(2^{-n}\) on the newest site, so its positive gap cannot be bounded below uniformly. This loss of uniformity is distinct from the failure of convergence in Proposition \hyperref[res-9.2]{9.2}.

\textbf{Finite approximation.} Continuous native paths and infima over finite words already exist on finite stages. They do not require an infinite executed history. Passing to an infinite algebra or a limiting response is a different mathematical step. \cite[Remark 2.5]{bib-1} excludes proper finite automorphic inclusions. Theorem \hyperref[res-3.4]{3.4} excludes an exact nontrivial convergent response from one fixed finite autonomous parent on the same additive parameter. Theorem \hyperref[res-3.5]{3.5} and Construction \hyperref[res-3.6]{3.6} supply the distinct finite-contact and intrinsic-encounter alternatives with their resource and parameter accounts.

A finite relaxation comparison can instead declare an observation window and bound an error on it. For example, two sequences of trace-preserving channels starting at trace distance \(e_0\), whose outputs on each common reachable input differ by at most \(\epsilon_j\) at step \(j\), stay within \(e_0+\sum_{j=1}^N\epsilon_j\) through \(N\) steps by contractivity and the triangle inequality. Here the step bound must hold on the inputs along at least one of the two trajectories. Include fresh partners and stored readings in the resource count of Proposition \hyperref[res-3.7]{3.7}. Recomputed native steps require the stability argument of \cite[Proposition 2.3]{bib-1} or a bound specific to their domain. A good fit on that window leaves the large-stage and long-time limits open.

\textbf{Fixed vectors and closed sums.} An amplitude with two fixed external vectors can converge even when summing over a closed index gives no finite answer.

\roomfor{62pt}

\leavevmode\phantomsection\label{res-9.3}\textcolor{accent}{\textbf{Proposition 9.3 (Closed-trace control requires a separate bound).}} Let \(W\) be a bounded positive operator on a Hilbert space and suppose \(\varepsilon I\le W\le I\) for some \(\varepsilon>0\). Then

\[
\operatorname{Tr}W<\infty
\quad\Longleftrightarrow\quad
\dim H<\infty.
\]

In contrast, absolute convergence of every fixed-vector composition of bounded unitaries does not imply finiteness of that closed trace.

\emph{Proof.} For every finite-rank orthogonal projection \(P\), \(\varepsilon\operatorname{rank}P\le\operatorname{Tr}(PW)\le\operatorname{rank}P\). Taking the supremum over finite orthonormal sets proves the equivalence. For the second assertion, on \(\ell^2(\mathbb N)\) take both composing unitaries and \(W\) equal to \(I\). Cauchy--Schwarz gives

\[
\sum_j|\langle\phi,e_j\rangle\langle e_j,\psi\rangle|
\le\|\phi\|\,\|\psi\|,
\]

for every fixed pair of vectors. Nevertheless \(\operatorname{Tr}(P_NW)=N\) for the first-\(N\) projection. \(\square\)

A finite-dimensional conclusion from such a positive lower bound therefore needs independently established closed-trace finiteness; the lower bound and open compositions do not supply it. This is a test on a proposed completion, not a refutation of any model carrying additional analytic or physical assumptions.

There is a related obstruction to exact canonical variables on a finite stage. The relation \([Q,P]=i\hbar I\) would imply \(0=i\hbar d\) after taking the trace, impossible for \(d>0\) and \(\hbar\ne0\). For a finite-rank projection \(\Pi\), whenever the displayed products have a common well-defined domain,

\[
[\Pi Q\Pi,\Pi P\Pi]
=\Pi[Q,P]\Pi-\Pi Q(I-\Pi)P\Pi+\Pi P(I-\Pi)Q\Pi.
\]

The last two terms are intermediate excursions outside the finite subspace. Likewise \(\Pi QP\Pi-(\Pi Q\Pi)(\Pi P\Pi)=\Pi Q(I-\Pi)P\Pi\). A final compression and a sequence of individually compressed operations need not define the same process. A valid comparison must control those terms and the observable-history convergence, not infer finite closure from a bounded scalar reading alone.

An autonomous finite law also leaves a choice of history. With a fixed list and constant coefficients as in~\textcolor{accent}{\mbox{\cite[Theorem 2.2]{bib-1}}}, uniqueness gives \(\Phi_{s+t}=\Phi_s\Phi_t\). The histories through \(\rho\) and \(\Phi_s\rho\) differ by translation of the comparison parameter. Describing an orbit up to translation requires no preferred first instant. Both stationary and moving solutions remain possible whenever the law admits them. Interpreting a chosen history as a physical chronology requires a clock and a calibration.

\roomfor{146pt}
\section{Conclusion}\label{conclusion}

In Construction \hyperref[res-5.6]{5.6} the first orthogonal transfer can end at \(|00\rangle\) or at the symmetric vector \((|01\rangle+|10\rangle)/\sqrt2\). Both targets have zero singlet weight. Their mutual informations are \(0\) and \(2\log 2\). Even exact escape leaves the correlation account open.

Now repeat the transfer to the product and back. The unmonitored return has probability one. A check at the intermediate product records exit with certainty. Proposition \hyperref[res-8.4]{8.4} computes the history that contains such a check. Proposition \hyperref[res-8.5]{8.5} and Proposition \hyperref[res-8.6]{8.6} compare the outcomes of frequent checks. For the same rank-one test, survival tends to one for fixed unitary motion and to \(e^{-s\gamma t}\) for the specified sector response.

A sector can minimise output cost in Theorem \hyperref[res-5.9]{5.9} while losing population immediately. In Theorem \hyperref[res-5.11]{5.11} the minimisers can leave that sector while every finite population history keeps the same law, provided the adjoint of each intervention branch preserves the diagonal algebra. A coherent rotation before the final population test can reveal the difference. A claim of persistence therefore needs the property being followed, the acts under which it is followed and the tests available to the observer.

Enlargement adds a further question. Which continuation of the finite data is allowed? Theorem \hyperref[res-9.1]{9.1} controls a specified continuation. Proposition \hyperref[res-9.2]{9.2} gives a case where faithful compatible states leave the local actions unstable. Even if every candidate has a limit, a common prediction requires their limits to agree. A claim about the physical history must therefore identify the readings, the operative process and the calibration that connects them.

Table V.1 collects the five tests. A claim about persistence must specify what is being followed, which changes are allowed and which record is available.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.1458}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.3021}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2812}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2708}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Notion}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Test}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{What follows}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{What remains open}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Retained response algebra & Check \(M(A)=A\) for the given pair. & The response preserves the reading of \(A\) (Theorem \hyperref[res-1.3]{1.3}). & Can a different encounter change it? \\
\addlinespace[5pt]
Protected sector & Test invariance under all allowed acts (Theorem \hyperref[res-5.4]{5.4}, Proposition \hyperref[res-5.5]{5.5}). & Every protected input stays in the sector. & Which input minimises cost? \\
\addlinespace[5pt]
Minimum output-cost sector & Compare pure inputs at one extent (Theorem \hyperref[res-5.9]{5.9}). & Exactly the target rays maximise output entropy. & Can the input escape? Can the records identify the minimisers? \\
\addlinespace[5pt]
Correlation component & Find the finest product partition (Theorem \hyperref[res-4.1]{4.1}). & No finer cut splits a component into independent parts. & Does an act preserve this partition? \\
\addlinespace[5pt]
Monitored survival & Compose the surviving branches (Proposition \hyperref[res-8.4]{8.4}). & Their trace on the input gives the chance of passing every check. & What happens between checks or without recording? \\
\addlinespace[5pt]
\end{longtable}
}

\emph{Table V.1. Five tests of persistence. Each conclusion is relative to the data in the second column.}

\roomfor{146pt}
\section{Notation}\label{notation}

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.2604}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.7396}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathcal A_S,\operatorname{tr}_S,n_S\) & Family algebra, own trace, own capacity \\
\(H_S,c_S=\log n_S-H_S\) & Entropy and reference cost \\
\(\Phi_{S\leftarrow U},M_{S\mid U}\) & Supported reading map and its CP round trip \\
\(\mathcal F_{S\mid U},P_t\) & Faithful-transfer algebra and defined Poisson response \\
\(\mathcal V_M(\mathcal I)\) & Linear envelope of future interface predictions under the stated response class \\
\(\pi,C_\pi,R_\pi\) & Tensor cut, correlation cost, correlation operator \\
\(\pi_\rho,\pi_\Phi\) & Finest independent-component partitions of a state and a fixed channel at the chosen constituent cut \\
\(\ell_P(t),Q=I-P\) & Escape probability from the fixed identifying sector and its complementary projection \\
\(\mathfrak B\) & Kernel of the dissipative generator in Theorem \hyperref[res-2.4]{2.4}, invariant under the stated coherent motion \\
\(\mathcal C(T),c_D(T\sigma)\) & Cost of the normalised Choi state and cost of one chosen output (§\hyperref[comparing-generators-at-a-common-scale]{2.4}) \\
\(P,Q,r,s\) in §§\hyperref[selecting-a-sector-by-output-cost]{5.5}--\hyperref[which-inputs-can-population-histories-identify]{5.6} & Complementary projections and their ranks, with \(r+s=D\) \\
\(S_N(t)\) in Proposition \hyperref[res-8.6]{8.6} & Probability of passing all \(N\) equally spaced sector checks \\
\end{longtable}
}

Theorem \hyperref[res-5.9]{5.9} gives the selector, equation \hyperref[eq-5.9]{(5.9)} lists the rates and §\hyperref[selecting-a-sector-by-output-cost]{5.5} contains both arguments. The companion maps earlier identifiers to results and equations.

\roomfor{100pt}
\subsection{Results used from earlier volumes}\label{results-used-from-earlier-volumes}

Each row follows the earlier index. For example,~\textcolor{accent}{\mbox{\cite[Theorem 1.19]{bib-1}}} proves complete positivity of the round trip in Volume III.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.2188}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.7812}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Volume}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Results in that volume}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
III · Native Dynamics and Reachability & 1.2, 1.3, 1.4, 1.5, 1.8, 1.9, 1.10, 1.11, 1.13, 1.14, 1.15, 1.16, 1.17, 1.18, 1.19, 1.20, 1.23, 1.24, 1.25, 1.26, 1.27, 2.2, 2.3, 2.5, 3.8, 3.9, 3.10, 3.11, 4.1, 4.7, 4.8, 4.9, 5.1, 5.2, 5.3, 5.4, 5.5, 5.6, 5.7, 6.3, 6.7, 6.9 \\
\addlinespace[5pt]
IV · Records and Prediction & 1.2, 1.5, 1.9, 1.10, 1.11, 2.5, 3.1, 3.5, 4.3 \\
\addlinespace[5pt]
\end{longtable}
}

\roomfor{146pt}
\section{Formal verification}\label{formal-verification}

\textbf{\href{https://doi.org/10.5281/zenodo.25309815}{Unified Lean library}.} The index covers all 72 numbered entries and identifies the formal step for each. The rest of this section describes the original companion.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.2708}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.7292}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\textbf{Record in the companion}
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\textbf{Scope}
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{lean/} and \texttt{proofs/modules.tsv} & Nine local modules plus 31 from Volume I, 216 from II, 34 from III and seven from IV. The replay covers 297 modules. \\
\addlinespace[5pt]
Audit in \texttt{proofs/} (\texttt{verification.json}) & 12,385 logical declarations, including definitions, prerequisites and generated terms. The audit checks 13 paths through types or proof terms. \\
\addlinespace[5pt]
\texttt{proofs/Statements.md} & Exact types and axiom dependencies of 13 selected Lean theorems. \\
\addlinespace[5pt]
\texttt{proofs/selection.tsv} & The statement or example supported by each declaration, with its hypotheses and scope. \\
\addlinespace[5pt]
\texttt{examples/checks.py} & Finite checks of response gaps, stable sectors, output costs, survival probabilities and local continuations. \\
\addlinespace[5pt]
\end{longtable}
}

\emph{Table V.2. Records for the formal companion. Shared prerequisites are counted once in each replay.}

\textbf{Original companion.} Twelve declarations support steps in nine numbered entries. A thirteenth checks the finite-dimensional inclusion cited in §\hyperref[closing-gaps-and-limits-of-approximation]{9.3}. The remaining 63 entries rely here on the text and references, including Theorem \hyperref[res-1.10]{1.10}, Theorem \hyperref[res-3.15]{3.15}, Example \hyperref[res-4.8]{4.8} and the extent results in Chapter 6.

In Proposition \hyperref[res-5.12]{5.12} Lean checks the diagonal jump coefficient. The text derives the generator and selection thresholds. In Proposition \hyperref[res-8.6]{8.6} the text supplies the restart law and Lean derives the product and limit. In Proposition \hyperref[res-9.2]{9.2} Lean verifies the binary marginal identity. The text proves the continuations and failure of norm convergence.

\textbf{Reproduction.} Extract the Volume V software and the Volumes I--IV software in sibling directories. Run \texttt{make\ check} from the Volume V software directory. Lean 4.36.0 replays the declarations over Mathlib and checks selected types. The audit reports propositional extensionality, classical choice and quotient soundness. See the proof guide.

\clearpage

\roomfor{146pt}
\section{Index of results}\label{index-of-results}

The table gives the starting page of each result in this edition. The companion index pairs each result number with its series identifier.

\begingroup\small\sffamily
\setlength{\tabcolsep}{0pt}\renewcommand{\arraystretch}{1.06}
\begin{longtable}{@{}p{.10\linewidth}p{.16\linewidth}p{.66\linewidth}r@{}}
\toprule\textbf{No.} & \textbf{Kind} & \textbf{Title} & \textbf{Page}\\\midrule\endhead
\bottomrule\endfoot
\hyperref[res-1.1]{\textbf{1.1}} & Proposition & \hyperref[res-1.1]{Complete positivity of the round trip} & \pageref{res-1.1}\\
\hyperref[res-1.2]{\textbf{1.2}} & Definition & \hyperref[res-1.2]{Poisson response} & \pageref{res-1.2}\\
\hyperref[res-1.3]{\textbf{1.3}} & Theorem & \hyperref[res-1.3]{Retained modes and convergence} & \pageref{res-1.3}\\
\hyperref[res-1.4]{\textbf{1.4}} & Theorem & \hyperref[res-1.4]{Retained and transient relative entropy} & \pageref{res-1.4}\\
\hyperref[res-1.5]{\textbf{1.5}} & Theorem & \hyperref[res-1.5]{Retained and transient contrast} & \pageref{res-1.5}\\
\hyperref[res-1.6]{\textbf{1.6}} & Example & \hyperref[res-1.6]{Two reference distinctions} & \pageref{res-1.6}\\
\hyperref[res-1.7]{\textbf{1.7}} & Theorem & \hyperref[res-1.7]{Response schedules and their retained information} & \pageref{res-1.7}\\
\hyperref[res-1.8]{\textbf{1.8}} & Theorem & \hyperref[res-1.8]{Prediction envelope and visible rates} & \pageref{res-1.8}\\
\hyperref[res-1.9]{\textbf{1.9}} & Theorem & \hyperref[res-1.9]{Exact reconstruction for a later test} & \pageref{res-1.9}\\
\hyperref[res-1.10]{\textbf{1.10}} & Theorem & \hyperref[res-1.10]{Forecast tracking and response-controlled weights} & \pageref{res-1.10}\\
\hyperref[res-2.1]{\textbf{2.1}} & Lemma & \hyperref[res-2.1]{Conditional Choi criterion} & \pageref{res-2.1}\\
\hyperref[res-2.2]{\textbf{2.2}} & Theorem & \hyperref[res-2.2]{Tracial generator cone} & \pageref{res-2.2}\\
\hyperref[res-2.3]{\textbf{2.3}} & Theorem & \hyperref[res-2.3]{Faithful GNS fibre} & \pageref{res-2.3}\\
\hyperref[res-2.4]{\textbf{2.4}} & Theorem & \hyperref[res-2.4]{Fixed readings and mode widths} & \pageref{res-2.4}\\
\hyperref[res-2.5]{\textbf{2.5}} & Theorem & \hyperref[res-2.5]{A scale-free ray comparison} & \pageref{res-2.5}\\
\hyperref[res-3.1]{\textbf{3.1}} & Definition & \hyperref[res-3.1]{Finite transaction} & \pageref{res-3.1}\\
\hyperref[res-3.2]{\textbf{3.2}} & Proposition & \hyperref[res-3.2]{Parent and marginal accounts} & \pageref{res-3.2}\\
\hyperref[res-3.3]{\textbf{3.3}} & Theorem & \hyperref[res-3.3]{Conservation, protection and recovery} & \pageref{res-3.3}\\
\hyperref[res-3.4]{\textbf{3.4}} & Theorem & \hyperref[res-3.4]{Fixed finite parent obstruction} & \pageref{res-3.4}\\
\hyperref[res-3.5]{\textbf{3.5}} & Theorem & \hyperref[res-3.5]{Finite weak contacts and their limit} & \pageref{res-3.5}\\
\hyperref[res-3.6]{\textbf{3.6}} & Construction & \hyperref[res-3.6]{Native realisation at a specified extent} & \pageref{res-3.6}\\
\hyperref[res-3.7]{\textbf{3.7}} & Proposition & \hyperref[res-3.7]{Repeated fresh native contacts and a terminal record} & \pageref{res-3.7}\\
\hyperref[res-3.8]{\textbf{3.8}} & Definition & \hyperref[res-3.8]{A node at an interface} & \pageref{res-3.8}\\
\hyperref[res-3.9]{\textbf{3.9}} & Proposition & \hyperref[res-3.9]{Maintenance balance} & \pageref{res-3.9}\\
\hyperref[res-3.10]{\textbf{3.10}} & Theorem & \hyperref[res-3.10]{Restoration reserve} & \pageref{res-3.10}\\
\hyperref[res-3.11]{\textbf{3.11}} & Proposition & \hyperref[res-3.11]{Finite capacity and lifetime} & \pageref{res-3.11}\\
\hyperref[res-3.12]{\textbf{3.12}} & Theorem & \hyperref[res-3.12]{Finite product cost} & \pageref{res-3.12}\\
\hyperref[res-3.13]{\textbf{3.13}} & Proposition & \hyperref[res-3.13]{Four extension regimes} & \pageref{res-3.13}\\
\hyperref[res-3.14]{\textbf{3.14}} & Proposition & \hyperref[res-3.14]{Positive-statistic window} & \pageref{res-3.14}\\
\hyperref[res-3.15]{\textbf{3.15}} & Theorem & \hyperref[res-3.15]{Metric on response classes} & \pageref{res-3.15}\\
\hyperref[res-4.1]{\textbf{4.1}} & Theorem & \hyperref[res-4.1]{Finest correlation partition} & \pageref{res-4.1}\\
\hyperref[res-4.2]{\textbf{4.2}} & Theorem & \hyperref[res-4.2]{Visibility and robustness of components} & \pageref{res-4.2}\\
\hyperref[res-4.3]{\textbf{4.3}} & Theorem & \hyperref[res-4.3]{Finest independent-response partition} & \pageref{res-4.3}\\
\hyperref[res-4.4]{\textbf{4.4}} & Proposition & \hyperref[res-4.4]{Joint state-and-response organisation} & \pageref{res-4.4}\\
\hyperref[res-4.5]{\textbf{4.5}} & Proposition & \hyperref[res-4.5]{Product round trips and composite response} & \pageref{res-4.5}\\
\hyperref[res-4.6]{\textbf{4.6}} & Proposition & \hyperref[res-4.6]{Maximal maintenance algebra and native menu} & \pageref{res-4.6}\\
\hyperref[res-4.7]{\textbf{4.7}} & Proposition & \hyperref[res-4.7]{Adaptive maintenance and growing records} & \pageref{res-4.7}\\
\hyperref[res-4.8]{\textbf{4.8}} & Example & \hyperref[res-4.8]{Equal current record laws and unequal successors} & \pageref{res-4.8}\\
\hyperref[res-4.9]{\textbf{4.9}} & Proposition & \hyperref[res-4.9]{Retained-state covariance obstruction} & \pageref{res-4.9}\\
\hyperref[res-5.1]{\textbf{5.1}} & Theorem & \hyperref[res-5.1]{Exact leakage and faithful-support protection} & \pageref{res-5.1}\\
\hyperref[res-5.2]{\textbf{5.2}} & Theorem & \hyperref[res-5.2]{\mbox{Crossing-block bound}} & \pageref{res-5.2}\\
\hyperref[res-5.3]{\textbf{5.3}} & Theorem & \hyperref[res-5.3]{Finite test and first escape order} & \pageref{res-5.3}\\
\hyperref[res-5.4]{\textbf{5.4}} & Theorem & \hyperref[res-5.4]{Word protection} & \pageref{res-5.4}\\
\hyperref[res-5.5]{\textbf{5.5}} & Proposition & \hyperref[res-5.5]{Retention along a recomputed native word} & \pageref{res-5.5}\\
\hyperref[res-5.6]{\textbf{5.6}} & Construction & \hyperref[res-5.6]{Balanced native MASA transfer} & \pageref{res-5.6}\\
\hyperref[res-5.7]{\textbf{5.7}} & Corollary & \hyperref[res-5.7]{Rank criterion and unrestricted escape range} & \pageref{res-5.7}\\
\hyperref[res-5.8]{\textbf{5.8}} & Theorem & \hyperref[res-5.8]{Stable sectors of binary encounters} & \pageref{res-5.8}\\
\hyperref[res-5.9]{\textbf{5.9}} & Theorem & \hyperref[res-5.9]{A finite sector selector} & \pageref{res-5.9}\\
\hyperref[res-5.10]{\textbf{5.10}} & Theorem & \hyperref[res-5.10]{Exact four-coefficient region} & \pageref{res-5.10}\\
\hyperref[res-5.11]{\textbf{5.11}} & Theorem & \hyperref[res-5.11]{Equal frame response, different selection} & \pageref{res-5.11}\\
\hyperref[res-5.12]{\textbf{5.12}} & Proposition & \hyperref[res-5.12]{Two separate coherence requirements} & \pageref{res-5.12}\\
\hyperref[res-5.13]{\textbf{5.13}} & Theorem & \hyperref[res-5.13]{Directions that defeat selection} & \pageref{res-5.13}\\
\hyperref[res-6.1]{\textbf{6.1}} & Theorem & \hyperref[res-6.1]{Extent to a target class} & \pageref{res-6.1}\\
\hyperref[res-6.2]{\textbf{6.2}} & Theorem & \hyperref[res-6.2]{Exact support-probability extent} & \pageref{res-6.2}\\
\hyperref[res-6.3]{\textbf{6.3}} & Theorem & \hyperref[res-6.3]{Bipartite factorisation extent} & \pageref{res-6.3}\\
\hyperref[res-6.4]{\textbf{6.4}} & Theorem & \hyperref[res-6.4]{Sharp extent for correlation formation} & \pageref{res-6.4}\\
\hyperref[res-7.1]{\textbf{7.1}} & Theorem & \hyperref[res-7.1]{Spectral criterion for internal decorrelation} & \pageref{res-7.1}\\
\hyperref[res-7.2]{\textbf{7.2}} & Proposition & \hyperref[res-7.2]{A residual correlation floor from a qubit-pair spectrum} & \pageref{res-7.2}\\
\hyperref[res-7.3]{\textbf{7.3}} & Theorem & \hyperref[res-7.3]{Exact local-erasure account and capacity bound} & \pageref{res-7.3}\\
\hyperref[res-7.4]{\textbf{7.4}} & Theorem & \hyperref[res-7.4]{Marginal-preserving decorrelation resources} & \pageref{res-7.4}\\
\hyperref[res-7.5]{\textbf{7.5}} & Lemma & \hyperref[res-7.5]{Closest prescribed-marginal purification} & \pageref{res-7.5}\\
\hyperref[res-7.6]{\textbf{7.6}} & Theorem & \hyperref[res-7.6]{Marginal-preserving decorrelation extent} & \pageref{res-7.6}\\
\hyperref[res-7.7]{\textbf{7.7}} & Proposition & \hyperref[res-7.7]{Formation reserve} & \pageref{res-7.7}\\
\hyperref[res-8.1]{\textbf{8.1}} & Theorem & \hyperref[res-8.1]{History-fibre sector certificate} & \pageref{res-8.1}\\
\hyperref[res-8.2]{\textbf{8.2}} & Construction & \hyperref[res-8.2]{Representative retention with native escape} & \pageref{res-8.2}\\
\hyperref[res-8.3]{\textbf{8.3}} & Proposition & \hyperref[res-8.3]{Single-copy sector discrimination} & \pageref{res-8.3}\\
\hyperref[res-8.4]{\textbf{8.4}} & Proposition & \hyperref[res-8.4]{Finite first-exit instrument} & \pageref{res-8.4}\\
\hyperref[res-8.5]{\textbf{8.5}} & Proposition & \hyperref[res-8.5]{Repeated survival tests} & \pageref{res-8.5}\\
\hyperref[res-8.6]{\textbf{8.6}} & Proposition & \hyperref[res-8.6]{Repeated survival under a sector selector} & \pageref{res-8.6}\\
\hyperref[res-9.1]{\textbf{9.1}} & Theorem & \hyperref[res-9.1]{Summable finite comparison defects} & \pageref{res-9.1}\\
\hyperref[res-9.2]{\textbf{9.2}} & Proposition & \hyperref[res-9.2]{Compatible states without local norm stabilisation} & \pageref{res-9.2}\\
\hyperref[res-9.3]{\textbf{9.3}} & Proposition & \hyperref[res-9.3]{Closed-trace control requires a separate bound} & \pageref{res-9.3}\\
\end{longtable}\endgroup

\clearpage

\roomfor{146pt}
\section{References}\label{references}

\begingroup\small
\renewenvironment{thebibliography}[1]{\begin{enumerate}}{\end{enumerate}}

\endgroup

\clearpage

\roomfor{146pt}
\section{Data availability}\label{data-availability}
\raggedright

The separate software companion provides the Lean sources, Python programs, numerical data, proof guide and replay records. Run \mbox{\texttt{make\ examples}} to reproduce the finite checks, including the data for all four figures. No new experimental data are reported. The original signed release, including the earlier manuscript and illustration sources, is available from the \href{https://github.com/Mathematics-of-Relational-Organisation/persistence-formation-and-release/tree/v1.0.1}{GitHub repository}.

\textbf{Formal companion DOI} \href{https://doi.org/10.5281/zenodo.25312603}{10.5281/zenodo.25312603}

\section*{Publication details}

\textbf{Serdar Yaman} · \href{https://orcid.org/0009-0005-8060-5126}{ORCID 0009-0005-8060-5126}

Volume V · Review edition · December 2026 · v1.0.1

\textbf{Manuscript DOI} \href{https://doi.org/10.5281/zenodo.25312602}{10.5281/zenodo.25312602}

\textbf{Editorial update · 19 December 2026.} This printing adds citations and gives the published two-qubit minimum alongside Proposition 7.2. Numbering, statements and proofs are unchanged. The manuscript and verification software are distributed separately on Zenodo.

\textbf{Authorship and use of AI}

Serdar Yaman developed the framework, chose the research questions and directed the work. He used large language models and AI agents extensively to develop and refine mathematical definitions, theorem statements and proofs, to produce the Lean formalisations and to draft and revise the text. The author takes responsibility for the mathematics, software and interpretations.

\textbf{Rights and permissions}

© 2026 Serdar Yaman. All rights reserved.

Readers may download and read this review edition for personal use. This permission excludes redistribution, republication and sale, including print-on-demand copies. Applicable legal exceptions and independent platform permissions remain unaffected.

Only the original Lean 4 and Python source code is licensed under Apache 2.0. Third-party material retains its own terms.

\end{document}